\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\title[Planar rational-distance sets]{A cardinality bound for planar rational-distance sets in general position}
\author{Axiom Math}
\hypersetup{pdftitle={A cardinality bound for planar rational-distance sets in general position},pdfauthor={Axiom Math},pdfkeywords={rational distances, general position, heights, determinant method, Witt vectors}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\mm}{M_{\max}}

\numberwithin{equation}{section}
\begin{document}
\begin{abstract}

We prove that a set in the Euclidean plane with all pairwise distances rational, no three points collinear and no four concyclic has fewer than $44\cdot2^{4752661771970}$ points. The largest possible size is the same for rational and integral distances. It is at least seven, and whether seven is best possible remains open. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\setlength{\emergencystretch}{3em}

\section{Introduction}
Can one place arbitrarily many points in the plane with all distances integers, no three points on a line and no four on a circle? Erd\H os records this question in \cite[\S6, pp.~172--173]{Er}; see also \cite{Bloom}. We call the two incidence conditions \emph{strict position}. For finite sets one can equivalently require rational Euclidean distances: dilation by a common denominator preserves both incidence conditions. Rationality of the squares alone is not enough.

The theorem of Anning and Erd\H os \cite[p.~598]{AE} on infinite integral-distance sets leaves open the possibility of arbitrarily large finite examples. The bound of Greenfeld, Iliopoulou and Peluse \cite[Corollary 1.3]{GIP} for integral distances depends on the size of a containing box. A uniform bound, without a diameter restriction and for rational distances, is given by Alp\"oge, an anonymous collaborator and Claude \cite{AAC,Edition}: in strict position the cardinality is at most $A_{12}(5)$, with $A_0(b)=b+1$, $A_{a+1}(0)=A_a(1)$ and $A_{a+1}(b+1)=A_a(A_{a+1}(b))$. The largest attainable size $\mm$ is at least seven. Whether eight points exist remains open \cite[\S3]{KK}.

\begin{theorem}\label{th:main}
Let $S$ be any subset of the Euclidean plane with rational pairwise distances, no three points on a line and no four on a circle. Then
\[
 |S|<44\cdot 2^{4752661771970}<2^{4752661771976}.
\]
\end{theorem}
\begin{corollary}\label{cor:maximum}
The rational and integral problems have the same maximum $\mm$. It satisfies $7\le\mm<44\cdot2^{4752661771970}$, and $\mm=7$ if and only if there is no integral example of size eight.
\end{corollary}
\begin{proof}
The theorem bounds the attainable sizes by a finite integer. Lemmas~\ref{lem:finite-witness} and~\ref{lem:seven-points} identify the two sets of attainable positive sizes and exhibit size seven. Passing to subsets proves the equivalence.
\end{proof}

\subsection{A conflict between two counts}
Bounding the number of points of bounded height would not by itself
settle the problem. Even after a Euclidean similarity puts one edge at
$0,1$, the third vertex of a rational-distance triangle can have
arbitrarily large height: take $\mathrm i(k^2-1)/(2k)$ for integers
$k\ge2$. Its distances to the endpoints are $(k^2-1)/(2k)$ and
$(k^2+1)/(2k)$. Instead we compare shapes on six labels. A projective
change of coordinates sending the first three to $0,1,\infty$ leaves
six rational parameters $u$ and an intrinsic height range $M$; see
\eqref{eq:six-coordinates} and \eqref{eq:two-ranges}.

There are two reasons to look at large $M$. Arithmetically it gives room to force a single equation in $u$ on any finite list above an absolute threshold (Theorem~\ref{thm:common-six}). Geometrically such sextuples must be abundant once the number of points exceeds a constant times the square of the threshold (Theorem~\ref{thm:range-density}). Even if different parts of the set lie on different curves, the freedom of the six labels prevents a low-degree equation from covering this many sextuples. Section~\ref{sec:count-six} makes this contradiction quantitative and proves Theorem~\ref{th:main}.

\subsection{How the equation is obtained}
We adapt the arithmetic construction of Alp\"oge and collaborators with Claude \cite{AAC,Edition}, using Anthropic's revision of it \cite{Sernau}. We use local results on filtrations, pencil heights and pairings from that revision. The choice of scales, the dimension estimate for the auxiliary and the pointed vanishing argument below are needed here; the existence of a vanishing chain without a specified point would not suffice.

Two charts compress the local sizes of the differences. The integer graph equations of Section~\ref{sec:enc} retain just enough data to reverse this compression. At a large prime, weighted translation separates the problem of constructing one polynomial for all configurations from the problem of testing each individual configuration. The former is a filtered dimension count; the latter compares orders along polynomial graphs with heights at a fixed rational solution. We use the Witt elimination method of \cite[Lemma~6.3]{Vojta} twice: once with a variable interpolation order, once to return to the six original coordinates. A rational evaluation minor then removes the prime.

\subsection{Why the large ranges have positive density}
If very few sextuples had large range, averaging over triples would give a chart with two disjoint pools of small mean height. One pool supplies rows of a determinant and the other supplies anchors clustered at the prime three. We choose signs for the distances to the anchors. Two equations isolate many of the resulting lifts, so that a suitable determinant is nonzero. Its divisibility at three exceeds its height budget. Unlike the arithmetic interpolation, this argument needs only one fixed small prime.
A Lean~4 formalization of Theorem~\ref{th:main} and Corollary~\ref{cor:maximum} is available at \url{https://github.com/AxiomMath/Erdos213Bound}.

\tableofcontents
\section{Rational distances and normalized sextuples}\label{sec:normalization}

We associate six rational numbers and a height statistic to each ordered
sextuple of distinct points.  A similarity puts the entire configuration
in one quadratic field.  A second change of coordinates, now depending on
three labels, makes it possible to compare sextuples without reference to
the original scale.

\subsection{Finite configurations}\label{subsec:finite-configurations}

We identify the Euclidean plane with $\mathbb C$.  A set $S$ is in
\emph{strict general position}, or is \emph{strict}, if no three distinct
points of $S$ lie on a line and no four distinct points lie on a circle.
It is a \emph{rational-distance set} if $|x-y|\in\mathbb Q_{>0}$ for
all distinct $x,y\in S$.  For integral distances we require instead
$|x-y|\in\mathbb Z_{>0}$.  Neither condition prescribes the coordinates
of the points.

\begin{lemma}\label{lem:finite-witness}
For every positive integer $B$, the following are equivalent: there is a
strict rational-distance set of cardinality at least $B$, there is one of
cardinality exactly $B$, and there is a strict set of cardinality $B$ with
integral distances.
\end{lemma}
\begin{proof}
Choose any $B$ points in the first assertion.  All three restrictions
pass to subsets.  On a finite rational-distance set, dilation by a common
positive integer multiple of the denominators of the lengths makes every
length integral and preserves lines and circles.  For an empty list of
lengths take the multiplier to be $1$.  Conversely, integral lengths are
rational.
\end{proof}

Thus one can prove a strict upper bound $|S|<B$ even for arbitrary sets by
ruling out a finite witness of size exactly $B$.  Only the finite witness
requires a common denominator.  Rationality of the \emph{squared} lengths
would not suffice: even the strict triangle with vertices $0,1,\mathrm i$
has lengths $1$ and $\sqrt 2$, whose ratio is irrational and unchanged
by scaling.

\begin{lemma}\label{lem:seven-points}
There is a strict set of seven lattice points with integral distances.
\end{lemma}
\begin{proof}
Use the coordinates of Kurz, Noll, Rathbun and Simmons
\cite[end of \S 2]{KNRS}.  In the following array, the last column gives
$|P_j-P_i|$ in order of increasing $j>i$.  The square of each entry is
$(x_j-x_i)^2+(y_j-y_i)^2$.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rr|l}
 i& x_i& y_i&\multicolumn{1}{c}{\text{Lengths from }P_i=(x_i,y_i)}\\ \hline
 0&0&0&2262000,1839760,1691976,1685125,1411488,1380400\\
 1&374400&-2230800&1025440,1022424,602875,959088,1229600\\
 2&1081600&-1488240&1541176,670085,548912,1531200\\
 3&-453024&-1630200&879749,1076712,321784\\
 4&426725&-1630200&367237,923525\\
 5&569088&-1291680&1008272\\
 6&-439040&-1308720&
\end{array}
\]
To check the incidences, take the matrix with rows
$(1,x_i,y_i,x_i^2+y_i^2)$.  Modulo $101$ its transpose is
\[
\begin{pmatrix}
 1&1&1&1&1&1&1\\
 0&94&92&62&0&54&7\\
 0&88&96&41&41&9&38\\
 0&16&5&71&65&68&79
\end{pmatrix}.
\]
For $k=3,4$ let $D_k(j)$ be the product of the minors of this transpose
using its first $k$ rows and columns $i_1<\cdots<i_{k-1}<j$ followed
by column $j$, with columns numbered from $0$.  Subtracting the first
selected column from each of the others and expanding along the first row
gives the following products modulo $101$:
\[
\begin{array}{c|rrrrr}
 j&2&3&4&5&6\\ \hline
 D_3(j)&19&63&59&38&75\\
 D_4(j)&1&32&49&5&65
\end{array}
\]
Here $D_4(2)$ is an empty product.  All minors in question are therefore
nonzero over the integers.  A line through three of the points would give
a linear dependence of the first three rows on those columns.  A circle
through four would give a dependence of all four rows on its columns.
\end{proof}

By Lemmas~\ref{lem:finite-witness} and~\ref{lem:seven-points}, deciding
whether seven is best possible amounts to deciding existence at size eight.

\subsection{A common field and a moving pole}\label{subsec:common-field}

\begin{lemma}\label{lem:common-field}
Let $S$ be a noncollinear rational-distance set.  For any distinct
$a_0,b_0\in S$, the similarity $x\mapsto (x-a_0)/(b_0-a_0)$ maps $S$
into an imaginary quadratic field $K\subset\mathbb C$ independent of the
chosen pair.  The norm of every difference of image points is a rational
square.
\end{lemma}
\begin{proof}
The scale factor $1/|b_0-a_0|$ is rational.  For an image point
$z=s+\mathrm i t$ the distances to $0$ and $1$ give
\[
 2s=1+|z|^2-|z-1|^2,\qquad t^2=|z|^2-s^2.
\]
In particular $s,t^2\in\mathbb Q$.  Choose an image point
$z_*=s_*+\mathrm i t_*$ with $t_*\ne0$.  Then
\[
 2tt_*=|z|^2+|z_*|^2-|z-z_*|^2-2ss_*\in\mathbb Q.
\]
Since $t/t_*\in\mathbb Q$, all the images belong to
$K\coloneqq\mathbb Q(\mathrm i t_*)$, and $z_*$ generates this field.
Complex conjugation is its nontrivial automorphism.  Thus the norm of a
difference $f$ is $f\bar f=|f|^2$, the square of a rational length.
Changing the anchor pair amounts in these coordinates to subtracting one
image and dividing by a nonzero difference.  The new images still lie in
$K$, and any nonreal one generates $K$.
\end{proof}

For the rest of the section let $S$ be a strict rational-distance set
with at least three points.  We use the coordinates of
Lemma~\ref{lem:common-field}, writing $S$ also for its image.  The field
is fixed for this set, not prescribed in advance for all sets.

A \emph{generalized circle} on $\mathbb C\cup\{\infty\}$ is an ordinary
circle or a line together with $\infty$.  Strictness is equivalent to
no four points of $S\cup\{\infty\}$ lying on a generalized circle.
In particular, on $S$ a nonzero polynomial of the form
\[
 A z\bar z+Bz+C\bar z+D,\qquad A,B,C,D\in\mathbb C,
\]
vanishes at most three times.  Indeed, after writing $z=s+\mathrm i t$,
the coefficients of $s^2+t^2,s,t,1$ are $A,B+C,\mathrm i(B-C),D$,
not all zero.  A nonzero real or imaginary part has as its zero set a
circle, a line, a single point or the empty set, by completing the square.

\begin{lemma}\label{lem:triple-chart}
For any ordered triple of distinct labels $a,b,c$ of
$S\cup\{\infty\}$ there is a unique fractional linear map $T$ taking
them to $0,1,\infty$, respectively.  It is defined over $K$.  The finite
images of the augmented set are strict and have rational distances.  If
$a,b,c$ are finite, then
\begin{equation}\label{eq:triple-chart}
 T(x)=\frac{(x-a)(b-c)}{(x-c)(b-a)},\qquad
 T(y)-T(x)=\frac{(b-c)(a-c)(y-x)}{(b-a)(x-c)(y-c)}
\end{equation}
for finite $x,y\ne c$.  Every image other than $0,1,\infty$ is nonreal.
\end{lemma}
\begin{proof}
If $c=\infty$, use the identity as the first map.  Otherwise use
$R(x)=1/(x-c)$, with $R(c)=\infty$ and $R(\infty)=0$.  In the latter
case the new finite distances between images of old finite points are
\[
 \frac{|y-x|}{|x-c|\,|y-c|},
\]
and the distance from $R(x)$ to the image of the old infinity is
$1/|x-c|$.  All are rational.  In either case finish by the similarity
taking the current images of $a,b$ to $0,1$, in order.  Its scale factor
is again rational.  These maps have coefficients in $K$.  Uniqueness
follows since a fractional linear map fixing $\infty$ is affine and one
also fixing $0,1$ is the identity.  Simplification and subtraction give
\eqref{eq:triple-chart}.

Similarities preserve generalized circles, as does reciprocation.  Indeed,
in the equation $\alpha |x|^2+2\operatorname{Re}(\beta x)+\gamma=0$
with $\alpha,\gamma$ real, substituting $x=1/w$ and multiplying by
$|w|^2$ exchanges $\alpha,\gamma$ and conjugates $\beta$.  This preserves
$|\beta|^2>\alpha\gamma$, the condition for a circle or a line, and
exchanges membership of $0$ and $\infty$ (respectively $\gamma=0$ and
$\alpha=0$).  Hence the transformed augmented set has no four points on
a generalized circle.  Three collinear finite images would lie on one
with the pole image $\infty$.  In particular, no other finite image lies
on the line through $0$ and $1$.
\end{proof}

For projective labels choose nonzero column representatives $v_i\in K^2$
and write $[ij]\coloneqq\det(v_i,v_j)$.  On four distinct labels the
quotient of two different matching products, such as
$[xa][bc]/([xc][ba])$, is independent of the representatives and of a
common fractional linear change of coordinates: each label occurs once
in each product, and each product acquires the square of the matrix
determinant.  With representatives $(x,1)^{\mathsf t}$ and
$(1,0)^{\mathsf t}$ for finite $x$ and infinity, this displayed quotient
is $T(x)$, as is seen in the chart of Lemma~\ref{lem:triple-chart}.
Any two different matchings have a four-cycle as their union, so after
relabelling the quotient has this form up to sign.  It is therefore
nonreal and has rational-square norm.

\subsection{Six rational coordinates}\label{subsec:six-coordinates}

Our sextuples use only labels of $S$, without the auxiliary infinity.
For an ordered sextuple $\sigma=(a,b,c,x_1,x_2,x_3)$ of distinct points
put $z_i\coloneqq T(x_i)$ with $T$ as in \eqref{eq:triple-chart}.
The first similarity cancels from this formula.  In particular the $z_i$
can equally well be calculated in the original plane.  Call them the
three moving points.  The finite list and its ten oriented differences are
\[
 (y_0,y_1,y_2,y_3,y_4)\coloneqq(0,1,z_1,z_2,z_3),\qquad
 f_{ij}\coloneqq y_j-y_i\quad(0\le i<j\le4).
\]
We use $ij$ for the edge $(i,j)$.  The edge $01$ is present, with
$f_{01}=1$.  There is no length assigned to an edge at the pole.

\begin{lemma}\label{lem:rational-coordinates}
For each such $\sigma$, set
\[
 \tau\coloneqq z_1-\bar z_1,\qquad U_i\coloneqq z_i+\bar z_i,\qquad
 b_i\coloneqq (z_i-\bar z_i)/\tau\quad(1\le i\le3),\qquad d\coloneqq\tau^2.
\]
Then $\tau\ne0$, $K=\mathbb Q(\tau)$, $b_1=1$, $d<0$, and the ordered row
\begin{equation}\label{eq:six-coordinates}
 u(\sigma)\coloneqq (U_1,U_2,U_3,b_2,b_3,d)
 \quad\text{belongs to }\mathbb Q^6.
\end{equation}
It determines the two lists $y,\bar y$ up to simultaneous interchange
and determines the ten positive rational lengths uniquely.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:triple-chart}, $z_1$ is nonreal.  Thus $\tau$ is purely
imaginary and nonzero, and generates $K$.  Conjugation changes its sign
and fixes every coordinate of \eqref{eq:six-coordinates}.  For either
choice of the square root of $d$, the two entries at moving point $i$ are
\[
 \frac{U_i+\tau b_i}{2},\qquad \frac{U_i-\tau b_i}{2}.
\]
Changing the root interchanges the lists.  For clarity put
\[
 (\mathcal U_j,\mathcal B_j)_{j=0}^4\coloneqq
 \big((0,0),(2,0),(U_1,1),(U_2,b_2),(U_3,b_3)\big).
\]
For each $e=ij$, writing $f=f_{ij}$, we obtain the rational quantities
\begin{equation}\label{eq:edge-coordinates}
 \begin{aligned}
 S_e&\coloneqq f+\bar f=\mathcal U_j-\mathcal U_i,\\
 V_e&\coloneqq(f-\bar f)^2=d(\mathcal B_j-\mathcal B_i)^2,\\
 P_e&\coloneqq f\bar f=(S_e^2-V_e)/4.
 \end{aligned}
\end{equation}
The positive root $r_e=\sqrt{P_e}=|f|$ is rational by
Lemma~\ref{lem:triple-chart}.  No division by a trace or by $V_e$ is needed.
\end{proof}

The reconstruction also gives a change of variables for two formal lists.
On a chosen square-root branch with $d\ne0$, denote the entries
$(U_i\pm\tau b_i)/2$ by $z_i^\pm$.  The Jacobian determinant from the
ordered coordinates in \eqref{eq:six-coordinates} to
$(z_1^+,z_2^+,z_3^+,z_1^-,z_2^-,z_3^-)$ is $-\tau/16$.
Indeed, passing from these six outputs to their three pairwise sums
followed by their three differences has determinant $(-2)^3$.  The sums
are $U_1,U_2,U_3$, and the differences $(\tau,\tau b_2,\tau b_3)$ have
Jacobian determinant $\tau/2$ in $(b_2,b_3,d)$ since
$\partial\tau/\partial d=1/(2\tau)$.  The quotient gives the assertion.

In particular the length row is the positive representative with
$r_{01}=1$.  To distinguish these rows from formal length variables, let
$X_5\subset\mathbb P^9$ denote the Zariski closure over $\mathbb Q$ of
the projective length image defined as follows.  Take two formal lists
$y,w$ beginning with $0,1$, with their remaining entries independent and
with no repetitions within either list.  Adjoin roots subject to
\[
 r_{ij}^2=(y_j-y_i)(w_j-w_i)\quad(0\le i<j\le4),\qquad r_{01}=1,
\]
and map to $[r_{ij}]_{i<j}$.  The actual rows arise with $w=\bar y$ and
positive roots.  We count only these rows, not their other sign choices.

\subsection{The two local ranges}\label{subsec:two-ranges}

All logarithms are natural unless a base is indicated.  For each rational
place $v$ take one extension $|\cdot|_v$ to $K$ of the usual absolute value,
with $|p|_p=p^{-1}$ and ordinary complex modulus at infinity.  Use both
readings $|x|_v$ and $|\bar x|_v$ at this same extension, counting both
even when they coincide.

Here is an elementary description of the choices at $p$.  If the two
roots of the quadratic defining $K$ are in $\mathbb Q_p$, the two
embeddings give the two readings, in either order.  Indeed, in any
completion for an extending absolute value, the closure of $\mathbb Q$
is $\mathbb Q_p$, and the generator must equal one of these two roots.
Otherwise the unique absolute value is $|x\bar x|_p^{1/2}$.  To see this,
write $t=x+\bar x$, $n=x\bar x$.  We have $|t|_p\le |n|_p^{1/2}$:
if not, $X^2-X+n/t^2$ has a root in $\mathbb Q_p$ by iterating
$X\mapsto X^2+n/t^2$ from $0$ on the ball $|X|_p\le p^{-1}$, where the
map contracts by a factor at most $p^{-1}$.  This would split the
polynomial of $x$ for $x\notin\mathbb Q$, while the inequality is immediate
for rational $x$.  The norm formula is multiplicative and satisfies the
ultrametric inequality by $|1+t+n|_p\le\max(1,|n|_p)$ applied to the
norm of $1+x$ and then by scaling.  Any extending absolute value is
nonarchimedean (integers have absolute value at most one, so apply the
binomial theorem to large powers).  Unequal readings would therefore
make $|t|_p$ strictly larger than $|n|_p^{1/2}$.  This proves uniqueness.
Thus a change of extension at a place at most exchanges the two entire
lists of readings.

For $x\in K^\times$ define its absolute logarithmic height by
\begin{equation}\label{eq:quadratic-height}
 h_K(x)\coloneqq\frac12\sum_v\big((\log|x|_v)_+
                   +(\log|\bar x|_v)_+\big),\qquad a_+\coloneqq\max(a,0),
\end{equation}
and put $h_K(0)\coloneqq0$.  For $x\ne0$ both readings are units at all but finitely
many primes: outside the denominators of the trace and the numerator and
denominator of the nonzero norm, the two roots of $X^2-tX+n$ have
absolute value at most one and product of absolute value one.
For a reduced rational $a/b$ with $b>0$ the height is
$\log\max(|a|,b)$, since for $a\ne0$ the finite contribution is $\log b$.

Write $\operatorname{rng}$ for maximum minus minimum over the ten edges
$0\le i<j\le4$.  Define
\begin{equation}\label{eq:two-ranges}
 \begin{aligned}
 M_v(\sigma)&\coloneqq
 \operatorname{rng}_{i<j}(-\log|f_{ij}|_v)
 +\operatorname{rng}_{i<j}(-\log|\bar f_{ij}|_v),\\
 M(\sigma)&\coloneqq\sum_v M_v(\sigma).
 \end{aligned}
\end{equation}
The ranges are taken separately, before addition, and neither is halved.
The sums in \eqref{eq:quadratic-height} and \eqref{eq:two-ranges} are
finite and independent of the choices of extensions.

For a fixed pole $c$ the other two anchors do not affect the local ranges.
Indeed, in the common similarity coordinates set
$\delta_v(x,y)\coloneqq-\log|y-x|_v$ for distinct labels.  By
\eqref{eq:triple-chart} the first range in \eqref{eq:two-ranges} is the
range of
\[
 \delta_v(x,y)-\delta_v(x,c)-\delta_v(y,c)
\]
over pairs among the five labels other than $c$.  The omitted summand
$\delta_v(b,c)+\delta_v(a,c)-\delta_v(a,b)$ is constant on those pairs.
The same formula holds in the conjugate reading.  The pole itself enters
the pair-dependent terms.

\begin{lemma}\label{lem:range-height}
For a sextuple as in Lemma~\ref{lem:rational-coordinates} and every finite
edge $e$, we have $4h_K(f_e)\le M$, in particular $4h_K(z_i)\le M$ for
$1\le i\le3$.  At every prime $p$ the two orders of $f_e$ are integers
of the same parity, and
\[
 \sum_{p:M_p>0}\log p\le M/2.
\]
All entries of \eqref{eq:six-coordinates} and \eqref{eq:edge-coordinates}
have height at most $4M+10$.
\end{lemma}
\begin{proof}
For $x\ne0$ the sum over $v$ of $\log|x|_v+\log|\bar x|_v$ is zero by
prime factorization of $x\bar x\in\mathbb Q^\times$.  Consequently
\[
 \sum_v\big(\lvert\log|x|_v\rvert+\lvert\log|\bar x|_v\rvert\big)=4h_K(x).
\]
In each list the entry at $01$ is zero, so the range bounds the absolute
value of every entry.  Apply this to $f_e$, including $f_{0,i+1}=z_i$.

At $p$ put $\operatorname{ord}_p(x)\coloneqq-\log|x|_p/\log p$ for
$x\ne0$.  The two orders sum to $2\operatorname{ord}_p(r_e)$, an even
integer.  If unequal, their minimum is the order of the nonzero rational
trace $S_e$, hence an integer.  If equal, each is half the sum.  Thus
both are integers of the same parity.  When $M_p>0$ some edge has at least
one nonzero order, so the sum of the two absolute orders on that edge is
at least two.  Comparing with $01$ gives $M_p\ge2\log p$.

Finally, the product formula gives $h_K(1/x)=h_K(x)$ for $x\ne0$.
By taking positive parts of logarithms we get
$h_K(xy)\le h_K(x)+h_K(y)$ and
$h_K(x\pm y)\le h_K(x)+h_K(y)+\log 2$, the last constant coming only
from the ordinary triangle inequality at infinity.  Conjugation preserves
height.  Each sum or difference of an edge and its conjugate has height at
most $M/2+\log 2$.  The traces, the squares of the differences, and the
ratios defining $b_i$ thus have height at most $M+2\log 2$, while
$h_K(P_e)\le M/2$.  These imply the stated common bound.
\end{proof}

\subsection{Counting ordered sextuples}\label{subsec:ordered-sample}

For finite $S$ of size $N\ge6$, write $S^{\underline 6}$ for its ordered
sextuples of distinct points and $(N)_6\coloneqq N(N-1)\cdots(N-5)$ for
their number.  At scale $H>0$ put
\[
 \mathcal H_H(S)\coloneqq
 \{\sigma\in S^{\underline 6}:M(\sigma)\ge4H\},\qquad
 \rho_H(S)\coloneqq\frac{|\mathcal H_H(S)|}{(N)_6}.
\]
Equality at the threshold is included.  Distinct indices count separately
even if they yield the same rational row.  This differs from counting in
$S^6$, where there are $N^6$ tuples and repetitions must be treated
separately.

\begin{lemma}\label{lem:sample-restriction}
If $S'$ is a uniform $n_0$-element subset of a finite strict
rational-distance set $S$ with $6\le n_0\le N=|S|$, then
$\mathbb E\rho_H(S')=\rho_H(S)$ for every $H>0$.
\end{lemma}
\begin{proof}
The field of a subset containing a sextuple is the same $K$, since its
similarity coordinates lie in $K$ and include a nonreal point after any
two of its labels are fixed at $0,1$.  Formula~\eqref{eq:triple-chart}
depends only on the selected labels.  Thus restriction preserves both
$u(\sigma)$ and $M(\sigma)$ for each retained sextuple.  Its probability
of retention is
\[
 \binom{N-6}{n_0-6}\bigg/\binom{N}{n_0}=\frac{(n_0)_6}{(N)_6}.
\]
Sum over $\mathcal H_H(S)$ and divide by $(n_0)_6$.
\end{proof}

\section{A common equation in six coordinates}\label{sec:common-six}

\begin{theorem}\label{thm:common-six}
Take a finite list of ordered distinct sextuples, each from a planar set
with rational distances, no three collinear and no four concyclic. Send
the first three points in order to $0,1,\infty$, denote the other images
by $z_i$, and put $\tau=z_1-\bar z_1$. Write
\[
 u=\left((z_i+\bar z_i)_{i=1}^3,
       ( (z_i-\bar z_i)/\tau )_{i=2}^3,\tau^2\right)\in\mathbb Q^6.
\]
For the ten differences $f$ on the finite labels, including $01$, let
$M$ be the sum over rational places of the range of $-\log|f|$ plus
the range of $-\log|\bar f|$, with neither range halved. Use one
extension at each place, $|p|_p=p^{-1}$ and ordinary complex modulus.
If every row satisfies $M\ge 2^{2376330885987}$, there is one nonzero
polynomial over $\mathbb Q$ vanishing at all the $u$, of degree at most
\[
 \Delta=7(800D+3)^{6m+2},\qquad D=2000\cdot2^{28},\quad m=1468865.
\]
\end{theorem}

The models used to prove vanishing can vary even within one list.
Two objects must be shared: the residue characteristic and a formal
polynomial in six Witt rows. We will construct the polynomial without
making any choices of rational points. Throughout, $n=m+1$, $q=p^m$,
$k_p=\overline{\mathbb F}_p$, $E=2^{70}$ and $r=2^{16}$.

\section{Encoding a sextuple by integral polynomial graphs}\label{sec:enc}

We encode the six rational coordinates of a normalized sextuple in two
charts, one integral at every finite place and the other bounded at
infinity. The difficulty is to recover the coordinates by formulas of
controlled degree without imposing any genericity condition on the
sextuple. We use the infinity chart to recover the six coordinates and
an invertible affine transformation to recover one further finite
factor. A single homogeneous polynomial will clear both inversions.

\subsection{Rows and parameters}\label{subsec:enc-rows}

We use the normalization of Section~\ref{sec:normalization}, writing $a_0,a_1,a_\infty$ for the anchors and $z_i$ for the other images.

Put
\begin{equation}\label{eq:enc-u}
 \begin{gathered}
 \tau=z_1-\bar z_1,\quad U_i=z_i+\bar z_i,\quad
 b_i=(z_i-\bar z_i)/\tau,\quad d=\tau^2,\\
 u=(U_1,U_2,U_3,b_2,b_3,d).
 \end{gathered}
\end{equation}
The squared distances to $0,1$ give rational real parts and squared
imaginary parts. Squared distances to $z_1$ then give rational products
of each imaginary part with that of $z_1$, which is nonzero. Thus
$u\in\mathbb Q^6$, $d<0$, and all five labels belong to
$\mathbb Q(\tau)$. Use $b_1=1$ and anchor values $(U,b)=(0,0),(2,0)$.
Index the ten unordered edges by $e$, and orient their differences
$f_e$ arbitrarily, using the same orientation for $\bar f_e$.
At each rational place use one extension of the absolute value, with
$|p|_p=p^{-1}$ and ordinary modulus at infinity. Define
\begin{equation}\label{eq:enc-M}
 M=\sum_v\left(\operatorname{range}_e(-\log|f_e|_v)
             +\operatorname{range}_e(-\log|\bar f_e|_v)\right).
\end{equation}
Both ranges include $01$, of weight zero, and neither is halved.
All logarithms are natural unless a base is specified.

For rational $x$ let $h(x)$ be the logarithm of the larger of the
absolute reduced numerator and the positive denominator, with $h(0)=0$.
On the quadratic field use half the sum over $v$ of the two positive
logarithmic parts for $x,\bar x$. This extends $h$; the product formula
on the rational norm gives $h(1/x)=h(x)$ for $x\ne0$. The triangle
inequalities give $h(xy)\le h(x)+h(y)$ and
$h(x+y)\le h(x)+h(y)+\log 2$. Each edge has height at most $M$ by
the anchor edge. Consequently every entry of \eqref{eq:enc-u} has
height at most $4M+10$.

Throughout this section $M\ge 2^{60}$. Fix
\begin{equation}\label{eq:enc-par}
\begin{gathered}
 m=1468865,\quad n=m+1,\quad D=2000\cdot2^{28},\quad E=2^{70},\\
 r=2^{16},\qquad g=136r,\qquad j_R=2D/500=2^{31},\\
 c_o=2^{40},\quad c=c_o/r=2^{24},\quad H_p=2^{42},\quad d_0=63H_p,\\
 k=2^{72},\qquad l=2^{36},\qquad b=kl=2^{108},\qquad d_{\max}=4b+1.
\end{gathered}
\end{equation}
The padding parameter $H_p$ is independent of the prime. For a
polynomial $F$ write $\|F\|_1$ for the sum of the absolute values of
its coefficients and $\lambda(F)=\log_2\max(1,\|F\|_1)$.

\begin{proposition}[Graph encoding]\label{prop:enc}
For every row as above there are a positive integer $I$ with
$\log I<2^{55}M$ and an indexed family of $34$ graphs with the same
$34$ independent inputs. Their input weights are
\[
\begin{array}{c|ccccc}
 & U_0 & X_f & X_K & S=X_\infty & X_{a,i} \\ \hline
 \text{weight} & c & c-1 & c_o-1 & c & c
\end{array}
\]
where $a=f,\infty$ and the two index ranges have lengths $22,8$.
The outputs $Z,Y$ are integral polynomials homogeneous of weights
$b,4b+1$, respectively, of ordinary degree at most $5b$ and with
$\lambda\le2^{116}$. Two indices are copies of a reference graph.

For every integer $t_0\ge2$ relatively prime to $I$ and every positive
integral power $t$ of $t_0$ satisfying
\begin{equation}\label{eq:enc-window}
 256M\le\log t\le512M,
\end{equation}
the graphs admit a simultaneous rational point. Each input of weight
$w$ is an integer divided by $(t^r)^w$, with numerator of absolute
value at most $(t^r)^w$, and $U_0=1$. For an integer $M'$ we have
\begin{equation}\label{eq:enc-target}
 \begin{gathered}
 q_0=(t^r)^b,\qquad Z=1+M'/q_0,\qquad
 Y=M'^4/(t^r)^{4b+1},\\
 0<2|M'|\le q_0,\qquad \gcd(M',q_0)=1.
 \end{gathered}
\end{equation}
The point lies in the domain of the rational decoder constructed below,
which returns exactly $u$ in the original ordering. For any finite list
of such rows and choices of scales, this recovery commutes with reduction
at every prime outside a single finite set.
\end{proposition}

\subsection{Local scales on the five labels}\label{subsec:enc-scales}
For a subset $C$ of two, three or four finite labels put
\[
 v_C(e)=\mathbf 1_{e\subseteq C}-\mathbf 1_{01\subseteq C}.
\]
Use $c_{01}=0$, $c_e=5.676$ on pairs of movers $z_i$ and $c_e=11.884$
on anchor--mover pairs. Set
\begin{equation}\label{eq:enc-comp}
 \begin{aligned}
 a_C&=-2\left(\sum_e c_e v_C(e)+0.001\right),\\
 500a_C&=88332\,\mathbf 1_{01\subseteq C}
              -\sum_{e\subseteq C}1000c_e-1.
 \end{aligned}
\end{equation}
Indeed $3\cdot5676+6\cdot11884=88332$, so $500a_C$ is integral
of absolute value less than $128000$.

\begin{lemma}\label{lem:enc-gaps}
At each finite prime the two lists in \eqref{eq:enc-M} are a sum of
at most six nonnegative multiples $y_{v,j}$ of directions
\[
 (2v_C,0),\qquad(0,2v_C),\qquad(v_C,v_C),
\]
with the multipliers integral multiples of $\log p$. On each list
the acting clusters are nested or disjoint. There is a fixed menu of
$\ell=16365$ options, including distinguished equal options using only
common directions. At infinity one equal option with three slots and
gaps in $(\log 2)\mathbb Z_{\ge0}$ suffices with error at most
$6\log 2$ per entry. With $C_j$ denoting the cluster of a slot at its
place, we have
\begin{equation}\label{eq:enc-gains}
 M/2-100\le\sum_{v,j}y_{v,j}\le4M,\qquad
 -\sum_{v,j}a_{C_j}y_{v,j}\ge0.0009M.
\end{equation}
\end{lemma}

\begin{proof}
At $p$, in units of $\log p$, corresponding weights have even integral
sum because $f_e\bar f_e$ is a rational square. If unequal, their
minimum is the order of the rational trace, so both weights are
integers in all cases. The weights on each list are ultrametric
similarities: the weight on an edge is at least the smaller of the
weights on the other two sides of a triangle. Split the full label set
into equivalence classes at weights strictly greater than its minimum
pair weight, and recurse on nonsingletons. An internal node has level
the minimum pair weight there. The difference from the parent level
is its gap. Subtraction of the weight at $01$ gives the expansion in
$v_C$ over proper internal nodes. There are at most three, and the sum
of their gaps is between the range and three times the range, by
following a path to a maximum-weight pair.

The odd gaps occur on exactly the same clusters in both lists. To see
this, color the levels modulo two and contract internal edges of equal
color. In the alternating tree the graph of the root color on the
leaves is connected, since all cross-child edges have this color.
The other color has as its components precisely the root children:
each nonsingleton child is connected by its own cross-child edges.
This determines the root color and the partition, and recursion
recovers all surviving clusters from edge parities alone. These are
the proper clusters with odd gap, apart from the root itself.

For unequal lists assign a common unit to each odd gap and half each
remaining gap to its private direction. If a cluster has private
amounts $u',v'$ and common amount $w'$, subtract $\min(u',v')$ from
both private amounts and add twice that minimum to $w'$. This preserves
the lists and the sum of the amounts. For equal lists simply use the
original gaps as common amounts. In either case the total is half
the sum of the two original gap totals.

Complete each hierarchy to a binary one by adding zero gaps. Reserve
one slot for each unshared cluster and two for each shared cluster,
one common and one private with a choice of side. Equal lists have a
separate option with three common slots, padded to six at finite places.
For the count, the number of rooted binary hierarchies on $s$ labels
is $N_s=(2s-3)!!$ with $N_1=1$: insert the last leaf by subdividing
an edge or introducing a new root. In particular $N_5=105$. The sum
over ordered pairs of the number of common proper clusters is
\[
 \sum_{s=2}^4\binom5s(N_sN_{6-s})^2=4185,
\]
by contracting a specified cluster. The sum of the numbers of unordered
pairs of common clusters is $105\cdot3\cdot3=945$: choose two proper
clusters of the first tree; forgetting the third leaves one ternary
node, with three binary resolutions. All three clusters agree in
$105$ ordered pairs. Thus for intersection sizes $0,1,2,3$ the counts
are $7680,2610,630,105$. With side choices and the extra equal options
this gives $7680+2\cdot2610+4\cdot630+8\cdot105+105=16365$.

At infinity replace the common weights by the maximum, over simple
paths between the endpoints, of the least weight on the path. These
are ultrametric similarities by concatenation and deletion of loops.
Each increase is between zero and $\log4$ by the triangle inequality
on paths of length at most four. Recenter at $01$ and round each gap
down to a multiple of $\log2$. The entry error is at most
$\log4+3\log2$. For the original one-list range $R$ the new gap sum
lies between $R-\log4-3\log2$ and $3(R+\log4)$. Together with the
finite estimates this gives the first two bounds in \eqref{eq:enc-gains}.
The two components of each direction sum to $2v_C$. For each fixed
labelled edge the true summed list has total zero over all places by
the product formula on $f_e\bar f_e$. Hence the last quantity in
\eqref{eq:enc-gains} is at least
\[
 0.002(M/2-100)-20\cdot13\cdot6\log2\ge0.0009M.
\]
\end{proof}

In each option take a spanning tree in each block containing $01$
and spanning every cluster of that block internally. Join the trees
of the two children at each binary node, using $01$ where its ends
first meet. Use identical trees for equal options. Direct the three
free links from each mover to its parent towards the anchor edge.
For each link $e$ let $L_e$ be the monomial in the slot scales whose
exponents are the entries at $e$ of that block's directions. Thus each
exponent has modulus at most two. All trees, slot orders and link
orders can be fixed in advance, with links indexed by their child.

\subsection{The two coordinate maps}\label{subsec:enc-charts}
For $a=f,\infty$ take six and three scales $A_{a,j}$ respectively,
and variables $C_a,E_a,R_a$. For an option $i$ let
$R_i=\prod_j A_{f,j}^{500a_{C_j}}$ with zero exponents for unused
slots; denote the corresponding three-scale monomial for the chosen
infinity option by $R_*$. Write
\begin{equation}\label{eq:enc-mult}
\begin{gathered}
 P_a=\prod_j A_{a,j},\quad c_a=C_a/E_a,\quad
 W_a=dc_a^2,\quad V_{a,i}=b_i/c_a,\\
 t_a=P_a^{14}C_aE_a^2,\qquad \mu_a=t_a^gR_a^{j_R},\\
 \Lambda=(t_\infty/t_f)^{g/r}(R_\infty/R_f)^{j_R/r},\qquad
 \mu_f\Lambda^r=\mu_\infty.
\end{gathered}
\end{equation}
Use zero $V$ on the anchors. The formula for $\Lambda$ is a monomial
with integer exponents, preserving signs; no root need be chosen.
The ordinary variables are $u$, the nine scales, the six factors
$C_a,E_a,R_a$ and two finite variables $X,H$. Adjoin inverses of
\begin{equation}\label{eq:enc-den}
 d_1=2^{40}\ell!,\qquad d_2=d\prod_{a=f,\infty}P_a C_a E_a R_a.
\end{equation}
Each individual factor inverse is represented by its complement times
the inverse of the product. This convention includes scalar denominators
dividing $d_1$.

Number the options $0,\ldots,\ell-1$. Let
\[
 \ell_i(X)=\prod_{j\ne i}\frac{X-j}{i-j},\qquad
 [a]=\sum_i\ell_i(X)a_i,\qquad
 \delta(X)=\sum_{i\ \mathrm{not\ equal}}\ell_i(X).
\]
Call the options in the last sum split. Put $J'=\delta(X)/W_f$ and
$K_s=2^{24}$. The finite entries $Z_{f,i}$, in order, are
\begin{equation}\label{eq:enc-finite}
\begin{gathered}
 (A_{f,j})_{j=1}^6,\quad X,\quad P_f^{-K_s}\prod_i(X-i),\quad H,
 \quad W_f,\quad J',\quad \delta(X)(W_f-H^2)/P_f^{14},\\
 C_f,\quad E_f,\quad \mathcal M_X(U,V_f,R_f,0).
\end{gathered}
\end{equation}
The last vector has eight entries. Its affine transformation uses the
last position as a spare. For the transformation and its inverse regard
$J'$ as an independent parameter. Define
\[
 D(x,y)=\begin{pmatrix}x(2-xy)&xy-1\\1-xy&y\end{pmatrix},\qquad
 D(x,y)^{-1}=\begin{pmatrix}y&1-xy\\xy-1&x(2-xy)\end{pmatrix}.
\]
The determinant is $xy(2-xy)+(xy-1)^2=1$. Each such block acts on
the specified position followed by the spare.
\begin{enumerate}
\item Act on $R$ by $D([R_i^{-1}],[R_i])$.
\item On the three $V$ positions in succession act by $D(h,h')$,
where $h=1+\delta(H-1)$ and $h'=1+\delta(HJ'-1)$.
\item In each pair first add $\delta v'$ to $u'$, then subtract
$\delta u'/2$ from $v'$ using the new $u'$. In the two resulting
triples take child minus parent as follows. For depths $3,2,1$ in that
order, and within each depth for mover indices $1,2,3$ in order,
subtract from that mover the interpolation of its current parent entry
in options where it has this depth, using zero in the others. Anchors
have depth zero. At anchor zero both values are zero; at anchor one
use $(2,0)$ in equal options and $(2,-1)$ in split options. The blocks
use their own trees and may operate in parallel.
\item In order on the six positions act by
$D([k_e/L_e],[L_e/k_e])$, using the link of the given child and block
in each interpoland. Take $k_e=1$ in equal options and respectively
$1/2,-1$ in the two split blocks.
\end{enumerate}
Each parent subtraction is an affine shear, since the target never
occurs in the subtrahend. Reverse the stages and their internal orders,
using the displayed inverse blocks, adding back the interpolated parents,
then adding $\delta u'/2$ to $v'$ before subtracting $\delta v'$ from
$u'$. These operations are inverse also away from interpolation nodes.
At a node the parent is read before its own subtraction. At an equal
node the link outputs are $\Delta_e U/L_e,\Delta_e V_f/L_e$, with
$\Delta_e$ denoting child minus parent. At a split node with $H^2=W_f$
and $J'=1/W_f$ they are
\[
 \frac{\Delta_e U+H\Delta_e V_f}{2L_e},\qquad
 \frac{\Delta_e U-H\Delta_e V_f}{2L_e}
\]
on the respective links: the shears send $(u',v')$ to
$(u'+v',(v'-u')/2)$ before the last rescaling. In both cases the
other outputs are $R_f/R_i,0$ on input spare zero.

The full infinity chart consists of the three scales, $C_\infty,E_\infty$,
the six equal link outputs, $W_\infty$ and $R_\infty/R_*$, each
multiplied by $2^{-40}$. We shall retain only eight of these thirteen.

\begin{lemma}[Polynomial bounds for the coordinate maps]\label{lem:enc-map}
With $J'$ independent, the affine matrix and its inverse have absolute
Laurent exponent at most $384036$ in each scale, at most $36$ without
the first stage, total degree at most $60\ell$ in $X,H,J'$, and degree
at most nine in $J'$. The forward chart entries with $J'$ substituted
have integral representatives of degree and $\lambda$ at most $2^{35}$
in the ordinary variables and the two formal inverse slots. The inverse
matrix output has the same bounds in scale and reciprocal-scale letters,
$X,H,J'$, the eight output letters and $d_1^{-1}$.
\end{lemma}

\begin{proof}
Each block or its inverse costs at most three parameter factors. The
first stage costs $3\cdot128000$ in each scale, the last
$6\cdot3\cdot2$. The total parameter degree in $X,H,J'$ is at most
\[
 3\ell+9(\ell+2)+2\ell+9\ell+18\ell<60\ell.
\]
Only the three second-stage blocks use $J'$. For integral representatives
each inverse of a factor, or of $P_a$, costs degree less than $25$ by
\eqref{eq:enc-den}. The selector involving $P_f^{-K_s}$ costs degree
at most $25K_s+\ell$ and log norm at most $\ell\log_2(1+\ell)$.
We have $\log_2d_1\le40+14\ell<2^{18}$, and each Lagrange denominator
divides $\ell!$. Writing an interpolant basis element over $d_1$ costs
numerator norm at most $d_1(1+\ell)^\ell$.

Each matrix parameter has degree and $\lambda$ less than $2^{25}$:
there are at most $6\cdot128000$ scale factors or inverses per
monomial, at most two nested sums of $\ell$ Lagrange terms (including
the substitution for $J'$), and fewer than $100$ extra factors for
scalars and $W_f^{\pm1}$. Indeed the scale complements have norm one;
each Lagrange factor costs less than $2^{20}$ in log norm, and the
only extra scalar divisions in the matrix are halves. The same bounds
apply to the initial vector, shear coefficients and infinity entries.
Adjoin a constant coordinate. There are at most $25$ matrix steps
when disjoint shears act in parallel, at most four terms of at most
three parameter factors per matrix entry, and at most nine intermediate
indices at each multiplication. Thus even
$(1+3\cdot25)2^{25}+25\log_2(4\cdot9)<2^{35}$ suffices for either
bound. The other entries of \eqref{eq:enc-finite} satisfy these bounds
directly. Reversing with $J'$ independent uses no further divisions.
\end{proof}

\subsection{Rational realization}\label{subsec:enc-realize}
\begin{lemma}\label{lem:enc-realize}
There is a choice of rational variables with $d_1d_2\ne0$ for which
the $22$ finite entries are integers of height less than $5\cdot2^{45}M$.
At infinity one of $C_\infty,E_\infty$ is one, one normalized component
on each free link is a recorded signed unit before multiplication by
$2^{-40}$, and $R_\infty=R_*$. Retain the three scales, the other
factor, the three nondesignated components and $W_\infty$, with the
scalar $2^{-40}$, as $Z_{\infty,i}$. They have absolute value at most
one and height less than $2048M$. If $Q$ is the product of the positive
reduced denominators of $1/\Lambda$ and these eight values, counting a
zero with denominator one, then
\begin{equation}\label{eq:enc-Q}
 \log Q<2^{42}M,\qquad
 r\log|\Lambda|\ge(0.0018D-104g)M-2^{60}.
\end{equation}
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:enc-gaps}. At finite places prescribe
$-\log|A_{f,j}|_v=y_{v,j}$ by positive integers; take positive rational
$R_f$ with the order of the selected $R_i$ at each prime. At infinity
start with inverse dyadic powers $A^o_{\infty,j}=\exp(-y_{\infty,j})$
and the corresponding $R_*$. The finite prescriptions have finite
support, since outside finitely many primes all differences are units.
Thus $\sum_jh(A_{f,j})\le4M$ and $h(R_f)\le512000M$.

\emph{Choice of factors.}
At equal primes prescribe
\[
 |c_f|_v=\max_{e\ne01\ \mathrm{in\ the\ tree}}
              |\Delta_e b/L_e|_v.
\]
The maximum is positive by the path from $z_1$ to an anchor. At infinity
use the same rule with the old scales, rounding the maximum up to a
dyadic power within a factor two. At unequal primes prescribe
$|c_f|_v=|\tau|_v^{-1}$. Here $\tau$ belongs to the local rational
field: for an edge with unequal moduli let $w$ be its ratio to its
conjugate or the reciprocal ratio, chosen with $|w|_v<1$. Then
$\tau(1+w^j)/(1-w^j)$ is fixed by conjugation and tends locally to
$\tau$. Thus the prescribed valuations are integral. Outside finitely
many primes the equal maximum is one, since all $b_i$ are integral
there and the path has sum one. Take $C_f,E_f$ to be the positive
coprime numerator and denominator realizing these valuations, and
$C_\infty,E_\infty$ inverse dyadic powers with one equal to one.

Write $G_v=\sum_jy_{v,j}$. At equal places $|\log|L_e|_v|\le2G_v$.
The path of length at most three from $z_1$ bounds the logarithm of the
unrounded maximum below by $-2G_v-\mathbf1_{v=\infty}\log3$, and the
triangle inequality bounds it above by
$2G_v+\sum_{i=2,3}\log^+|b_i|_v+\mathbf1_{v=\infty}\log2$.
At unequal primes the absolute logarithm is $|\log|d|_v|/2$.
Since the six heights are at most $5M$, the sum of absolute logarithms
of the chosen local ratios, including rounding, is at most
$8M+10M+5M+\log 12<24M$. Hence
\[
 h(C_a)+h(E_a)\le24M,\quad h(W_a)\le53M,\quad h(V_{a,i})\le29M.
\]
Before changing the infinity scales we have
\begin{equation}\label{eq:enc-oldgain}
 \log|t_\infty/t_f|\ge-104M,\qquad
 j_R\log|R_\infty/R_f|\ge0.0018DM.
\end{equation}
Indeed the product formula for the finite factors turns the first
loss into at most $14\sum_vG_v+2\cdot24M$ by coprimality and the unit
choice at infinity. For the second expression it gives exactly
$-500j_R\sum_{v,j}a_{C_j}y_{v,j}$.

\emph{Finite integrality.}
At equal primes both true edge differences divided by the corresponding
$L_e$ are units, by the exact list representation. Their sums are
integral and the normalized $V_f$ differences are integral by the
maximum rule. Moreover $|\tau c_f|_v\le1$ by taking the maximum of the
scaled differences between the two lists. At unequal primes $W_f$ is a
unit, so in all cases $W_f$ is a nonzero integer. Write $P=P_f$.
At every prime $P^2U_i,P^2V_{f,i}$ are integral: in the equal case
sum along paths, and in the unequal case each edge in either list
has modulus at most $|P|_v^{-2}$ and $|\tau c_f|_v=1$. Also
$P^{128000}R_f$ is integral. At every unequal prime $p$ we have
$p\mid P$, since a nonzero gap is necessary there.

Choose $1\le H\le P^{40}$ by the Chinese remainder theorem so that
$|H-c_f\tau|_v\le |P|_v^{40}$ at all unequal primes. Choose $X$ to be
the least positive representative congruent to the selected node at
each prime modulo the prime part of
\begin{equation}\label{eq:enc-mod}
 d_1^{200}P^{K_s}|W_f|_\infty^{200}.
\end{equation}
The selector $P^{-K_s}\prod_i(X-i)$ is integral, since at every prime
one factor supplies the required divisibility.

First evaluate the remaining entries at the selected local node. At an
equal node the matrix gives the integral entries just described and
$R_f/R_i,0$; $J'$ and the error entry vanish. At a split node
$J'=1/W_f$ is integral and $W_f-H^2\in P^{40}\mathbb Z_p$. The first
block returns $R_f/R_i$ and zero spare. Each of the next three blocks
has parameters $H,H/W_f$, so it differs from the diagonal with these
entries by a matrix in $P^{40}\operatorname{Mat}_2(\mathbb Z_p)$.
Using the raw $P^2$ bounds, the resulting $V$ positions and spare
differ from $c_f\tau V_f,0$ by elements of $P^{38}\mathbb Z_p$.
At the node the final blocks are diagonal, and the remaining operations
lose at most $P^{12}$ in scale denominators and $2^8$ in scalar
denominators (six link blocks and the pair shears). Since $p\mid P$,
the errors are integral even at $p=2$. The idealized link outputs are
the true differences in their respective lists divided by $L_e$, hence
units. The error entry is integral as well.

To pass from a node to $X$, expand the entries as polynomials in the
selector variable, including the substitution for $J'$. Their local
coefficient denominators divide \eqref{eq:enc-mod}, excluding the
selector already treated. Indeed the matrix uses at most $25$ steps
of three factors, each with at most two scalar or Lagrange denominators
dividing $d_1$ (in the second stage the nested interpolation is that
in $J'$), and at most nine powers of $W_f^{-1}$ overall. The Laurent
bound of Lemma~\ref{lem:enc-map} costs $P^{384036}$, the initial
vector at most $P^{128000}$, and the separate error entry only
$P^{14}$ in scale denominators. These fit \eqref{eq:enc-mod}.
Polynomial subtraction gains the full local congruence modulus, so
the change in each entry is integral. This proves finite integrality.

\emph{Finite heights.}
We have $h(H)\le160M$ and
$h(X)\le200\log d_1+(4K_s+200\cdot53)M\le2^{27}M$.
In the affine matrix, substitution of $J'$ raises the bound on the
$X$ degree to $69\ell$ by Lemma~\ref{lem:enc-map}. The logarithmic
cost of coefficients, including a common scalar denominator, is at
most $2^{40}$: the parameter expansion in that proof has log norm at
most $2^{35}$ in base two before specializing scalar reciprocals, and
putting terms over $d_1^{200}$ costs at most $200\log d_1$ more.
For a Laurent exponent in $[-s,s]$ one pays at most $2s$ times the
height of its argument, by summing the local maxima; for $[0,s]$ or
$[-s,0]$ one pays $s$ times the height. Thus each matrix output has
height bounded by
\[
\begin{aligned}
 2^{40}+M\big(&69\ell\,2^{27}+60\ell\cdot160+9\cdot53
  +2\cdot384036\cdot4\\
 &+512000+6\cdot30\big)<5\cdot2^{45}M.
\end{aligned}
\]
For the selector use $4K_sM+\ell(2^{27}M+\log(2\ell))$; for $J'$
and the error entry use $2^{23}+\ell\,2^{27}M+(53+320+56)M+1$
by the Lagrange numerator estimate. These and the remaining heights
fit the same bound.

\emph{Renormalization at infinity.}
Let $L_e^o$ be the old monomial lengths in the common tree. On each
free link set
\[
 L_e^n=\max(|\Delta_e U|,|\Delta_e V_\infty|),\qquad L_{01}^n=1.
\]
The maximum is positive since
$2\Delta_e z=\Delta_e U+\tau c_\infty\Delta_e V_\infty$.
For every internal node $J$, including the root, write $e(J)$ for
the unique edge connecting its two child trees. With $p(J)$ the
parent of a proper internal node, take
\[
 A_{\infty,J}=L_{e(J)}^n/L_{e(p(J))}^n.
\]
The product along an ancestor chain telescopes to the length divided
by the root edge length; dividing by the analogous product for $01$
gives exactly $L_e^n$. Taking consecutive ratios also recovers the
old scales from their old lengths.

On each free edge $2^{-6}\le|\Delta_e z|/L_e^o\le2^6$. The rounding
rule gives $|\Delta_e V_\infty|/L_e^o\le1$ and
$|\tau c_\infty|\le2\cdot2\cdot2^6=2^8$. Consequently
\[
 2^{-15}<\frac{2\cdot2^{-6}}{257}
 \le\frac{2|\Delta_e z|}{(1+2^8)L_e^o}
 \le\frac{L_e^n}{L_e^o}\le2^7.
\]
The anchor ratio is one. Each scale changes by a quotient of two
such same-edge ratios, hence by a factor in $[2^{-22},2^{22}]$.
The new scales need not be dyadic or at most one. Reset $R_\infty=R_*$
using the new scales. Record a position and sign realizing one signed
unit per free link and designate one factor equal to one, breaking
ties arbitrarily. The eight retained entries have modulus at most one
after multiplication by $2^{-40}$, since $|W_\infty|\le2^{16}$.
Each new length has height at most $35M$: a $b$-difference has height
at most $10M+\log2$ and $h(c_\infty)\le24M$. Thus each new scale
and each normalized link component has height at most $70M$ before
the scalar, giving the asserted bound after scaling.

The loss in the linear combination of \eqref{eq:enc-oldgain} giving
$r\log|\Lambda|$ is at most
$3\cdot32\log2\,(14g+128000j_R)<2^{60}$. Finally $h(t_f)\le128M$,
$h(t_\infty)\le(14\cdot210+48)M$ and
$h(R_\infty)\le128000\cdot210M$. Therefore
\[
 \frac{\log Q}{M}\le
 \frac{(128+14\cdot210+48)g+(512000+128000\cdot210)j_R}{r}
 +8\cdot2048<2^{42}.
\]
This proves \eqref{eq:enc-Q}.
\end{proof}

\subsection{Two inversions and the original six coordinates}\label{subsec:enc-inv}
Fix the choices in Lemma~\ref{lem:enc-realize}. The marked positions
are the six finite scales and $C_f,E_f,W_f$, and the three infinity
scales, the retained infinity factor and $W_\infty$. These fourteen
chart values are all nonzero. For a nonzero rational $z$ write
$\nu(z),\operatorname{den}(z)$ for the absolute reduced numerator and
positive denominator. Define, before choosing $t_0$,
\begin{equation}\label{eq:enc-I}
 I=d_1 Q\,\nu(R_f)\operatorname{den}(R_f)
  \prod_{(a,i)\ {\rm marked}}
    \nu(Z_{a,i})\operatorname{den}(Z_{a,i}).
\end{equation}
These are the actual chart values, including the infinity scalar, not
the graph inputs. Lemma~\ref{lem:enc-realize} gives
\[
 \log I\le\log d_1+\big(2^{42}+2\cdot512000+
  28\cdot5\cdot2^{45}\big)M<2^{55}M.
\]

In the input polynomial ring of Proposition~\ref{prop:enc} invert $S$
and put
\begin{equation}\label{eq:enc-aff}
 x_{a,i}=X_{a,i}/S,\qquad B_*=d_1\prod_{(a,i)\ {\rm marked}}x_{a,i}.
\end{equation}
The first inversion in these affine variables is that of $B_*$. It
supplies $d_1^{-1}$ and every marked reciprocal by complementary
monomials. Call the affine variables, these marked reciprocals and
$d_1^{-1}$ the elementary letters; degree in these letters counts
each occurrence once before taking complements.

\begin{lemma}[Decoder]\label{lem:enc-inv}
There is an integral polynomial $\mathcal P(x)$ with
\begin{equation}\label{eq:enc-poly}
 \deg\mathcal P\le31H_p,\qquad \lambda(\mathcal P)\le2^{63},
 \qquad R_f=\mathcal P(x)B_*^{-H_p}
\end{equation}
for the decoded finite factor. Inverting $\mathcal P$ as well gives
all ordinary variables and both inverses of \eqref{eq:enc-den}, with
the identities
\begin{equation}\label{eq:enc-ids}
 d_1(d_1^{-1})=1,\qquad d_2(d_2^{-1})=1.
\end{equation}
For affine data $x_{\infty,i}=Z_{\infty,i}$ and
$x_{f,i}=\xi Z_{f,i}$ with $\xi\in\mathbb Q^\times$ and the chart
values of Lemma~\ref{lem:enc-realize}, the decoder is defined and
returns the actual ordinary variables, including $u$ and $R_f$.
\end{lemma}

\begin{proof}
\emph{First inversion.}
Undo the infinity scalar by multiplying the eight $x_{\infty,i}$ by
$2^{40}$ and insert the recorded factor one and three signed units.
Set
\[
 R_\infty=R_*,\qquad d=W_\infty(E_\infty/C_\infty)^2.
\]
Multiply each pair of normalized link entries by its monomial $L_e$.
Starting at the anchor values, sum the differences along the tree to
obtain $U_i,V_i^*$. Put $b_i=c_\infty V_i^*$ for $i=2,3$ only and
use $b_1=1$ identically. This recovers \eqref{eq:enc-u} at the stated
data without inverting any matrix coefficient. Off those data the
recomputed $V_{\infty,1}$ equals $1/c_\infty$. The change from the
provisional normalized second component, including the scalar, is
\begin{equation}\label{eq:enc-corr}
 \pm(1-c_\infty V_1^*)\frac{2^{-40}}{c_\infty L_e}
\end{equation}
on a link incident with $z_1$, with plus sign at the child and minus
at the parent, and zero on every other link. The first components
are unchanged. This accounts also for a designated second component
which is not among the eight retained entries.

For the finite positions write $x_W,x_C,x_E$ for the three marked
factor positions and form the unit
\[
 \theta=\frac{x_W x_E^2}{d x_C^2},\qquad y_i=x_{f,i}/\theta.
\]
At the stated data $\theta=\xi$ because $W_f=d(C_f/E_f)^2$.
Read the finite scales, $C_f,E_f,X,H$ from $y$. Apply the reverse
affine transformation to its last eight positions with the stored
$J'$ position of $y$ as an independent parameter, and take the $R$
component for $R_f$. This returns the correct $R_f$ at the specified
data, since there the stored parameter equals the actual one. In
every forward recomputation of \eqref{eq:enc-finite} we instead
calculate $J'=\delta(X)/W_f$ afresh. No equality between these two
parameters is assumed as an identity in free inputs.

\emph{Second inversion.}
By Lemma~\ref{lem:enc-map} the reverse expression has degree and
$\lambda$ at most $2^{35}$ in its formal letters. Each such letter
becomes a monomial of elementary degree at most $100$ and $\lambda$
at most $2^{24}$. Indeed the inverse of an unscaled infinity factor
uses $2^{-40}=\ell!\,d_1^{-1}$ and one marked reciprocal; $d^{\pm1}$
uses at most five such factors or their forward versions. The formulas
for $\theta^{\pm1}$ and $y_i$ or an inverse finite scale add at most
six marked or affine letters. The scalar costs follow from
$\log_2d_1<2^{18}$. There are thus at most $H_p$ letters per term.
For each reciprocal use the complement times $B_*^{-1}$, and multiply
by $B_*^{H_p}$, padding unused denominator powers with $B_*$. Each
complement and each padding factor has degree at most $15$ and log
norm at most $2^{19}$. This yields \eqref{eq:enc-poly}, since the
degree is at most $(1+2\cdot15)H_p$ and the log norm at most
\[
 2^{35}(1+2^{24})+2H_p2^{19}<2^{63}.
\]
At the specified data $B_*$ and $R_f$ are nonzero, hence so is
$\mathcal P$. Invert it and use
\[
 \begin{aligned}
 d_1^{-1}&=\left(\prod_{\rm marked}x_{a,i}\right)B_*^{-1},
 &R_f^{-1}&=B_*^{H_p}/\mathcal P,\\
 d_2^{-1}&=d^{-1}\prod_{a=f,\infty}
       \left(\prod_j A_{a,j}^{-1}\right) C_a^{-1}E_a^{-1}R_a^{-1}.
 \end{aligned}
\]
All remaining reciprocals are products of the first complements and
the indicated monomial inverses. Multiplication proves both identities
in \eqref{eq:enc-ids}. They hold under evaluation into any commutative
ring, including a Witt ring, where the localized elements are units;
they do not hold for arbitrarily assigned free inverse coordinates.
\end{proof}

\subsection{Homogeneous denominators}\label{subsec:enc-clear}
From now on $Z_{a,i}$ in polynomial formulas means the recomputed
retained chart entries. Define
\begin{equation}\label{eq:enc-Daff}
 C_1=S^{32}B_*,\qquad C_u=C_1^{128},\qquad
 \mathcal D_{\rm aff}=S^{d_0}B_*^{H_p}\mathcal P(x).
\end{equation}
To say a polynomial clears an expression means that their product in
the localization is represented by an integral polynomial in the
independent inputs.

\begin{lemma}\label{lem:enc-clear}
All three expressions in \eqref{eq:enc-Daff} are polynomials.
The polynomial $C_u$ clears every coordinate of $u$ and the factor
$2^{-40}/(c_\infty L_e)$ in \eqref{eq:enc-corr}, and
$C_u^{2^{34}}\mid\mathcal D_{\rm aff}$. One copy of
$\mathcal D_{\rm aff}$ clears each individual factor of $d_2$ and its
inverse; two copies suffice for each ordinary variable and each of
the two inverse slots. The following powers of $\mathcal D_{\rm aff}$
clear the indicated expressions:
\[
\begin{array}{c|c}
 \text{expression}&\text{exponent}\\ \hline
 \text{all forward entries, and }c_\infty V_1^*-1&l\\
 \mu_f&2^{32}\\
 \Lambda^r&2^{33}
\end{array}
\]
The log norm of $\mathcal D_{\rm aff}$ is at most $2^{64}$, and each
of the last three cleared expressions, even when padded to $l$ copies,
has log norm at most $2^{114}$.
\end{lemma}

\begin{proof}
An affine polynomial of degree $a$ becomes polynomial on substitution
$x=X_{a,i}/S$ coordinatewise and multiplication by $S^a$, without
increasing the coefficient norm. Since $\deg B_*=14$, $C_1$ clears
each elementary letter: use $B_*x$ for a direct letter and the
complement for a reciprocal. An unscaled infinity value or its marked
inverse costs at most two letters, and an infinity length uses at most
three scales with exponents of modulus at most one. Each path has at
most three links and a constant anchor. Thus $U_i,V_i^*,b_i,d$,
$c_\infty V_1^*-1$ and the factor in \eqref{eq:enc-corr} all have
elementary degree below $128$; $C_u$ clears them.

The affine degree of $B_*^{H_p}\mathcal P$ is at most $45H_p<d_0$.
In dividing $\mathcal D_{\rm aff}$ by $C_u^{2^{34}}=C_1^{2^{41}}$
the remaining affine degree is at most
\[
 14(H_p-2^{41})+31H_p=76\cdot2^{41},\qquad
 d_0-32\cdot2^{41}=94\cdot2^{41}.
\]
This proves divisibility and shows that one copy clears any elementary
polynomial of degree at most $2^{41}$. For $R_f$ and $R_f^{-1}$ the
affine products after clearing are respectively $\mathcal P^2$ and
$B_*^{2H_p}$, of degrees at most $62H_p$ and $28H_p$, both at most
$d_0$. All other individual factors and their inverses are elementary
products. In particular $R_\infty^{\pm1}$ uses at most $3\cdot128000$
infinity scales or inverses. In the formula for $d_2^{-1}$ group
everything except $R_f^{-1}$ into one product: its elementary degree
is at most
\[
 32\cdot128+6\cdot128000<2^{41},
\]
using the bounds in Lemma~\ref{lem:enc-inv} for the finite factors.
This product takes just one copy and the isolated $R_f^{-1}$ one
more. The other inverse slot is elementary. This proves the two-copy
bound including the composite inverse.

Lemma~\ref{lem:enc-map} now gives the forward entries with
$2\cdot2^{35}=l$ copies, using unused copies to pad terms of lower
degree. For the last two entries of the table count individual factors
directly in \eqref{eq:enc-mult}: the costs are at most $87g+j_R<2^{32}$
and $2(87g+j_R)<2^{33}$, respectively. This uses $\Lambda^r$ as a
ratio of multipliers, not $r$ repetitions of a general recomputation.

For the norm estimate, $H_p\log_2d_1+2^{63}<2^{64}$ suffices for
one unused copy. For an elementary product of degree at most $2^{41}$
as used here, its scalar and addition costs before complements are
less than $2^{60}$: each unscaled infinity factor or inverse uses at
most $2^{19}$ bits, the finite monomials use at most $2^{24}$ each,
and the only path sums have at most four terms. In particular the
large elementary group above uses at most $32$ short monomials and
$3\cdot128000$ infinity factors. After taking complements there is
an additional cost at most $2^{41}2^{19}$, and the remaining
denominator factors cost at most $2^{64}$. Thus $2^{72}$ bounds the
log norm for one cleared group, also for the two direct products
involving $R_f^{\pm1}$. A twice-cleared slot costs at most
$2\cdot2^{72}$. Submultiplicativity and the coefficient one-norm
bound in Lemma~\ref{lem:enc-map} now give
\[
 2^{35}+2^{36}2^{72}<2^{114}
\]
for a cleared recomputation including all unused copies. The same
estimate covers the individual-factor products and the path expression.
\end{proof}

\subsection{The dependent quotient and the common point}\label{subsec:enc-point}
\begin{proof}[Proof of Proposition~\ref{prop:enc}]
Set
\begin{equation}\label{eq:enc-pad}
\begin{gathered}
 A_f=U_0-S,\qquad A_\infty=S,\qquad T=A_f/X_f,\\
 P_*=X_f^c A_f S^{H_p-c},\qquad
 \mathcal D=P_*\mathcal D_{\rm aff}.
\end{gathered}
\end{equation}
Here $A_a$ is a summand, not one of the scales $A_{a,j}$. The quotient
$T$ has weight one but is not an input. Work initially with $X_f,A_f$
inverted as well. The two complements are
\begin{equation}\label{eq:enc-both}
 TP_*=X_f^{c-1}A_f^2 S^{H_p-c},\qquad
 P_*/T=X_f^{c+1}S^{H_p-c}.
\end{equation}
The padding has weight $c(c-1)+c+c(H_p-c)=cH_p=k-cd_0$.
The affine variables have weight zero, so $\mathcal D$ has weight $k$.

Take the following $32$ residuals $\rho_i$ with the indicated weights:
\begin{equation}\label{eq:enc-rho}
\begin{array}{c|c|c}
 \rho_i & \text{number} & w(\rho_i)\\ \hline
 S^r-TX_K\Lambda^r &1& c_o\\
 X_{a,i}-A_a Z_{a,i}&30& c\\
 c_\infty V_1^*-1&1&0
\end{array}
\end{equation}
There is no residual for $U_0-A_f-S$, which vanishes identically.
Define $F_i=\mathcal D^l\rho_i/S^{w(\rho_i)/c}$ and adjoin
$F_{33}=F_{34}=0$. For $1\le i\le34$ the graph equations are
\begin{equation}\label{eq:enc-graphs}
 Z=U_0^{b/c}+\mathcal D^l+F_i,\qquad Y=T\mathcal D^{4l}.
\end{equation}
The $l$ copies used in Lemma~\ref{lem:enc-clear} do not use any
padding, even for a term of maximum degree. Thus the entire factor
$P_*^l$ remains available. By \eqref{eq:enc-both} it clears the
quotient, and $H_p-c>r$ allows the additional division by at most
$S^r$. Hence the graphs are defined by integral polynomials on the
whole input space, including $X_f=0$, $S=0$ or $A_f=0$, although the
decoder is only defined on its localization. In particular both
$T\mathcal D^{4l}$ and $\mathcal D^l/T$ are polynomial.
The output weights are $b,4b+1$; positive integral input weights give
ordinary degrees at most $5b$. Each expanded $A_f$ costs at most one
bit of log norm. Allowing for the two extra summands, the quotient
complement and expansions of the padding, a common log norm bound is
\[
 2^{114}+10+4l\,2^{64}+4l+2<2^{116}.
\]

Use $I$ from \eqref{eq:enc-I}. Given $t_0,t$ as in the proposition,
choose by the Chinese remainder theorem
\[
 0<N_f<Qt_0,\qquad N_f\equiv t^{c_o}\pmod Q,\qquad
 N_f\equiv1\pmod{t_0}.
\]
The moduli are coprime and the residue is nonzero modulo $t_0$, also
when $Q=1$. Put, using the actual rational chart values,
\begin{equation}\label{eq:enc-numerators}
 \Gamma=N_\infty=t^{c_o}-N_f,\qquad
 K'=\Gamma/\Lambda,\qquad B_{a,i}=N_aZ_{a,i}.
\end{equation}
Since $Q\mid\Gamma$, $K'$ and the infinity numerators are integers;
the finite entries are already integral. By \eqref{eq:enc-Q} and
$M\ge2^{60}$ we have $\log|\Lambda|>\log t$, since
\[
 0.0018D-104g-1-512r=29360123/5>0.
\]
Also $\log N_f<(2^{42}+512)M$ and $2^{42}+512<256(c_o-r)$.
Thus $N_f\le t^{c_o-r}$, $0<\Gamma\le t^{c_o}$ and
$|K'|\le t^{c_o-1}$. We have $|B_{a,i}|\le t^{c_o}$: at infinity
use $|Z_{\infty,i}|\le1$, and for the finite entries use
$2^{42}+512+5\cdot2^{45}<2^{48}=256c_o$.

Take the input point
\begin{equation}\label{eq:enc-input}
 (U_0,X_f,X_K,S,X_{a,i})=
 \left(1,\frac{N_f}{t^{c_o-r}},
 \left(\frac{K'}{t^{c_o-1}}\right)^r,
 \frac{\Gamma}{t^{c_o}},\frac{B_{a,i}}{t^{c_o}}\right).
\end{equation}
Since $rc=c_o$, these have the claimed numerators at the indicated
weight denominators, including any zero numerators; $U_0$ can equally
be written with denominator one. We have $x_{a,i}=B_{a,i}/\Gamma$,
so Lemma~\ref{lem:enc-inv} applies with $\xi=N_f/\Gamma$. All chart
entries recompute correctly, and $c_\infty V_1^*=1$. Also
$A_f=N_f/t^{c_o}$, $T=t^{-r}$ and
\[
 TX_K\Lambda^r=t^{-r}(\Gamma/t^{c_o-1})^r=S^r.
\]
Thus every residual vanishes.

Write $B/\Gamma$ for the array of the thirty affine entries at this
point. Define
\begin{equation}\label{eq:enc-M0}
 M_0=\Gamma^{d_0}B_*(B/\Gamma)^{H_p}\mathcal P(B/\Gamma),\qquad
 M'=\big(N_f^{c+1}\Gamma^{H_p-c}M_0\big)^l.
\end{equation}
The degree bound in Lemma~\ref{lem:enc-clear} gives $M_0\in\mathbb Z$
by homogenization. At each prime dividing $t_0$, $N_f,\Gamma$ have
residues $1,-1$, respectively. All marked affine values, $d_1$ and
$R_f$ are units there by \eqref{eq:enc-I}. Thus
$\mathcal P=R_f B_*^{H_p}$ is a unit, as are $M_0$ and $M'$.
These quantities are also nonzero over $\mathbb Q$. At the point
\[
 P_*=\frac{N_f^{c+1}\Gamma^{H_p-c}}{t^{c_oH_p}},\qquad
 \mathcal D=\frac{N_f^{c+1}\Gamma^{H_p-c}M_0}{(t^r)^k}.
\]
The coefficient bound and the bounds for $B,\Gamma$ give
$\log|M_0|\le c_od_0\log t+2^{64}\log2$. Since
\[
 (c+1)(c_o-r)+(H_p-c)c_o=c_oH_p-r,
\]
the numerator of $\mathcal D$ has log modulus at most
$(rk-r)\log t+2^{64}\log2<rk\log t-1$ by \eqref{eq:enc-window}.
Raising to the $l$th power gives $0<2|M'|\le q_0$ and coprimality
with $q_0$. Substitution in \eqref{eq:enc-graphs} proves
\eqref{eq:enc-target}.

Finally, for a finite list fix the choices separately on every row.
Exclude primes dividing any original slot denominator, any denominator
in the chosen rational data, or any numerator of a required nonzero
factor of the decoder or multipliers. In particular exclude primes
dividing $d_1,I,t,N_f,\Gamma,M_0,q_0+M'$ on any row. The last integer
is nonzero by \eqref{eq:enc-target}. No nonvanishing is required of
an unmarked chart numerator. This is a finite exclusion. The identical
powers of $t$ in $X_{a,i}$ and $S$ cancel in $x_{a,i}=B_{a,i}/\Gamma$
also for zero entries. All inversions and the recovery of $u$ therefore
commute with reduction outside this set.
\end{proof}

\subsection{Interface with the six-row auxiliary}\label{subsec:enc-interface}
In particular Proposition~\ref{prop:enc} applies to every row of an
arbitrary finite list satisfying
\[
 M\ge2^A,\qquad A=2376330885987,
\]
including equality, without an upper cutoff. Neither the fields nor the
trees, signs or scales need agree across rows. The simultaneous point
is common to the graphs of one row. What is preserved across the list
is the meaning of the six original coordinates on the base digits,
not a choice of their higher digits.

\section{Projection of translated Witt zeros}\label{sec:witt}
We next separate the elimination needed for a common rational polynomial from the problem of making one auxiliary polynomial vanish at specified lifts. Our derivative-ideal argument follows the Witt elimination method of \cite[Lemma 6.3]{Vojta}; we include the proof to make explicit both the prime dependence and the degree after projection.

For a prime $p$ let $k=\overline{\F}_p$. Use $r$ rows of $s$ digits each, numbered from zero, and write $P=p^{s-1}$. The weight of digit $j$ is $p^j$ and $|I|$ denotes the weight of a multi-index. Write $X_0$ for the tuple of all base digits. The sum $X+_W Y$ is defined row by row by reduction of the universal addition laws making
\[
 w_j(X)=\sum_{a=0}^j p^a X_a^{p^{j-a}}
\]
additive over the integers. For clarity, these laws and the analogous product laws have integral coefficients. In the integral polynomial ring let $\phi$ raise the variables to the $p$th power. The desired ghost components $b_j$ of a sum, negative or product satisfy $b_j\equiv\phi(b_{j-1})\pmod{p^j}$. If the earlier digits $c_a$ are integral then $c_a^p\equiv\phi(c_a)\pmod p$, and raising to the power $p^{j-1-a}$ improves this congruence to modulus $p^{j-a}$ by the binomial formula. Hence $b_j-\sum_{a<j}p^ac_a^{p^{j-a}}$ is divisible by $p^j$, giving $c_j$. The ring identities follow by triangular inversion of the ghosts over $\Q$ before reduction. Addition in digit $j$ is the sum of those digits plus terms in earlier digits, homogeneous of weight $p^j$. Multiplication is separately homogeneous of weight $p^j$ in each operand, by the same recursion.

Put $D_I F(X)=[Y^I]F(X+_WY)$ and let $\ind_x F$ be the minimum weight with $D_I F(x)\ne0$, or infinity for the zero polynomial. Index is additive on products by multiplication of lowest terms. Weight decreases by at least $|I|$ under $D_I$; index decreases by at most $|I|$ since associativity and homogeneity express $D_JD_I$ as a linear combination of $D_L$ with $|L|=|I|+|J|$.

\begin{lemma}\label{lem:ideal}
For fixed positive integers $r,s,a$, for all sufficiently large primes, every nonzero $F$ of weight at most $aP$ satisfies
\[
 0\ne B(X_0^P)\in(D_I F:|I|\le 2rsP)
\]
for some ordinary polynomial $B$; powers on tuples are coordinatewise.
\end{lemma}
\begin{proof}
At length one take $F$. At length at least two eliminate the last digits one row at a time. For last digit $Y$ let $D$ be the invariant derivation extracting the linear coefficient of the penultimate increment. Then $D^p=\partial_Y$. Indeed the $p$th iterate is again an invariant derivation in characteristic $p$. On the subgroup supported in the last two digits $z,Y$ of this row, the ghost recursion gives $D=\partial_z-z^{p-1}\partial_Y$. Its $p$th iterate takes $Y$ to $-(p-1)!=1$ in $k$ (pair nonzero residues with their inverses), and annihilates $z$. This verifies equality at the origin on all digits, as the other digits are fixed on this subgroup. Translation invariance gives equality everywhere; last-digit shifts alone are ordinary shifts.

Let $G$ be the current polynomial of weight at most $uP$, $e=\deg_Y G\le u<p$. The rows $G,DG,\ldots,D^eG$ are independent as polynomials in $Y$ over the rational function field of the other remaining digits. The derivation preserves that field and sends $Y$ into it. A first dependence would make the preceding span stable under $D$, hence contain all $\partial_Y^jG$ for $0\le j\le e$, independent by degree. No previously removed digit is used, since the eliminations are on different rows. Take the coefficient determinant in $1,Y,\ldots,Y^e$. It is nonzero of weight at most $u(1+u)P$. Adding to its constant column the other columns times the respective powers of $Y$ shows that it belongs to the ideal of these rows. By the product rule and composition this step adds at most $uP/p$ to the derivative weight used on $F$. Starting at $u=a$ and iterating $u\mapsto u(1+u)$ for $r$ steps, take $p$ larger than the sum of the input bounds. The resulting polynomial $G'$ in the shorter rows $U$ costs at most $P$ in derivative weight.

Write $G'=\sum_{I_j<p}U^I G_I(U)^p$ by perfection, with each exponent restricted. Translate by $Z$ and reduce modulo the individual $Z_j^p$. In this quotient $(U+_W Z)^I$ form a basis over $k[U]$: subtracting $U$ ordinarily from the Witt sum gives an invertible triangular change in $Z$ preserving the ideal of $p$th powers in both directions, followed by constant shifts. The factors $G_I(U+_W Z)^p$ reduce to $G_I(U)^p$. Thus each such power is a polynomial combination of translated coefficients of $G'$ of weights at most $r(P-1)$, the maximum surviving weight. For shorter-row coefficients one sets the last increments to zero, which does not change the extracted coefficients. Take $G_I\ne0$; its weight is at most the final fixed factor times $P/p$. Apply induction to $G_I$ and raise the resulting identity to the $p$th power. The $p$th power of a translated coefficient is the coefficient with multi-index multiplied by $p$ for the $p$th power polynomial. Total derivative weight is at most $P+r(P-1)+2r(s-1)P\le2rsP$. The induction imposes only further fixed prime thresholds.
\end{proof}

\begin{lemma}\label{lem:compress}
Let $\mathcal T$ be a set of points in the $rs$ digits. Suppose for positive integers $\gamma,N$ the ideal generated by polynomials of weight $\le\gamma$ and index $\ge\gamma/N$ throughout $\mathcal T$ contains a nonzero polynomial in the base digits only. For $t=r(s-1)$ there is a nonzero polynomial $R$ in the base digits with ordinary order at least some $\eta>0$ on the projected set and degree at most $N(N+2)^{t+1}\eta$.
\end{lemma}
\begin{proof}
Write the base polynomial as $B_0=\sum v_i g_i$ with the indicated generators $v_i$. Bound all cofactor weights by an integer $c\ge0$ and set $L=\gamma+c$, $D=(N+2)L$. Use increments $Y$ with base digits zero. Columns are their $b$ monomials of weight $\le D$. Over $k(X)$ select a basis greedily from the coefficient rows of
\[
 u(X+_WY)Y^\alpha,\quad \wt u\le y,\quad \ind_xu\ge y/N\ (x\in\mathcal T),\quad y+|\alpha|\le D,
\]
preferring larger nonnegative integer $y$ and then smaller $|\alpha|$. There are finitely many priority levels, at each of which one extends the preceding basis to the span so far. At $y=0$ the choices $u=1$ already span.

The determinant $R$ is in the base variables. Replace each shift $Y^\alpha$ by the corresponding monomial in the positive digits of $X+_WY$. All corrections have lower $Y$-weight, hence are in the earlier span at the same $y$ and do not change the determinant. The new rows are translates of $u(X)X^\alpha$; the coefficient matrix factors into their coefficient matrix in positive digits over the base ring and the translation matrix on positive-digit monomials. The latter is unitriangular by weight, as its highest increment part is the original monomial. Thus $R\ne0$ depends only on $X_0$.

Each chosen row has $y+|\alpha|\ge D-L$. Otherwise multiplication by $B_0(X)=B_0(X+_WY)$ expresses the row up to a nonzero scalar over $k(X)$ by earlier rows: use $v_i u$ at level $y+\gamma$ and expand $g_i(X+_WY)$ at shift cost at most $c$. In a column with $|\beta|\le L$ a nonzero entry requires $\alpha\le\beta$ componentwise and has index at least
\[
 y/N-|\beta|+|\alpha|\ge ((N+1)L-|\alpha|)/N-L+|\alpha|\ge L/N.
\]
There are at least $b/(N+2)^t$ such columns by coordinatewise floor division of the exponents by $N+2$. Consequently $\deg R\le bD$ and its index is at least $\eta=bL/(N(N+2)^t)$. As base addition is ordinary, this is the required ordinary order.
\end{proof}

\begin{theorem}\label{th:project}
Fix positive integers $r,s,A$. For all sufficiently large primes $p$, if $F\ne0$ has weight $\le AP$, the base projections of $\{x:\ind_x F\ge P\}$ lie on one nonzero polynomial of degree at most
\[
 (r+1)(A+3)^{r(s-1)+2}.
\]
\end{theorem}
\begin{proof}
Put $N=A+1$, $\gamma=AP$. Apply Lemma~\ref{lem:ideal} to $F^{2rsN+1}$ with fixed weight factor $(2rsN+1)A$. In every product-rule term one factor has derivative weight $<P/N$, hence weight at most $\gamma$ and index at least $P-P/N=\gamma/N$ on the test points. Lemma~\ref{lem:compress} gives $R$ with $\deg R\le K\eta$, $K=(N+2)^{r(s-1)+2}$. Choose a power $Q$ of $p$ larger than $\eta$, and let $i=\lceil rQ/\eta\rceil$. Write
\[
 R^i=\sum_{I_j<Q} X_0^I H_I(X_0)^Q.
\]
Translating at a projected point and reducing modulo each increment's $Q$th power gives zero, since the order is at least $rQ>r(Q-1)$. Ordinary shifted monomials with exponents below $Q$ form a basis there, so every $H_I$ vanishes at the point. A nonzero one has degree at most $iK\eta/Q\le(r+1)K$.
\end{proof}

\section{A grid test uniform in the order}\label{sec:gridtest}
The large-prime threshold in Theorem~\ref{th:project} depends on the weight factor. We record a distinct estimate where the order can be chosen \emph{after} the prime. It will be used to interpolate on polynomial graphs.

\begin{lemma}\label{lem:one}
Fix $s,N\ge1$. For every sufficiently large prime in terms of $s,N$, simultaneously for all integers $h'\ge1$, a nonzero polynomial in one row of weight at most $Nh'P$ has at most $(N+3)^{s+1}$ distinct base digits of points of index at least $h'P$.
\end{lemma}
\begin{proof}
Take a power $Q$ of $p$ at least $h'$ and $i=\lceil(4N+5)Q/h'\rceil$. Write $F^i=\sum_{I_j<Q}X^I G_I(X)^Q$. Every $G_I$ has weight at most $\gamma=(4N+6)NP$. At a test point $x$ write also
\[
 F(x+_WY)^i=\sum_{J_j<Q}Y^J H_J(Y)^Q.
\]
Each $|J|<2QP$, so disjoint exponent residues give minimum weight at least $(ih'P-2QP)/Q\ge(4N+3)P$ for each $H_J$. Substitute $Y=(-_Wx)+_WX$ and expand $((-_Wx)+_WX)^J=\sum_I X^I A_{JI}(X)^Q$ with the same residue convention. Uniqueness gives
\[
 G_I(x+_WY)=\sum_J A_{JI}(x+_WY)H_J(Y).
\]
Thus every $G_I$ has index at least $(4N+3)P$ there.

Choose a nonzero $G_I=G$. Apply Lemma~\ref{lem:ideal} to $G^{2s+1}$ with fixed weight factor $(2s+1)(4N+6)N$. Some factor in every derivative term has derivative weight $<P$, so the corresponding derivative of $G$ has index at least $(4N+2)P\ge\gamma/(N+1)$. Apply Lemma~\ref{lem:compress} with $N+1$ in place of $N$ and count univariate roots with multiplicities. There are at most $(N+1)(N+3)^s$ distinct projected roots, as required.
\end{proof}

\begin{proposition}\label{prop:gridtest}
Fix $s\ge1$ and positive integers $N_i$ for a finite nonempty list of rows. For all sufficiently large primes let $A_i$ contain more than $(N_i+3)^{s+1}$ distinct base digits of length-$s$ vectors, retaining at least one vector per digit. If every monomial of a nonzero polynomial has separate row weights $d_i'$ satisfying $\sum_i d_i'/N_i\le B$, some point of the product of the retained sets has index at most $B$.
\end{proposition}
\begin{proof}
For one row of weight at most $d$ put $h'=\lfloor d/N_i\rfloor+1$. If all indices exceed $d/N_i$, the $P$th power has index at least $h'P$ and weight at most $Pd\le N_i h'P$, contradicting Lemma~\ref{lem:one}. For several rows choose a monomial of maximum first-row weight $d$ in the first row, with coefficient a nonzero polynomial in the remaining rows. By induction its translation at appropriate samples there has a nonzero term of weight at most $B-d/N_1$. Extract that increment coefficient in the translation of the whole polynomial in those rows. This gives a nonzero first-row polynomial of weight at most $d$. The one-row bound costs at most $d/N_1$, and translations on separate rows commute.
\end{proof}

\section{The common auxiliary}\label{sec:auxiliary}
\subsection{A polynomial independent of the configuration}

\begin{lemma}\label{lem:cv-aux}
For every sufficiently large $p$ there is a nonzero formal polynomial
$F_p$ over $k_p$ in six length-$n$ Witt rows of digit weight at most
$800Dq$ (digit $j$ has weight $p^j$). For either decoded chart $a$,
let the Witt rows satisfy the two inverse identities of the decoder
over an ultrametrically valued extension of $k_p$, trivial on $k_p^\times$. Suppose
every entry of that chart has
\[
 s_\beta(X)=\max_{0\le j\le m}(p^{-j}\log|X_j|-j\beta)\le\beta,
 \qquad \beta\ge0.
\]
Then for every $G=[Y^I]F_p(u+_W Y)$ of increment weight $|I|<q$,
including $I=0$,
\begin{equation}\label{eq:cv-chart}
 q^{-1}\log|(\mu_a)_0^qG|\le(E-r)\beta.
\end{equation}
This includes multiplicative ultrametric seminorms by passage to the
fraction field modulo the kernel, provided the denominators are units.
\end{lemma}

\begin{proof}
We give the construction and its dimension estimate in detail. In this
proof only put $B=Dq$. Work on two blocks of three independent Witt
points with anchors $0,1$. For a cluster $C$ of two to four of the five
labels set
\[
 \begin{gathered}
 v_C(f)=1_{f\subset C}-1_{01\subset C},\quad
 a_C=-2\left(\sum_f c_f v_C(f)+.001\right),
 \\ (c_{01},c_{\rm pair},c_{\rm anchor})=(0,5.676,11.884).
 \end{gathered}
\]
Here pair means two moving labels and anchor means exactly one fixed
label. Thus
\[
 500a_C=88332\,1_{01\subset C}-\sum_{f\subset C}1000c_f-1
\]
is integral of absolute value below $128000$. On a tree containing $01$
and spanning $C$ internally take the three free differences as coordinates.
The private test multiplies these links by Witt powers $A^{2v_C(f)}$
in just one block, the common test by $A^{v_C(f)}$ in both. After
multiplication by $A_0^{Ba_C}$ we require polynomiality, i.e. no negative
power of the base of $A$. A final test substitutes $TV_i$ for the three
differences between blocks in sum and difference coordinates, $T^2=W$,
and forbids negative powers of $\sqrt{W_0}$, including odd ones.

\smallskip\noindent\textit{The filtered count.}
Use level $jp^j$ in digit $j$, level zero on Laurent base powers.
The Witt level estimates apply since $p>2m+10^5$: sums, products,
unit inverses and the root with prescribed base root do not increase
the digit level bounds. In particular the last two operations use only
the geometric and binomial series through degree $m$ after dividing out
the Teichm\"uller base; the zero-base ideal has power $n$ zero.
For a polynomial space in $d$ rows use the mass
\[
 Z_0^{-d}\int_0^\infty\dim V_{\le t}\,e^{-t/B}\,dt/B,
 \qquad Z_0=B Z_+,\qquad Z_+=\prod_{j=1}^m(1-e^{-jp^j/B})^{-1}.
\]
A level-adapted basis contributes $e^{-\ell/B}/Z_0^d$ per vector of
level $\ell$. Products in disjoint rows multiply masses, by independence
of tensor products of leading level forms. Loss under a linear test is
integrated rank on the cutoffs, so upper bounds by counting target
monomials apply also after restriction. Intersections cost at most the
sum of the losses. For nested kernels one can thin to prescribed
nondecreasing cumulative budgets not exceeding their masses: choose a
common basis adapted to the flag and levels by lifting adapted bases of
successive quotients with their induced filtrations. At each step take
unused available vectors up to the next budget increment. The shortfall
per step is at most $Z_0^{-d}$, the largest atom.

When extracting a coefficient in one group of rows and retaining a
spectator subspace in the others, expand first in a level-adapted basis
of the latter. At cutoff $t$ its vector of level $l$ leaves at most
$t-l$ for the extracted terms: independent top parts preclude cancellation
at the maximal sum level. This explains the product of the spectator
mass and the active rank bound even when the source is a proper subspace.

At fixed row weight $d'$ the base exponent is determined by the positive
digits. Their mass divided by $Z_+$ is the distribution function at
$d'/B$ of $\sum_{j=1}^m h_j\lfloor E_j/(jh_j)\rfloor$, $h_j=p^j/B$,
for independent standard exponentials $E_j$. Removing floors adds less
than $2/D$ and gives the maximum of $m$ standard exponentials in law:
successive spacings of the ordered sample have independent rates
$m,m-1,\ldots,1$ by the memoryless property. Use
\[
 h=14.2,\quad x=d'/B-h,\quad g(x)=\exp(-e^{-x}),\quad
 \epsilon=.00005,\quad N=4000,\quad i=\lfloor N(x+4)\rfloor.
\]
For $x\ge-4$ the distribution function is between $g(x-\epsilon)$
and $g(x+\epsilon)$, by $-u/(1-u)\le\log(1-u)\le-u$,
$1<me^{-h}<1.000001$, $e^{4-h}<.000038$ and
$1.000001/(1-.000038)<e^\epsilon$. Write $U_i,V_i$ for the upper
and lower bounds at the right and left bin endpoints, rounded outwards
as specified in the certificate. Take $V_i=0$ below zero. Each full
bin has $B/N$ weights; $1000,N\mid D$.

Impose lower offsets $a_0=5.295$ at both anchors, $b_0=-.516$ on mover
differences, upper offset $x<13.818$ on the initial star, and sum cap
$\kappa=37.555$ per block. Write
\[
 a=9.295N,\quad b=3.484N,\quad c=17.818N,\quad K=49.555N.
\]
Index sum $\le K-3$ suffices for the cap and $\le K$ is necessary.
Before mixed tests and descent kill projections with any offset below
$-4$ in the coordinates used. Each costs at most
$6\cdot185^6g(-3.99995)<10^{-7}$ by the total weight bound
$2(3h+\kappa)B$ and the positive-array count. Use identical trees on
both sides of common tests.

For each tuple of affected weights one may set one affected residual
row to the Witt unit, counting only negative scale powers. Indeed on
inverting its base one can absorb an appropriate root of that pivot
into the scale and divide the other affected rows by the pivot. The
compensation changes by a unit independent of the scale. This localization
and root extension are injective. Separate homogeneity in the residual
rows before fixing a pivot separates the tuples; the tests are equivalent
for any choice of pivot. The scale weight fixes its Laurent base exponent,
so the positive scale array replaces one row array, with no extra weight
index. With $j$ affected links per block, sign $s$, and
$y=\sum_f(c_f-.4h)v_C(f)$, the private scale weight divided by $B$ is
$(1+\lambda_1)h+2s\sum x-2(y+.001)$, where $\lambda_1=.6$ for $j=2$
and $.2$ otherwise. The common weight is the average. At bin sum $i$ put
\[
 z_i=\exp\left(-\lambda_1h/2+y+.001-
 s((i+j1_{s<0})/N-4j)+\epsilon\right).
\]
The negative-power tail is at most $1-e^{-t}$ for $t<50$ and one
otherwise, with $t=z_i^2$ privately and $t=z_i z_k$ in common. Indeed
at the scale threshold $C_*$ in units $B$ we have
$me^{-C_*}\le1.000001e^{-2\epsilon}t$; for $t<50$ use
$1.000001/(1-50/m)<e^{2\epsilon}$. For common tails always use the
increasing majorant $P_3(t)=t-t^2/2+t^3/6$, by Taylor's inequality and
$P_3(50)>1$.

\smallskip\noindent\textit{One and two movers.}
In one row start with successive weight prefixes in bins $0,\ldots,c-1$.
Subtract both minima and, on the surviving bins, both positive anchor
tails and the negative singleton tail at zero. Translation preserves
prefixes and levels. In units of $1/N$ the lower bound through bin $i$ is
\[
 \sum_{k=0}^i V_k-2\left(\sum_{k<a,\ k\ge0} U_k+10^{-18}\right)
 -\sum_{a\le k\le i}(2\,\mathrm{tail}_{+,k}+\mathrm{tail}_{-,k}),
\]
where the tails use lines 2 and 6 of the table below. The allowance covers
$21Ng(-3.99995)$. Take the running maximum with zero and thin the nested
kernels to its increments divided by $N$, denoted $R_i$. Call the selected
space $U$ and write $L=\sum R_i$. Every element of group $i$ has bins at
most $i$ at either anchor. Use triple products of assigned sum $\le K-3$;
their mass is at least the corresponding sum of products of $R_i$ minus
$3c\cdot20^2/Z_0$, since $L<20$.

We detail the parent count used after replacing one mover by its
difference from another. If both have orders at least $d_a=(h+a_0)B$
at each anchor, at fixed child weight $d'$ the parent has order at least
$\max(d_a,2d_a-d')$ at each anchor. Indeed the change preserves minimum
total weight at each center, and the original parent factor still has
order $d_a$. For two-center order $d_P$, order positive-digit arrays
lexicographically from the highest digit down. Translation preserves the
leading array, translating just its base coefficient. At positive-array
weight $u$ this coefficient must be divisible by both distinct base
linear factors to power $(d_P-u)_+$. Thus a leading monomial of total
weight $d''$ requires $u\ge2d_P-d''$ and $d''\ge d_P$. Gaussian
elimination at each cutoff counts distinct leading monomials; one must
not first project to a single parent weight. The argument iterates for
several rows by taking coefficients in the preceding rows. In bin $l$
the ordinary parent factor is therefore
$M_l=(U_l-V_{2a-l-1})_+$ for $l\ge a$, zero otherwise. For child bin
$i<a$ replace $a$ in this formula by $A_i=2a-i-1$.

In the pair span of assigned sum $\le t$ impose the child minimum and
private pair test. The child is a leaf, so its weight cannot exceed the
old child weight. The actual child and parent bin sum is at most $t+1$
by the total cap before rounding. At child bin $i<c$ charge $f_i=U_i$
if $i<b$, otherwise the minimum of $U_i$ and the private tail of line 1.
The parent orders persist in the target since the test acts on the child
alone. With convolution denoted by $*$, and superscripts splitting $f$
at $a$, the loss is at most
\[
 10^{-6}+N^{-2}\sum_{k=0}^{t+1}\left[(f^{\ge}*M)_k+
 1_{k\ge2a-1}\{(f^<*U)_k-(f^<*V)_{4a-3-k}\}\right].
\]
Indeed at $l=k-i$ the reflected subscript is $2A_i-l-1=4a-3-i-k$.
The allowance covers omitted child offsets below $-4$. Let $S_t$ be
the prefix of $R*R$ through $t$, and $b_t$ the running maximum of zero
and $S_t$ minus this loss. The nested pair kernels have mass at least
$b_t-40c/Z_0$. Thin as above to nested spaces $D'_t$ of mass at most
$b_t$ and at least $b_t-40c/Z_0-(t+1)/Z_0^2$ (truncate negative budgets
to zero). For each mover of group $i$ require its coefficient to be in
$D'_{K-3-i}$ on the other pair. Each requirement is a direct sum over
an adapted active basis; intersection of all three costs at most
\[
 3\sum_i R_i(S_{K-3-i}-b_{K-3-i})+o(1).
\]
All thinning errors tend to zero as $p\to\infty$ for fixed $c,K$.
Extraction at actual bin $i$ still leaves spectators in $D'_{K-3-i}$
since only groups of index at least $i$ contribute.

\smallskip\noindent\textit{The scale tests.}
In a star at either anchor, both singleton regularities are available:
for the negative test at the other anchor use
$1+A^{-2}X=A^{-2}(A^2+X)$. At fixed weight $d'$ the leading positive
array of weight $u$ satisfies
\[
 u\le\min(d',e_++2d',e_--2d'),
\]
where $e_\pm$ are the respective base compensations. In fact specialize
the residual row to one. Digit $j>0$ of $A^t$, $t=\pm2$, has leading
term $t A_0^{(t-1)p^j}A_j$ plus terms in lower digits, by the Witt
product law. The same leading array survives with base exponent
$e_\pm+td'-u$, necessarily nonnegative. This applies also on every
nonpivot after a simultaneous substitution, since its private scaling
commutes with that substitution and subsequent coefficient extraction
in the simultaneous scale. Thus we can count leading arrays with both
caps, in the source and on all nonpivots. Let $T_i$ be the minimum of
$U_i$ and the two upper distribution bounds for these caps, using
$g(h/5+2s((i+1_{s>0})/N-4)-2(y_s+.001)+\epsilon)$,
$y_+=6.204$, $y_-=-12.400$. Their arguments before displacement are
positive. For $k$ links omit a largest upper factor by choosing that
pivot: the remaining product is at most $\prod T_i^{1-1/k}$.

Here is the full table. Products in the last columns are convolutions;
$S=U|_{[a,c)}$, $W=U|_{[b,c)}$ denote restricted arrays (not the selected
space), and $T$ is supported in $[a,c)$. The last column is summed
through $K-i$ at affected sum $i$, with the modifications below.
\[
\begin{array}{c|rrr|cc}
 \#&s&j&1000y&\text{affected}&\text{spectators}\\\hline
 3&+1&1&-4&W&MR\\
 6&+1&1&6204&S&R^2\\
 1&+1&2&-12&W^2&M\\
 6&+1&2&12404&T^2&R\\
 2&+1&3&18600&T^3&1\\
 3&-1&1&-12400&S&R^2\\
 3&-1&2&-24804&T^2&R\\
 1&-1&3&-37212&T^3&1
\end{array}
\]
For clusters of movers alone link the children to a mover parent and
the parent to zero. For one anchor use its star, and for two anchors
scale the excluded movers negatively in the zero star. The offsets are
obtained by counting internal edges with pair offset $-.004$ and anchor
offset $6.204$. A child is a leaf, so both its upper cap and its imposed
difference minimum apply.

Keep the low projections in their specified tree coordinates. For the
pole test in the full star at $e=1$, write $\omega_f$ for an unscaled
mover and $\zeta_f$ for its link. The full pullback reconstructs the
mover as $X_f=e+_W\zeta_f$. To undo this on the resulting target
polynomial substitute $\zeta_f\leftarrow\omega_f-_W e$; thus
$g(e+_W\zeta_f)$ becomes $g(\omega_f)$. This amounts to attaching
just these spectators to zero in each tested block. The affected links
retain exponents $2v_C(f)$ privately and $v_C(f)$ in common, and the
compensating power $A_0^{Ba_C}$ is unchanged.

In either direction digit $j$ uses only digits of index at most $j$,
with weight at most $p^j$ by Witt homogeneity, hence level at most
$jp^j$. The target isomorphism thus preserves both upper cutoffs and
acts coefficientwise in the scale, commuting with projection onto the
forbidden Laurent powers. The tests have identical kernels and ranks
on every original source cutoff, even after restriction to preceding
kernels; no selected space need be translation invariant. At a fixed
affected weight tuple the inverse commutes with recentering affected
rows, specializing their pivot and extracting affected-row or scale
coefficients, since these operations use disjoint variables. Apply it
before reading coefficients in the original adapted spectator basis
or taking exact spectator weight components: translation need not
commute with the latter projections. We use the original spectator
flags and assigned indices. At line 1 for $i<a$ replace the spectator prefix by
\[
 N^{-1}\sum_{k=0}^{K-2a+1}(U_{A_i+k}-V_{A_i-1-k})
 \sum_{j\le K-2a+1-k}R_j.
\]
At lines 2 and 6 use $b_{K-3-i}$. For line 3 the basic parent minimum
persists from the original parent at both centers. In these rules each
CDF bin for one link contributes a factor $1/N$; $R_i,b_t$ already
include their mesh factors.

Privately lines 1, 2, 6 are already paid. On line 3 take the smaller of
the source and the source times the tail divided by $U_{\lfloor i/j\rfloor}$
(a largest pivot has at least this upper factor). On lines 4, 5, 7, 8
take the smaller of the source and the tail times the same convolution
with each $T$ replaced by its entrywise power $1-1/j$. Multiply by the
spectator prefix. Tensor the surviving block with itself. In common use
the following later and earlier block factors $m_i,m'_i$, including their
spectator prefixes. Order sums increasingly except on line 6, where
the order is reversed. On lines 1 and 3 use the source factors in both
blocks, dividing the later one by $U_{\lfloor i/j\rfloor}$. On lines 2
and 6 use $1$ for the later affected factor and $T_i$ for the earlier
one, retaining both mesh factors. On all other lines use the entrywise
power $1-1/(2j)$ in both convolutions, omitting no further factor.
The raw bound per choice is
\[
 \sum_i m_i\sum_{k\preceq i}(2-1_{k=i})m'_k P_3(z_i z_k).
\]
The factor two exchanges blocks; one orientation suffices at equal sums.
All operations are on upper bounds, including pivot omission before
summing, and respect the level cutoff.

\smallskip\noindent\textit{Credit for conditions on the other movers.}
Let $P,N_-,A_+$ be the raw totals on lines $1,4,7$ together, line 6,
and line 2 respectively. Put $I=57417$, the first nonzero assigned
index. For one mover let $F$ be the two line-2 active charges with
$a\le i,k<I$, without spectators, before the final rounding of the sum.
Put $\sigma=F/L^2$. First impose all common low projections. Impose
the tests of lines $1,4,7$ grouped by the complementary mover $i$, with
actual losses $p_i$; then the negative singleton tests with losses $n_i$;
then the two positive tests per mover in order with losses $a_i$.
The pair tests act on the indicated two movers alone, including the
negative test on the excluded pair.

For fixed $i$ the starting space lies in two active copies of $U$ times
$D_i=D'_{K-3-I}\otimes D'_{K-3-I}$, where $K-3-I=140800$.
The tests charged to $p_i$, to $n_j$ with $j\ne i$ and to $a_j$ with
$j<i$ act, after the target identification, as identities on the two
active factors tensored with maps on $D_i$. Write $D_i^0$ for the joint
kernel of those maps on $D_i$ and $H_i$ for the mass of $D_i$ minus
that of $D_i^0$. Deleting intervening tests enlarges each retained
source at every cutoff. The retained ranks thus sum to at most the
joint rank on the cutoff of the entire tensor product. Its kernel is
the same cutoff of $U\otimes U\otimes D_i^0$, by expansion in a basis
of the active factors. Integrating and multiplying masses yields
\[
 p_i+\sum_{j\ne i}n_j+\sum_{j<i}a_j\le L^2 H_i.
\]
On the indicated square of bins the smaller spectator space $D_i$ lies
in each budgeted pair product, by nestedness. The two tests charged to
$a_i$ now act only on the active factors, so each extracted spectator
coefficient lies in $D_i^0$. Using an adapted basis at the remaining
level, we can therefore subtract $H_i$ from the spectator upper bound
on that square. This saves $F H_i$ in the same rank upper bound; it
does not require a lower bound on any pole rank. Hence
\[
 a_i\le A_+/3-\sigma\left(p_i+\sum_{j\ne i}n_j+\sum_{j<i}a_j\right).
\]
Iterating for the partial sums of the $a_i$ gives weights
$r_i=(1-\sigma)^{3-i}$. Since $0\le\sigma\le1/3$, the resulting
coefficients $1-\sigma r_i$ on $p_i$ and
$1-\sigma\sum_{j\ne i}r_j$ on $n_i$ are nonnegative. Using $p_i\le P/3$,
$n_i\le N_-/3$ saves at least
\[
 \sigma\{(1-\sigma+\sigma^2/3)(P+2N_-)+(1-\sigma/3)A_+\}
\]
from the raw total. Other lines retain their raw bounds by restriction.

\smallskip\noindent\textit{Descent and nonvanishing.}
Change to the three sum and three difference rows. Fix the difference
weights $B(h+x_i)$ and pivot at a largest $x_i$ in the substitution
$TV_i$, $T^2=W$. Inverting the pivot base replaces $T,W,V_j$ by
$TV_i,WV_i^2,V_j/V_i$, so this detects all forbidden powers. The $W$
weight is half the total difference weight. The unfloored maximum law
and the union bound give tail $\le e^{-h/2-\sum x_i/2+\epsilon}$.
The other difference factors cost at most the product $G(x)$ of the
two smallest $g(x_i+\epsilon)$. The sum rows have orders at least
$B(h+2a_0-x_i)$ at zero and two: in centered coordinates the two old
orders add in total weight and the sum-difference change preserves it.
Thus for positive-array weights $B(h+R_i')$ the leading sum offsets
are at least $4a_0-2x_i-R_i'$ by the two-center argument. The remaining
normalized count of triples of weights is at most
\[
 (2\kappa-12a_0+3/B+\textstyle\sum x_i+\sum R_i')_+^3/6
\]
by covering their mesh points with rightward cubes under the enlarged
sum cap. Put $l_0=1/7$, $j_0=1/2-l_0$. Use $t_+^3\le(21/e)^3e^{l_0t}$
and $2\kappa-12a_0+3/B<11.571$. For each independent positive array
the maximum density is at most $me^{-u}\exp(-(m-1)e^{-u})$ on $u\ge0$.
Dropping floors and substituting $(m-1)e^{-u}$ gives
\[
 \mathbb E e^{l_0R_i'}\le
 \frac m{m-1}((m-1)e^{-h})^{l_0}\Gamma(1-l_0)
 \le1.000001\Gamma(1-l_0).
\]
For the differences, $G$ is coordinatewise nondecreasing. Rightward
cubes and a shift by $\epsilon$ bound the mesh sum of
$e^{-j_0\sum x_i}G(x)$, normalized by $B^3$, by
\[
 e^{3j_0(\epsilon+1/B)}\frac{6\Gamma(3j_0)}{j_0}
 \int_0^1 \frac{t^{2j_0-1}}{(1+t)^{3j_0}}\,dt.
\]
Indeed exponentiating the negatives of the shifted coordinates gives
the density $\prod u_i^{j_0-1}$ times the exponential of minus the sum
of the two largest $u_i$. In the order $u<v<w$ integrate out $u$, then
set $v=tw$ and integrate out $w$. For the certificate expand
$(1+t)^{-3j_0}$ about $t=1$: term $k$ after integration is
$2^{-3j_0}(3j_0)_k\mathrm B(2j_0,k+1)/(2^k k!)$, with rising factorial.
The successive ratio $(3j_0+k)/(2(2j_0+k+1))<1/2$ justifies the stated
tail allowance.

The exact comparisons in Section~\ref{sec:cv-certificate} give input
$>24.5187$, private loss $<8.5206$, net common loss $<247.8956$ and
descent loss $<7.339$. The square of the input less private loss and
$.001$, minus net common loss, descent and another $.001$, exceeds
$.67$ even with these rounded bounds. In fact the last interval in
the certificate, computed before this rounding, lies above $.675$.
The allowances cover at most $30$ low
projections per stage and the vanishing thinning errors for sufficiently
large $p$. Above level $10mB$ even the ambient mass is at most
$168^6e^{-5m}2^{6m}<.01$: at most $(168B)^6$ choices of base exponents
remain, and replacing $B$ by $2B$ in the discount increases each
positive-digit geometric series by at most two. The remaining mass
through level $10mB$ exceeds $.665$, so the intersection contains a
nonzero polynomial of level at most $10mB$.

Block interchange preserves this space: private spaces are identical,
the common tests are independent of pivot, and interchange negates the
differences. Square a nonzero interchange eigenvector. This doubles the
compensations, removes odd base-root powers by sign invariance, and gives
weight $\le4(3h+\kappa)B<400B$ and level $\le20mB$. Single tests hold on
any adapted tree: every path representing an internal edge stays internal,
so after factoring out its old scale power all remaining exponents are
nonnegative. For simultaneous scales invert all other scale bases in
each test. Intersection of the resulting Laurent rings removes every
base denominator. For common scales on identical trees path addition
acts separately on sums and differences, so intersection also works
with descent, by inverting the square base for the scale tests and the
scale bases for descent. The level bound persists. By homogeneity each
scale costs at most $(512+800)B$ in weight, and all remaining rows
together at most $800B$: a link has scale exponent of magnitude at most
two, and a residual difference $TV_i$ costs its original weight in $V_i$
and half that weight in $W$.

In the unscaled zero star set the first normalized difference to one.
The resulting polynomial in the three sums, two ratios and the square
is $F_p$. It is nonzero since on the open set of unit first difference
we can recover the original two blocks by using that difference as $T$
and dividing the other differences by it. This is a formal substitution
on a dense open set, not a test on a finite set of values.

\smallskip\noindent\textit{Uniformity under the decoder.}
Here we use the chart formulas and matrix degree bounds of the graph
construction. Put $g_*=136r$, $j_R=2D/500=2^{31}$,
$P=P_a$, $c_a=C_a/E_a$, $t_a=P^{14}C_aE_a^2$,
$\mu_a=t_a^{g_*}R_a^{j_R}$. The normalized differences $V_i=b_i/c_a$
and square $W=dc_a^2$ give the same descent since $b_1=1$. The six
finite or three infinity scales and their assigned clusters have exactly
the compensations above: a scale contributes exponent
$(500a_C)j_Rq=2Ba_C$. Constant normalizations are units of size zero.
Write $s_1'=s_\beta$, $s_8'=s_{8\beta}$. Both obey the sum and product
bounds by the level estimates, and
\[
 s_8'(X)\le\max(\log|X_0|,s_1'(X)-7\beta).
\]
When the base attains the size, inversion negates it by the finite
geometric series after factoring out the Teichm\"uller base.

For the finite chart first suppose $\log|P_0|\ge-\beta$. Each inverse
scale costs at most $6\beta$ in $s_8'$. Inverting all but the first
matrix stage recovers sums and normalized differences; inverting all
stages recovers $R_f$. The matrix bounds with independent $J'$ give
respectively
\[
 (1+60\cdot16365+36\cdot36)\beta\le1100000\beta,
 \quad(1+60\cdot16365+36\cdot384036)\beta\le20000000\beta.
\]
Otherwise $s_8'(P)\le-\beta$ by $s_1'(P)\le6\beta$. The selector
$P^{-2^{24}}\prod_{i=0}^{16364}(X-i)$ forces exactly one $|X_0-i|<1$;
the bases are distinct. Hence $s_8'(X)\le0$ and the other $X-i'$ have
inverse size zero. Thus $X-i=P^{2^{24}}Z'$ with $s_8'(Z')\le\beta$.
In affine coordinates $\mathcal M_i\mathcal M_X^{-1}-1$ is divisible
by $X-i$ keeping $J'$ fixed. After division, multiplication by $P^{800000}$
clears all scale exponents leaving degree at most $1600000$ in each
scale and $120\cdot16365$ in $X,H,J'$ together, by the two matrix bounds.
Before division the size is at most
\[
 (1-(2^{24}-800000)+6\cdot1600000+120\cdot16365)\beta\le0.
\]
The node output therefore has size at most $\beta$. Its first stage
gives $R_f/R_i$ of size at most $\beta$ with zero spare, and at an equal
node the six normalized entries are already the true ones.

At a split node write $\delta_X$ for the selector sum of split basis
polynomials. It has unit base of modulus one, inverse size zero, and
$s_8'((1-\delta_X)/P^{14})\le\beta$ by divisibility by $X-i$.
The chart entries $J'=\delta_X/W$ and $\delta_X(W-H^2)/P^{14}$ give
$|W_0|\ge e^{-\beta}$ and $s_8'((W-H^2)/P^{14})\le\beta$. For
$e'=1-H^2J'=1-\delta_X+(W-H^2)J'$ we obtain
$s_8'(e'/P^{14})\le2\beta$. Inverting stages four through two, $P^{12}$
clears the scale factors (at most six factors of exponent magnitude
two on the spare). The resulting scale degree is at most $24$ per scale,
the constant stage costs zero and at most nine factors of size $2\beta$
occur in the second-stage inverse. Thus $P^{12}U_i,P^{12}V_i$ have size
at most $(1+144+18)\beta\le200\beta$. Replacing the three second-stage
blocks by $\operatorname{diag}(H,HJ')$ changes their entries by terms
among $He',-e',e',0$ up to sign. Telescope the replacements: the raw
rows absorb $P^{12}$, and $P^2/L_f$ for each final link denominator
has degree at most $24$. The error costs at most $(2+18+200+24)\beta$.
With zero incoming spare the modified six outputs are the split links
using $H$, hence of size at most $500\beta$.

Pass to the completion and give the digits of six independent perturbation
rows $Z''$ the Gauss radii $\exp(-100\beta p^j)$. The Gauss norm is
multiplicative by taking the largest lexicographic maximizing term in each
factor. Perturb the original slots by Witt addition of $t_a Z''$, keeping
all ancillary parameters and $b_1$ fixed. The changes in sums and $V_i$
have $s_1'\le0$, and $s_1'(\widetilde W)\le\beta$, since
$t_a/c_a=P^{14}E_a^3$, $t_a c_a^2=P^{14}C_a^3$. Changes in normalized
links with $H$ held fixed cost at most $\beta$: $P^{14}/L_f$ is polynomial
of degree at most $96$ and at most four other factors occur. This also
applies to the infinity chart, where the normalized constant slots and provisional designated links are constant
units and $R_\infty=R_*$. Recomputed links need not be constant off the solution; the preceding bound applies to their corrections as well. Thus equal nodes and infinity use common
descent; the first finite branch uses unscaled descent.

In the split case $s_8'((\widetilde W-H^2)/P^{14})\le10\beta$ and
$|\widetilde W_0-H_0^2|<e^{-\beta}$ by the strict base bound on $P$,
even at $\beta=0$. The Gauss constant term gives
$|\widetilde W_0|\ge e^{-\beta}$. Newton iteration from $H_0$ preserves
the modulus and squares the relative error, giving a root $a'$ closer to
$H_0$ than $|H_0|$. Lift it to a Witt root $T'$ by the binomial expansion
in $[a']^{-2}\widetilde W-1$, of size at most zero by the extra tilt.
Both $T'$ and $H$ have size at most $\log|a'|$ and
$|a'+H_0|=|a'|$, so $(T'+H)^{-1}$ costs at most $\beta/2$. Correct
both signs of the split links by
\[
 \frac{\pm1}{2}(P^{12}\widetilde V_f)\frac{P^2}{L_f}
 \frac{\widetilde W-H^2}{P^{14}}(T'+H)^{-1}.
\]
This exact difference-of-squares correction costs at most
$(200+24+10+1/2)\beta$, leaving the $500\beta$ bound intact.

In all branches, charging level once at rate $8\beta$, the compensated
bound on $\log|(R_a)_0^{j_Rq} F_p(\widetilde u)|$ is
\[
 [160m+800\cdot1100000+6(512+800)+200000]B\beta.
\]
Indeed at selected nodes the remaining ratio costs at most $\beta$ before
exponentiation, and in the raw branch $.004\cdot20000000<200000$.
For increment weight $j<q$, Gauss extraction costs $100j\beta$.
Substitute $t_a^{-1}Y$ for the perturbation variables, costing at most
$j s_0(t_a^{-1})$ by separate homogeneity. With $l_t=\log|(t_a)_0|$
we have $l_t\le87\beta$, $s_0(t_a)\le(87+m)\beta$ and
$s_0(t_a^{-1})\le m(87+m)\beta+n\max(0,-l_t)$ by the geometric series.
Restoring $nq l_t$ in log size leaves total extraction cost at most
$300n^2q\beta$; $g_*\ge n$ and the remaining multiplier costs at most
$87g_*q\beta$. Finally
\[
 D(160m+800\cdot1100000+6(512+800)+200000)+300n^2+87g_*\le E-r.
\]
This proves \eqref{eq:cv-chart}, including the constant coefficient.
\end{proof}

\section{The two graph ideals and the auxiliary coefficients}
\label{sec:dep-quotient}

We shall pass from the auxiliary estimate in the two charts to an ideal
in the polynomial ring of all the digits.  The quotient defining the
finite chart can have absolute value greater than one in this argument.
We use that its product with the finite input is a difference of two
bounded rows.  On the other chart we compare powers, so that we need
no choice of a root in a valued field.

Fix the parameters
\[
\begin{gathered}
 m=1468865,\quad n=m+1,\quad D=2000\cdot 2^{28},\quad E=2^{70},\quad r=2^{16},\\
 c_o=2^{40},\quad c=c_o/r=2^{24},\quad H_p=2^{42},\quad d_0=63H_p,\\
 k=2^{72},\qquad l=2^{36},\qquad b=kl=2^{108}.
\end{gathered}
\]
Let $p>2m+10^5$ be a sufficiently large prime for the common auxiliary
estimate, put $q=p^m$ and write $k_p=\overline{\mathbb F}_p$.
All row operations below are in the ring $W_n$ of length-$n$ $p$-typical
Witt vectors. We write $H_j$ for digit $j$ of a row $H$, starting at
zero, and $\bar H\coloneqq H_0^q$. We use parentheses, as in $(U_0)_0$,
when a subscript already belongs to the name of a row. The map
$H\mapsto\bar H$ is a ring homomorphism over any base of characteristic
$p$, since projection to digit zero is a ring homomorphism there and
$q$ is a power of $p$.

\subsubsection{Form degree and translated order}

Give an input row of weight $d_i$ the digit degrees $d_i p^j/q$,
$0\le j\le m$. We call the resulting grading of the polynomial ring
the form grading. In contrast, we measure order at a center $z$ by
expanding a digit polynomial $P$ as $P(z+_W V)$ in independent
increment digits. The order is the minimum weight of a term with
nonzero coefficient, with $+\infty$ for zero. In active rows the
increment weights are $p^j/q$, independently of $d_i$. When only
some rows are active, we may require the bound coefficientwise in
the inactive increments, giving those increments weight zero. This
implies the bound with inactive increments set to zero. We prove the
graph bounds in the coefficientwise sense; for the errors in the
active coordinates the two expansions agree because they are
independent of the inactive rows. At a fixed center, order bounds add
under products and the smaller bound persists under sums, by expansion
in the same polynomial ring.

\begin{lemma}\label{lem:dep-digits}
Let $H$ be a polynomial in Witt rows with constant Witt coefficients
over a commutative $k_p$-algebra. If $H$ is homogeneous of row weight
$d$, then $H_j$ is a form of degree $dp^j/q$. For arbitrary $H$ in
active rows and any center $z$, every monomial of digit $j$ of
\[
 H(z+_W V)-_W H(z)
\]
has increment weight at least $p^j/q$. In particular, substitution of
such centered differences for increment rows preserves any lower
bound on translated weight when the substituted digits are assigned
weights $p^j/q$.
\end{lemma}

\begin{proof}
For the digit laws use ghosts
$g_j(X)=\sum_{i=0}^j p^i X_i^{p^{j-i}}$. We recall why one can use
their triangular recursions before reduction. On the polynomial ring
over $\mathbb Z$ in the digits let $\phi$ raise each variable to its
$p$th power and fix the integers. For a sequence $a_j$ satisfying
$a_j\equiv\phi(a_{j-1})\pmod {p^j}$ the recursion $g_j(W)=a_j$
gives integral polynomials $W_j$. Indeed $W_0=a_0$, and, given the
previous digits, $\phi(W_i)\equiv W_i^p\pmod p$. Raising a congruence
modulo $p$ to the $p^t$th power gives a congruence modulo $p^{t+1}$
by the binomial theorem. Thus
\[
 \sum_{i<j}p^i W_i^{p^{j-i}}\equiv \phi(g_{j-1}(W))\pmod {p^j},
\]
as required for the division by $p^j$. The ghost sequences of the
variables satisfy the congruence, and it persists under addition,
negation and multiplication. Identities in these universal digits
can be checked on ghosts over $\mathbb Q$ by triangularity and then
specialized.

Temporarily give each digit weight $p^i$ at index $i$. In the recursion
for a sum or difference the output at index $j$ is jointly homogeneous
of weight $p^j$ in the two arguments. For a product the output has
weight $p^j$ separately in each argument, since the product of the
two ghosts has this bidegree and the lower-digit correction terms
have the same bidegree by induction. These laws give the assertion
about form degree by evaluating each row monomial and then summing
monomials of equal weight. Zero is homogeneous in every degree.

Expand the centered difference in the Witt ring by distributivity.
Every remaining row monomial contains at least one increment row.
In digit $i$ of such a product, separate homogeneity gives increment
weight at least $p^i/q$, since the fixed factors have weight zero.
The joint homogeneity for sums preserves this lower bound. Substituting
these digit polynomials in an increment monomial can only increase
its minimum weight, which proves the last assertion.
\end{proof}

\subsubsection{Division in Witt rows}

For a nonarchimedean valued extension of $k_p$ with absolute value
trivial on $k_p^\times$, put
\[
 s_d(N)\coloneqq\max_{0\le j\le m}
 \bigl(p^{-j}\log|N_j|-jd\bigr),\qquad d\ge0,\qquad \log 0=-\infty.
\]
We shall use a single change of $d$ for an entire product of inverses.

\begin{lemma}\label{lem:dep-division}
Over any commutative $k_p$-algebra, the ideal of Witt rows with zero
base digit has $n$th power zero. A row $C$ is a unit if and only if
$C_0$ is a unit. Writing $[x]=(x,0,\ldots,0)$, one then has
\begin{equation}\label{eq:dep-clear-digit}
 [C_0]^n(P/C)=P\sum_{i=0}^{n-1}(-1)^i[C_0]^{n-1-i}(C-[C_0])^i.
\end{equation}
Over a valued field as above, for every $d\ge0$ we have
\[
 s_d(N\pm M)\le\max(s_d(N),s_d(M)),\qquad
 s_d(NM)\le s_d(N)+s_d(M).
\]
If $N_0\ne0$, $s_0(N)\le\nu$ and $s_0(NZ_i)\le\nu$ for each of a
family of rows $Z_i$, then for $j_N=\log|N_0|$ and $d=\nu-j_N$
we have
\[
 d\ge0,\quad s_d(N)=j_N,\quad s_d(N^{-1})=-j_N,\quad s_d(Z_i)\le d.
\]
\end{lemma}

\begin{proof}
Write $V$ for insertion of a leading zero, with the input one digit
shorter. The identities
\[
 ([x]M)_j=x^{p^j}M_j,\qquad N=[N_0]+V(N'),\qquad
 V(N')M=V(N'\mathrm{Fr}(M))
\]
follow on ghosts, where $N'_i=N_{i+1}$ and the shorter Frobenius
has ghosts $g_{i+1}(M)$. These shifted ghosts satisfy the congruences
in the proof of Lemma~\ref{lem:dep-digits}. Moreover
$\mathrm{Fr}(M)_i\equiv M_i^p\pmod p$ universally. Indeed
$g_{i+1}(M)$ differs from $g_i((M_a^p)_a)$ by a multiple of $p^{i+1}$,
and the lower digits already congruent modulo $p$ contribute differences
divisible by $p^{i+1}$ by the same binomial calculation. Division by
$p^i$ gives the assertion. In characteristic $p$ this Frobenius
therefore preserves leading zeros up to truncation. By extracting a
shift from one factor at a time, rows starting at indices $i,j$ have
product starting at least at $i+j$, hence zero if $i+j\ge n$.
This proves nilpotence. A unit must project to a unit. Conversely,
divide by $[C_0]$ and use the finite geometric series for the inverse
of $1+[C_0]^{-1}(C-[C_0])$ to obtain \eqref{eq:dep-clear-digit}.

For the size inequalities assign a digit of index $i$ the additional
level $ip^i$, extended additively on monomials. At output index $j$
the sum and difference laws have level at most $jp^j$ by joint weight
and triangularity. The product law has the same upper bound in
characteristic $p$. To see this, write
\[
 NM=[N_0]M+V(N'\mathrm{Fr}(M)).
\]
The first summand satisfies the bound directly. For $j>0$ apply
induction to digit $j-1$ of the shorter product. When expressed in
the original digits, all levels are multiplied by $p$ and we add
$p$ times the weight in $N'$ because the indices of that row increase
by one. The result is at most
$p(j-1)p^{j-1}+p\,p^{j-1}=jp^j$. At $j=0$ the second summand is
zero. Addition preserves these bounds. Now insert
$\log|N_i|\le p^i s_d(N)+ip^i d$ and the corresponding inequalities
for $M$ into the monomials of the digit laws. Their weights and levels
give both inequalities by ultrametricity, with zero rows immediate.

Finally $j_N\le\nu$ and each positive digit contributes at most
$\nu-d=j_N$ to $s_d(N)$. In $N=[N_0](1+z)$ we have $z_0=0$ and
$z_i=N_i/N_0^{p^i}$ for $i>0$ by the shift decomposition. Hence
$s_d(z)\le0$, and the finite inverse series has size at most zero.
Multiplication by $[N_0^{-1}]$ shifts size by $-j_N$, and digit zero
attains this bound for $N^{-1}$. Thus
$s_d(Z_i)\le-j_N+s_d(NZ_i)\le d$ even if $Z_i$ is zero.
\end{proof}

\subsubsection{The homogeneous graph equations}

Fix one of the chart choices in the decoder. Its $34$ input rows are
$X_f,X_K,U_0,S$ and the $30$ retained entries $X_{a,i}$, of which
$22$ are finite and eight are at infinity. Adjoin the two output
rows $Z,Y$. Write $\mathcal R$ for the polynomial ring over $k_p$
in all $36n$ digits. The row weights are
\[
 d_{X_f}=c-1,\quad d_{X_K}=c_o-1,\quad
 d_{U_0}=d_S=d_{X_{a,i}}=c,\quad d_Z=b,\quad d_Y=4b+1.
\]
We first recall the decoder data used here. Set
\[
 A_f=U_0-S,\qquad A_\infty=S,\qquad
 P_*=X_f^c A_f S^{H_p-c},\qquad x_{a,i}=X_{a,i}/S.
\]
The fourteen marked positions are the six finite scales and
$C_f,E_f,W_f$, and the three infinity scales, the retained infinity
factor and $W_\infty$. Write
\[
 \begin{aligned}
 d_1&=2^{40}\cdot16365!, & B_*&=d_1\prod_{\rm marked}x_{a,i},\\
 C_1&=S^{32}B_*, & C_u&=C_1^{128},\\
 \mathcal D'&=S^{d_0}B_*^{H_p}\mathcal P(x), & \mathcal D&=P_*\mathcal D'.
 \end{aligned}
\]
Here $R_f=\mathcal P(x)B_*^{-H_p}$ is the component obtained by the
inverse finite transformation, with $\deg\mathcal P\le31H_p$.
We use the decoder degree bounds: the entries recomputed in the
original slots and the two inverse slots have degree at most $2^{35}$,
and the three infinity scale exponents in $R_*$ have absolute value
at most $128000$. These are bounds before substitution in the jet ring.
The expressions $C_1,\mathcal D'$ are polynomials by homogenization,
since $14\le32$ and $14H_p+31H_p\le d_0$. The row weight of $P_*$
is $c(c-1)+c+c(H_p-c)=cH_p$, so $\mathcal D$ has weight
$c(H_p+d_0)=k$.

Take $p$ large enough that $\mathcal D_0$ is not the zero polynomial.
Indeed the integral polynomial $\mathcal D$ is nonzero at the rational
point of the decoder, so it has a nonzero coefficient, and on base
digits we reduce its coefficients modulo $p$. This restriction excludes
only finitely many primes for any fixed finite list of decoders.
In the injective localization
$\mathcal R_{\mathcal D}\coloneqq\mathcal R[1/\mathcal D_0]$,
the rows $X_f,A_f,S$ are units by the factors of $P_*$ and
Lemma~\ref{lem:dep-division}. Now $B_*$ and $\mathcal P$ are units
by the factorization of $\mathcal D'$ there. In particular every
marked position and $d_1$ are units. We define $T=A_f/X_f$ in Witt
rows over this localization. It has row weight one. In fact all
homogeneous quotients have the indicated difference of row weights:
apply \eqref{eq:dep-clear-digit} and observe that $[C_0]$ and $C$
have the same digit degrees, while multiplication by $[C_0]^n$
multiplies digit $j$ by $C_0^{np^j}$.

Write $Z_{a,i}$ for the recomputed chart entries, including those
omitted from the inputs. With $P_a$ the product of the scales in
chart $a$, set
\[
 c_a=C_a/E_a,\quad t_a=P_a^{14}C_a E_a^2,\quad
 g=136r,\quad j_R=2^{31},\quad \mu_a=t_a^g R_a^{j_R}.
\]
The unit $\Lambda=(t_\infty/t_f)^{g/r}(R_\infty/R_f)^{j_R/r}$
satisfies $\mu_f\Lambda^r=\mu_\infty$ since $r$ divides both exponents.
Write $V_1^*$ for the provisional second component at the first
moving vertex of the infinity tree, before enforcing $b_1=1$.
Use the following $32$ residuals $\rho$, with their row weights
$d(\rho)$, in the localization:
\begin{equation}\label{eq:dep-residuals}
 \begin{array}{c|c}
 \rho & d(\rho)\\ \hline
 S^r-TX_K\Lambda^r & c_o\\
 X_{a,i}-A_a Z_{a,i}\quad\text{(retained positions)} & c\\
 c_\infty V_1^*-1 & 0.
 \end{array}
\end{equation}
For each residual put $F_\rho=\mathcal D^l\rho/S^{d(\rho)/c}$ and
include two more indexed entries $F_\rho=0$, one as a reference.

\begin{lemma}\label{lem:dep-complements}
The six decoded rows $u_i$, the multipliers and the recomputed entries
have row weight zero. In Witt rows over $\mathcal R_{\mathcal D}$,
both decoder inverse identities hold. The expressions
\[
 C_u u_i,\qquad C_u\frac{2^{-40}}{c_\infty L_e},\qquad
 \mathcal D^{2^{32}}\mu_f,\qquad \mathcal D/C_u^{2^{34}}
\]
are polynomial in the input rows. Here $L_e$ denotes a scale monomial
on a free edge of the infinity tree. The $34$ indexed graphs
\begin{equation}\label{eq:dep-graphs}
 Z=H_\rho\coloneqq U_0^{b/c}+\mathcal D^l+F_\rho,\qquad
 Y=H_Y\coloneqq T\mathcal D^{4l}
\end{equation}
are polynomial on the whole input space, of row weights $b,4b+1$,
respectively. The row $\mathcal D^l/T$ is polynomial there as well.
\end{lemma}

\begin{proof}
Count each affine entry, inverse of a marked entry and $d_1^{-1}$
as one factor. Multiplication by $C_1$ clears each factor by taking
the complementary monomial in $B_*$ or by forming $x_{a,i}B_*$.
The resulting affine degrees are at most $15$, below $32$.
For a polynomial of degree $j$ in these factors use $C_1^j$, inserting
the unused copies on shorter monomials. In particular $2^{-40}$
uses one factor, since it is $16365!/d_1$. Removing
$C_u^{2^{34}}=C_1^{2^{41}}$ from $\mathcal D'$ leaves
\[
 S^{94\cdot2^{41}}B_*^{2^{41}}\mathcal P(x),
\]
of affine degree at most $(14+62)2^{41}$ before homogenization.
Thus $\mathcal D'$ clears every polynomial of factor degree at most
$2^{41}$.

For clarity, the infinity scales, $C_\infty,E_\infty,W_\infty$ and
their inverses each use at most two factors, since we undo $2^{-40}$
on the retained entries and supply the omitted factor as one.
Each $L_e^{\pm1}$ uses at most six scales or inverse scales, by the
bound two on the three absolute exponents. Before normalization the
link components use at most one affine entry times $2^{40}$, or a
fixed sign. We multiply them by $L_e$ and add along the paths from
the fixed anchors to recover $U_i,V_i^*$, using anchor pairs
$(0,0),(2,0)$. Addition along a path does not increase the maximum
degree. The six rows are
\[
 u=(U_1,U_2,U_3,c_\infty V_2^*,c_\infty V_3^*,d),
 \qquad d=W_\infty(E_\infty/C_\infty)^2.
\]
Consequently each row, $d^{-1}$, $c_\infty V_1^*-1$ and
$2^{-40}/(c_\infty L_e)$ has factor degree below $128$.
Here $b_1=1$ is imposed independently of the provisional path value.

Let $x_C,x_E,x_W$ be the finite positions for $C_f,E_f,W_f$.
For $\theta=x_W x_E^2/(d x_C^2)$, both $\theta^{\pm1}$ and the
finite entries $x_{f,i}/\theta$ with the inverses at marked positions
use fewer than $100$ factors apiece, since $d^{\pm1}$ use at most
ten. In the inverse finite matrix the designated $J'$ entry of
$x_f/\theta$ is an independent parameter. We use the resulting
$R_f=\mathcal P B_*^{-H_p}$ and its reciprocal $B_*^{H_p}/\mathcal P$.
After multiplication by $\mathcal D'$ the respective affine products
are $\mathcal P^2$ and $B_*^{2H_p}$, of degrees at most $62H_p$ and
$28H_p$, both at most $d_0$. We set $R_\infty=R_*$, so either sign
of its exponent uses at most $6\cdot128000$ factors. Thus the two
inverse slots are genuinely inverses of
\[
 d_1\quad\text{and}\quad d_2=d\prod_{a=f,\infty}P_a C_a E_a R_a:
\]
for $d_1$ take the marked-product complement divided by $B_*$, and
for $d_2$ multiply the reciprocals just described. No equality between
the independent $J'$ entry and the forward parameter is needed.
In recomputing the forward entries we use the prescribed split
indicator divided by the recomputed $W_f$ for $J'$.

In $d_2^{-1}$ the product other than $R_f^{-1}$ has factor degree
at most $32\cdot128+6\cdot128000<2^{41}$, since there are just nine
scales and six chart factors in addition to $d$. Thus two copies
of $\mathcal D'$ suffice for any original slot or inverse slot, and
one suffices for each individual unit or its inverse. All decoded
quantities use only weight-zero ratios and constants. Recomputing
the entries therefore takes at most $2\cdot2^{35}=l$ copies of
$\mathcal D'$. In $t_a$ there are at most $6\cdot14+1+2=87$
individual factors. For $\mu_f$ and $\Lambda^r$ the respective numbers
of copies are bounded by
\[
 87g+j_R<2^{32},\qquad 2(87g+j_R)<2^{33}.
\]
These clearings leave the full factor $P_*^l$ available in each
$\mathcal D^l\rho$ before accounting for $T$. In the localization
we have the polynomial expressions
\[
 TP_*=X_f^{c-1}A_f^2 S^{H_p-c},\qquad
 P_*/T=X_f^{c+1} S^{H_p-c}.
\]
In particular the division by $X_f$ uses no power of $S$, and
$H_p-c>r\ge d(\rho)/c$ supplies every required power of $S$.
This proves polynomiality of all the displayed rows, including
$H_Y$ and $\mathcal D^l/T$. Their weights follow from
\eqref{eq:dep-residuals} and $kl=b$. Since the localization is
injective, identities between cleared polynomials hold in $\mathcal R$,
also after specializing at $X_f=0$, $S=0$ or $A_f=0$.
\end{proof}

\subsubsection{Translated graph errors}

Take the graph centers of \eqref{eq:dep-graphs} over all inputs in
$\mathbb Z_p^{34}$, using the images of their coordinates in $W_n(k_p)$.
The unital map from $\mathbb Z_p$ is defined by reduction modulo
$p^n$ followed by the integer map, since the Witt row $p$ has zero
base digit and hence $p^n=0$ by Lemma~\ref{lem:dep-division}.
These centers satisfy the polynomial graph equations in Witt rows.
At step zero the input rows and $Z$ are active; at step one all
rows are active. Order at least $h$ along a graph means the indicated
translated order bound at every one of its centers.

Define in $\mathcal R$
\[
 \delta=\overline{\mathcal D}^{\,l},\quad
 \upsilon=\overline{(U_0)}^{\,b/c},\quad \zeta=\bar Z,\quad
 B=\overline{H_Y},\quad \eta=\zeta^6\delta^3\upsilon.
\]
The first three forms have degree $b$, $B$ has degree $4b+1$, and
$\eta$ has degree $10b$. Let $V_0$ be the ideal generated by the
degree-$b$ forms having order at least one along some one of the
graphs at step zero. Use the coefficientwise order convention above.
Put
\begin{equation}\label{eq:dep-ideals}
 I=V_0+(B),\qquad
 V_1=\bigl( f\in\mathcal R_b : \delta^3\upsilon f\in\overline I\bigr),
\end{equation}
where parentheses denote ideal generation and $\overline I$ denotes
the integral closure of the ideal in $\mathcal R$. Thus $a\in\overline I$
means that $a^t+\sum_{i=1}^t h_i a^{t-i}=0$ for some $t\ge1$ and
$h_i\in I^i$. We keep the inactive increment free with weight zero,
as required for the later annihilation test.

\begin{lemma}\label{lem:dep-graph-errors}
For every index $\rho$ of \eqref{eq:dep-graphs}, including the reference,
and every $0\le j\le m$, we have
\[
 \bigl((Z-_W H_\rho)_j\bigr)^{p^{m-j}}\in V_0.
\]
In particular $\zeta-\upsilon-\delta\in V_0$. The form $\bar Y-B$
has order at least one on every graph at step one. Moreover
\begin{equation}\label{eq:dep-power}
 \delta^5=B\,\overline{\mathcal D^l/T}\in(B).
\end{equation}
\end{lemma}

\begin{proof}
The error $Z-_W H_\rho$ has row weight $b$ and is zero as a Witt
row at any center on its graph, even over any $k_p$-algebra. Its
digit $j$ therefore has form degree $bp^j/q$ and translated minimum
weight at least $p^j/q$ by Lemma~\ref{lem:dep-digits}. The error does
not involve $Y$. The displayed power has degree $b$ and order at least
one, so is itself among the generators. The reference at $j=0$ gives
the stated difference by the $q$th power homomorphism. Apply the same
argument to $Y-_W H_Y$ at $j=0$ with $Y$ active for the step-one
assertion. Finally the product of $H_Y$ and $\mathcal D^l/T$ equals
$\mathcal D^{5l}$ in the localization. Both factors are polynomial by
Lemma~\ref{lem:dep-complements}, so taking base digits to the $q$th
power and using injectivity gives \eqref{eq:dep-power} in $\mathcal R$.
\end{proof}

\subsubsection{Clearing the auxiliary coefficients}

We state explicitly the input used from the two-chart auxiliary
estimate. Take the same nonzero polynomial $F_p$ on six length-$n$
rows for all the chart choices, of digit weight at most $800Dq$ for
the unnormalized weights $p^j$. For six independent increment rows
$L$ put
\[
 G_J(u)=[L^J]F_p(u+_W L),\qquad
 w(J)=\sum_{i=1}^6\sum_{j=0}^m p^j J_{ij}.
\]
We use the following property of $F_p$ for $w(J)<q$, including $J=0$.
In any nonarchimedean valued extension of $k_p$ trivial on $k_p^\times$,
evaluate the original slots on Witt rows with both inverse identities
for $d_1,d_2$. If $\beta\ge0$ and $s_\beta(Z_{a,i})\le\beta$ for
every entry of the full recomputed chart $a$, then
\begin{equation}\label{eq:dep-chart-input}
 q^{-1}\log\bigl|(\mu_a)_0^q G_J(u)\bigr|\le(E-r)\beta.
\end{equation}
Lemma~\ref{lem:cv-aux} proves this bound. We use it separately for each chart, at possibly different
values of $\beta$. In the next two results we require only the stated
weight bound and \eqref{eq:dep-chart-input} of the auxiliary.

\begin{lemma}\label{lem:dep-form}
For each $w(J)<q$, the expression in $\mathcal R_{\mathcal D}$
\[
 f_J=\delta(\mu_f)_0^q G_J(u)
\]
belongs to the homogeneous component $\mathcal R_b$ of the polynomial
ring.
\end{lemma}

\begin{proof}
Joint homogeneity of Witt addition for the unnormalized weights shows
that a piece of $F_p$ of weight $a$ contributes to $G_J$ only in
weight $a-w(J)$, with negative weights giving zero. Consider a
monomial of $G_J$ of weight $d'\le800Dq$. Write $C=C_u$ and
$P_i=C u_i$. By Lemma~\ref{lem:dep-complements} these are polynomial
rows, homogeneous of the same weight. Formula \eqref{eq:dep-clear-digit}
shows that $C_0^{np^j}(u_i)_j$ is polynomial. Thus $C_0^{nd'}$
clears the whole monomial. Independently,
$\mathcal D_0^{2^{32}q}(\mu_f)_0^q$ is polynomial. The factor
remaining after both clearings is
\[
 \frac{\mathcal D_0^{(l-2^{32})q}}{C_0^{nd'}}
 =\left(\frac{\mathcal D_0}{C_0^{2^{34}}}\right)^{(l-2^{32})q}
 C_0^{2^{34}(l-2^{32})q-nd'}.
\]
This too is polynomial by Lemma~\ref{lem:dep-complements}, since
\[
 (l-2^{32})2^{34}-n\,800D=475931501201939496960>0.
\]
The same calculation applies for $d'=0$. Each decoded digit and
$(\mu_f)_0$ has degree zero in the graded localization, so each
cleared term has degree $b$ there. The inclusion of the polynomial
ring is graded and injective, hence the polynomial sum lies in
$\mathcal R_b$, including when it is zero.
\end{proof}

\subsubsection{The valuative comparison}

We use the following implication for a Noetherian domain $A$, an
ideal $J'$ and $a\in A$. Suppose that for every multiplicative
ultrametric seminorm $|\cdot|:A\to\mathbb R_{\ge0}$ with $|1|=1$
and bounded by one on $A$, there is $b'\in J'$ with $|a|\le|b'|$.
Then $a\in\overline{J'}$. If $A$ is a field the trivial absolute value gives the assertion directly (the only proper ideal is zero). Otherwise by the valuative criterion
\cite[Theorem~6.8.3]{SwansonHuneke} it suffices, for a Noetherian
domain, that $a\in J'\mathcal O$ for every rank-one discrete valuation
ring $A\subseteq\mathcal O\subseteq\operatorname{Frac}(A)$. Use
$|x|=\exp(-\operatorname{ord}_{\mathcal O}(x))$ for $x\ne0$ and
$|0|=0$. If $b'\ne0$ then $a/b'\in\mathcal O$, and otherwise $a=0$.
We apply this implication to $A=\mathcal R$, a polynomial domain in
finitely many variables over a field, hence Noetherian.

\begin{lemma}\label{lem:dep-membership}
For every $J$ with $w(J)<q$ we have
\[
 \delta^3\upsilon f_J\in\overline I,\qquad f_J\in V_1.
\]
\end{lemma}

\begin{proof}
Fix such a seminorm on $\mathcal R$. It is trivial on $k_p^\times$
because each nonzero constant and its inverse have modulus at most
one. We seek an element of $I$ with modulus at least
$|\delta^3\upsilon f_J|$. If $|\delta|=0$ we take zero. If some
$v\in V_0$ has $|v|>|\delta|^3$, we take $v$, since
$|\upsilon f_J|\le1$ by Lemma~\ref{lem:dep-form}. We are left with
\begin{equation}\label{eq:dep-tube}
 |\delta|>0,\qquad |v|\le |\delta|^3\quad(v\in V_0).
\end{equation}
The kernel of the seminorm is prime by multiplicativity. The induced
absolute value on the quotient extends to its fraction field $K$ by
division. Since $\mathcal D_0$ has nonzero image, the specialization
extends to $\mathcal R_{\mathcal D}\to K$. In particular the base digits
of $S,A_f,X_f$ and all the required decoder denominators are nonzero.
Every polynomial row has $s_0\le0$ here. Put
\[
 h_0=-\log|\mathcal D_0|\ge0,\qquad \alpha=-\log|T_0|.
\]
Since $\mathcal D/A_f$ is polynomial, we have
\begin{equation}\label{eq:dep-alpha}
 \alpha=-\log|(A_f)_0|+\log|(X_f)_0|
 \le-\log|(A_f)_0|\le h_0.
\end{equation}
In particular we allow negative $\alpha$.

First we bound all the residuals. Write $Q_\rho=Z-_W H_\rho$.
Lemma~\ref{lem:dep-graph-errors} and \eqref{eq:dep-tube} give
\[
 |(Q_\rho)_j|^{p^{m-j}}\le |\delta|^3=\exp(-3lqh_0),
 \qquad s_0(Q_\rho)\le-3lh_0.
\]
Subtracting $Q_\rho$ from the reference error in the Witt ring gives
$F_\rho$. Multiplying by $S^{d(\rho)/c}$ gives
$s_0(\mathcal D^l\rho)\le-3lh_0$ by Lemma~\ref{lem:dep-division}.
Apply that lemma with $N=\mathcal D$, $\nu=0$ to get
$s_{h_0}(\mathcal D^{-1})=h_0$. At this tilt multiply by the whole
inverse power, and only then return to tilt zero. Since
$s_d(M)\le s_0(M)\le s_d(M)+(n-1)d$, this gives
\begin{equation}\label{eq:dep-rhobound}
 s_0(\rho)\le -3lh_0+(l+n-1)h_0\le-lh_0
\end{equation}
for each residual, using $l\ge n-1$.

We next verify the chart hypothesis for every entry. We have
$s_0(A_f)\le0$ directly from $A_f=U_0-S$, and $s_0(A_\infty)\le0$.
For the retained positions, \eqref{eq:dep-residuals} and
\eqref{eq:dep-rhobound} give $s_0(A_a Z_{a,i})\le0$. The omitted
infinity factor and the ratio $R_\infty/R_*$ are both one before
the constant normalization $2^{-40}$. For the omitted link components,
the two coordinates before normalization are the child minus parent
differences of $U$ and $V_\infty$, respectively, divided by $L_e$.
In the provisional coordinates $U,V^*$ the signed path sums for the
two endpoints cancel on their common path, leaving precisely the
assigned edge difference. Hence the designated component is its fixed
sign before normalization. In the recomputed coordinates
$V_{\infty,i}=b_i/c_\infty$ we keep the provisional values except
that $V_{\infty,1}=1/c_\infty$. This changes only incident second
components, by
\[
 \pm(1-c_\infty V_1^*)\frac{2^{-40}}{c_\infty L_e}
\]
after normalization. If $M_e=2^{-40}/(c_\infty L_e)$, then
$\mathcal D M_e$ is polynomial by Lemma~\ref{lem:dep-complements}.
Using $\mathcal D^{-1}$ at tilt $h_0$ as before gives
$s_0(M_e)\le h_0+(n-1)h_0=nh_0$. The correction therefore has
$s_0\le(-l+n)h_0\le0$ by the last residual. The constants also have
size at most zero, so $s_0(A_a Z_{a,i})\le0$ on the full charts.

Set $j_a=\log|(A_a)_0|\le0$. Lemma~\ref{lem:dep-division} with
$N=A_a$, $\nu=0$ now gives $s_{-j_a}(Z_{a,i})\le-j_a$ throughout
chart $a$. The inverse identities persist under specialization by
Lemma~\ref{lem:dep-complements}. Thus \eqref{eq:dep-chart-input}
applies over $K$ with $\beta=-j_a$ and yields
\begin{equation}\label{eq:dep-chart-value}
 q^{-1}\log|(\mu_a)_0^q G_J(u)|\le-(E-r)j_a.
\end{equation}
No nonvanishing of a chart entry is needed for this size bound.

Write $G'=(\mu_f)_0^qG_J(u)$. If $G'=0$, zero is already a witness
in $I$. Otherwise $|\delta G'|\le1$ by Lemma~\ref{lem:dep-form}, so
$q^{-1}\log|G'|\le lh_0$. For each summand $s'$ in the exact equality
\[
 (U_0)_0=(A_f)_0+S_0
\]
we claim
\begin{equation}\label{eq:dep-summand}
 q^{-1}\log|(s')^{Eq}G'|\le-\alpha.
\end{equation}
If $|s'|\le\exp(-lh_0/r)$, the left side is at most
$(1-E/r)lh_0\le-h_0\le-\alpha$ by \eqref{eq:dep-alpha}. This
includes equality at the threshold and a zero summand. For a larger
finite summand, \eqref{eq:dep-chart-value} gives the upper bound
$rj_f$. Since $A_f=TX_f$ and both $A_f$ and $X_f$ are bounded,
\[
 rj_f\le r\min(0,-\alpha)\le-\alpha.
\]
For a larger infinity summand, $|S_0|^r>\exp(-lh_0)$. By the first
residual in \eqref{eq:dep-rhobound},
\[
 |S_0^r-(TX_K)_0(\Lambda^r)_0|\le\exp(-lh_0)<|S_0|^r.
\]
Consequently $(TX_K)_0(\Lambda^r)_0$ has the same nonzero modulus
as $S_0^r$. Now use $\mu_f\Lambda^r=\mu_\infty$ and
\eqref{eq:dep-chart-value} to obtain
\[
 \begin{aligned}
 q^{-1}\log|S_0^{Eq}G'|
 &\le rj_\infty-\log|(\Lambda^r)_0|\\
 &=\log|(TX_K)_0|\le-\alpha.
 \end{aligned}
\]
This proves \eqref{eq:dep-summand} in all cases, including $h_0=0$.

By ultrametricity, \eqref{eq:dep-summand} holds for the sum as well.
Since $|(U_0)_0|\le1$ and $b/c=2^{84}\ge E$, we obtain
\[
 |\upsilon G'|\le |T_0|^q,\qquad
 |\delta^3\upsilon f_J|=|\delta|^4|\upsilon G'|
 \le |\delta|^4|T_0|^q=|B|.
\]
We used no division by $(U_0)_0$ or by an unmarked numerator. Thus
$B\in I$ supplies the witness in \eqref{eq:dep-tube}. The valuative
criterion proves $\delta^3\upsilon f_J\in\overline I$ in the ambient
polynomial ring. Since $f_J$ is a degree-$b$ form, it is one of the
generators of $V_1$ in \eqref{eq:dep-ideals}.
\end{proof}

\section{Pointed distributions and two degree bounds}\label{sec:pointed}
Let $\mathcal C$ consist of the $34$ inputs and $Z,Y$. Set
\[
 \mathcal B=\mathcal C\times\{0,\ldots,m\},\quad w=|\mathcal B|=52879176,
 \qquad \mathcal A_p=k_p[X_{ij}:(i,j)\in\mathcal B].
\]
This is an ordinary polynomial ring. A block $\beta=(i,j)$ has depth
$j+1$ and contains the coordinates $(i,k)$ with $k\le j$; only indices
in a given row are comparable. Put
\[
 c_o=2^{40},\quad r=2^{16},\quad c=c_o/r,\quad k=2^{72},\quad
 l=2^{36},\quad b=kl,\quad d_{\max}=4b+1.
\]
The row degrees $d_i$ are $c-1,c_o-1$ for $X_f,X_K$, respectively,
$c$ for $U_0,S$ and the thirty $X_{a,i}$, and $b,4b+1$ for $Z,Y$.
For row weights $v$ write $|E|_v=\sum_{ij}v_i p^j E_{ij}/q$ and
$|E|=|E|_1$. A form of degree $D'$ belongs to the span
$\mathcal A_p[D']$ of the monomials with $|E|_d=D'$. Upper degrees
are maxima on support. In contrast, the translated order is
\[
 \operatorname{ord}_z F=\min\{|E|:[V^E]F(z+_W V)\ne0\},
 \qquad \min\varnothing=+\infty.
\]
For the separate six-row auxiliary we multiply these increment weights
by $q$, so a digit costs $p^j$.

There is a distinction about inactive variables. For a polynomial on
the active rows alone we take increments there, setting the other
increments to zero. In the ambient ring the order condition used for
annihilation counts inactive increments with \emph{weight zero}:
\begin{equation}\label{eq:active-formal}
 [V^E]F(z+_W V)\ne0\quad\Longrightarrow\quad
 \sum_{(i,j)\in T}p^jE_{ij}/q\ge h.
\end{equation}
Equivalently take active increments only, with the inactive rows left
as free parameters: translation there is a polynomial automorphism.
At step zero $T$ omits the row $Y$; at step one it is all blocks.
Specializing an inactive parameter to its graph value before testing an
arbitrary polynomial would be weaker. The step-zero graph equations
in $Z$ are independent of $Y$, and their multiples satisfy the ambient
test by addition of orders. More generally, since $Y$ is an independent
parameter in this test, one may expand in its digits and test every
coefficient separately. For a graph $\Phi$ impose
\eqref{eq:active-formal} at \emph{every} $\Phi(v)$,
$v\in\mathbb Z_p^{34}$, using the Witt images of its coordinates.
The intersection is an ideal for $h\ge0$; orders add under products of
nonzero translated polynomials by the domain property of initial forms.
The degree-$D'$ part means intersection with $\mathcal A_p[D']$.
The pole test is different again: only at step zero, use row weights
$d_i/b$ except for $U_0,Y$, which have weight zero.

For a specified integral-at-$p$ point $\xi$ let
\[
 e_{\xi,p}:\mathcal A_p\longrightarrow k_p,\qquad
 X_{ij}\longmapsto [\iota_p(\xi_i)]_j,
 \quad \mathfrak m_{\xi,p}=\ker e_{\xi,p}.
\]
Here $\iota_p:\mathbb Z_p\to W_n(k_p)$ is the canonical map
($\mathbb Z_p/p^n=W_n(\mathbb F_p)$ followed by scalar extension).
Equivalently the integer casts extend since $p^n=0$ in this Witt ring:
multiplication by $p$ shifts by one after Frobenius in characteristic
$p$, as follows by comparing ghosts of $pX$ with
$(0,X_0^p,\ldots)$ modulo $p^{j+1}$ at digit $j$ and using the power
congruence above. Digit zero is ordinary reduction, since the composite
is unital and factors through $\mathbb F_p$. This construction does not
apply a field extension of reduction to the individual digits of a
rational number. The map is onto and extends uniquely to
$(\mathcal A_p)_{\mathfrak m_{\xi,p}}$ by taking ratios of evaluations.
The same operation on a Witt denominator is legitimate if its base
digit evaluates nontrivially: multiplication by a vector $D$ at digit
$j$ is triangular with coefficient $D_0^{p^j}$ on the unknown digit,
by the ghost recursion modulo $p$. In particular Witt evaluation
commutes with all inversions on this locus.

\subsection{The pointed finite-family assertion}
For all rows we use a single stage space,
$\mathbb N\times\operatorname{PadicIntPoint}(\mathbb Q)$.
The second entry is a degree-one unramified prime with its integer map
into $\mathbb Z_p$; for $\mathbb Q$ the map is canonical. Use the stage
ultrafilter of \cite[\texttt{Lift/FiltrationCone/GenericReduction}, lines 43--71]{Sernau}: first
take a fixed large-prime ultrafilter for each $b_s$, then the ultrafilter
at infinity in $b_s$. Thus an event is eventual if for almost all
$b_s$ it holds for almost all primes in the inner filter. This proper
filter depends on the field alone. For any fixed function $f$ we have
$p\ge f(b_s)$ eventually by the inner filter; each fixed nonzero
integer is eventually a unit. The depth $b_s$ is unrelated to $b$.

\subsection{The residue variables}\label{sec:balanced}
We specify the probability space in the spectral construction. Here and throughout the arithmetic argument, ``jointly uniform'' for residue arrays means the following finite-pattern condition, not merely equality of probability laws. Use the independent sites $(d,l)$ with $d\ge1$, $l\ge0$, carrying uniform elements of $\mathbb Z/d$. On a common finite set of sites the entire array must be a function of the pattern, pointwise, with equally many patterns over every member of the whole target product. See
\cite[\texttt{src/Lib/Probability/SampleSpace}, lines 25--96;
\texttt{src/Lib/Probability/Independent}, lines 43, 59--133]{Sernau}.

Enlarging the pattern multiplies all fibre sizes by the same factor. Consequently two such arrays with the same target are related by a permutation of the patterns on the union of their sites, leaving all other sites unchanged: match fibres one by one. This is the local permutation under which the spectral construction is equivariant. Restriction along a fixed injection of index sets, reduction to a smaller common depth and shear by fixed coefficients preserve balance, since their target maps have equal fibres (for shear the inverse subtracts the same multiple). These assertions apply separately for every shear, without any joint independence assertion about different shears. See
\cite[\texttt{src/Lib/Probability/Shear}, lines 28--32;
\texttt{ModP/Family/Basic}, lines 32--99]{Sernau}.

In particular, if $G$ is the tuple of small integer variables depending on a finite pattern, take the entire noise tuple $D$ on disjoint fresh residue sites modulo $p^{b_s}$. For each pattern determining $G$ the map $D\mapsto G+D$ is a bijection on the full residue product. Thus the pattern consisting of both parts maps with constant fibres to $G+D$, even when additional original sites are retained in the determining pattern. Projecting and shearing gives exactly the uniformity required below. One must not require that the original integers themselves be uniformly distributed modulo $p^{b_s}$.
\subsection{The filtration data}
Fix an adelic model over $\mathbb Q$. Such a model exists over every
number field and a filtration cone requires no further data
\cite[\texttt{Model/Adelic/Main}, lines 74--83;
\texttt{Lift/FiltrationCone/Defs}, lines 124--139]{Sernau}.
At a stage of depth $b_s$ and prime $p$, distinguish the residue inputs
in $\mathbb Z/p^{b_s}\mathbb Z$ from the scalars of the Gaussian fibre,
$k_p=\overline{\mathbb F}_p$
\cite[\texttt{Model/Adelic/Reduction}, lines 33, 58--74]{Sernau}.
We recall the part of the local model of \cite[jet duality, definitions
and distribution model]{Sernau} needed in the proof. Its lattice is the
complete metric lattice of subobjects of the unit of the rank module
of the stage Gaussian model over $k_p$. Write $v$ for its normalized
dimension, $v(0)=0$, $v(1)=1$. Meet and join are intersection and
sum in the subobject lattice; $v$ is modular, and the distance is
$v(A\vee B)-v(A\wedge B)$. Real filtrations are decreasing closed
upper steps $E_t$ (left continuous in this distance), tending to $1,0$
at $-\infty,+\infty$, with
\[
 \int_0^\infty 2t\{v(E_t)+1-v(E_{-t})\}\,dt<\infty.
\]
Finite meets and joins are stepwise; a shift by $c'$ reads $E_{t-c'}$,
and positive dilation by $s$ reads $E_{t/s}$. The cone sum $\dotplus$
adds values on a common splitting, not by taking the join. For two
filtrations its step is the left-continuous envelope of the joins of
$E_u\wedge F_v$ for $u+v\ge t$; on a common flat finite sums are read
simultaneously. The relative values are
\[
 [A:B]=v(A)-v(A\wedge B),\qquad
 [E:F]=\int_{\mathbb R}[E_t:F_t]\,dt.
\]
These filtrations are not filtrations of $\mathcal A_p$ by degree.

On this fibre a spectral measure exists for any positive scale.
Use $\mathfrak h=b_s!$ as in
\cite[\texttt{ModP/SpectralMeasure/Main}, lines 88--105;
\texttt{Lift/DigitPoint/DigitFiltration}, lines 122--140]{Sernau}.
These choices do not require any height estimates. For a fixed compactly
supported profile, inclusion in the allowed digits and the interval
$(1/\mathfrak h,p/\mathfrak h]$ is eventual in the stage filter
\cite[\texttt{Lift/DigitPoint/DigitFiltration}, lines 196--207]{Sernau};
the depth condition alone would not ensure it. At depth $b_s\ge n$ take
jointly uniform residues $(X_\beta,V_\beta)_{\beta\in\mathcal B}$ modulo
$p^{b_s}$.
Use the profile $\mu\mathbf1_{(1/2,3/2]}(\mu)$ on each indicated
low digit and zero elsewhere. Denote by $x_\beta(z_i)$ the spectral
filtration of the lowest $j+1$ digits of $X_\beta+z_iV_\beta$ and by
$y_\beta$ that of the lowest $n$ of $V_\beta$. Here $\beta=(i,j)$;
the residue variables are unrelated to the indeterminates of the jet
ring. Put $R=2^{251}$, $N_d=2^{235}$, $N_F=2^{259}$. For corners
$A_\beta,B_\beta$ the distribution at $z\in\mathbb Z_p^{\mathcal C}$
on $T\subset\mathcal B$ of order $\theta$ is given by
\begin{align*}
 (\mathcal W)_t&=\bigwedge_\beta(y_\beta)_{t+B_\beta/R},\\
 (\mathcal E(z,T,\theta))_t&=\mathcal W_t\wedge
 \bigwedge_{\beta\in T}x_\beta(z_i)_{t+(A_\beta-\theta)/R}.
\end{align*}
For $0\le\omega_i\le1$, $s_\omega=\sum_\beta\omega_{i(\beta)}\ge1$,
the heavy filtration is
\[
 \mathcal H(\omega,\gamma)=
 \left(\mathop{\dotplus}_{\beta}\frac{\omega_{i(\beta)}}{s_\omega}
 y_\beta\right)-\frac{\sum_\beta\omega_{i(\beta)}B_\beta+\gamma}{Rs_\omega},
\]
where subtraction denotes a shift. In particular the meet of the
$y_\beta$ steps at $t+B_\beta/R+c_\beta$ lies in its $t$-step if
$\sum\omega_{i(\beta)}c_\beta\ge\gamma/R$, by taking the weighted
mean of the thresholds.

For clarity we specify the arithmetic meaning of a small family
$\mathcal J=(\mathcal J_s)_s$. Use the rational filtration cone,
its regularized height $\operatorname{ht}$ (Lipschitz parameter
$\mathcal L=JX^{4067}$), and its reduction with independent noise as
in \cite[filtration Liouville, reduction with noise]{Sernau}. In this
relation the forward map adds the noise filtration, of weight $U$
on the low $n$ digits of independent uniform residues, and projects
to the sites of their sum with the small integers; the reverse map
adds the noise filtration and projects to the original sites. The
reduction of the cone point and the ultralimit of the family must be
exchanged by these two maps. We use the residual bound on such a point
$D$ with allowance $H$ in the form
\[
 \operatorname{ht}(D)+(J/X)\|D\|
 -\bigl(\mathfrak b_{t_0}(D,H)-\log t_0\langle D,H\rangle\bigr)
 \le R^j J.
\]
Here $\mathfrak b_{t_0}$ is the divisor pairing of \cite[filtration
Liouville]{Sernau}, the height drop for the lattice change allowing
$t_0^{-a}$ on step $a$, extended on the cone. The norm coefficient is
the one in our height estimates. Small height at index $j$ means
existence of such a point with $H=0$. We say $\mathcal J$ nearly
contains the source on $T$ at index $j$ if it has small height there
and eventually
\begin{equation}\label{eq:near-source}
 (\log q_0)[\mathcal E(\xi,T,0):\mathcal J_s]\le R^jJ.
\end{equation}
Here $\xi$ is the specified solution at that stage, and $q_0$ is the
positive denominator of the exceptional coordinate. Only the second
inequality is needed at detection. The height bound is needed to
propagate it through the joins, meets and denominator cut.
For a fixed top degree, an ideal family is called negligible on $T$
at index $j$ if one such family $\mathcal J$ nearly contains the source
and annihilates the top homogeneous piece of the ideal for every
admissible pointed model. Equivalently the ideal lies in the largest
ideal whose top piece is annihilated whenever the ideal and the test
are taken in the homogeneous category: a homogeneous element belongs
to this largest homogeneous ideal precisely when all its homogeneous
multiples of top degree pass the test. Closure under addition in each
degree and under homogeneous multiplication follows directly.

\subsection{Pairing and the two degree bounds}
Here are the hypotheses for the local construction in
\cite[jet duality, margins and main theorem]{Sernau}. The row index has
decidable equality and is finite, with $w>0$. Require
\begin{equation}\label{eq:point-margins}
 2^{113}wn\le R,\quad 12n\le\Delta_0,\quad
 R^{10w}R\Delta_0\le p,\quad a\ge n.
\end{equation}
Use $\mathfrak h=R\Delta_0$, degree unit $h'=p^a\Delta_0$,
$\sigma=Rh'=p^a\mathfrak h$ and $N=N_dh'$. The spectral measure
must have a standard digit: the one-digit band family has norm one
and for every argument the relative dimension strictly below
$-2^{-27}$ is at least $2^{-46}$
\cite[\texttt{JetDuality/Cell}, lines 201--206]{Sernau}.
The double residue array must be jointly uniform to depth at
least $n$. These conditions give the distribution models before the
choice of a good corner: reduce to depth $n$, shear by
$(X,V)\mapsto(X+zV,V)$ to put the point at zero, and extend the
filtrations scaled by $\sigma$ to Witt arguments. The band multiplied
by $\mathfrak h$ equals either zero or $\mathfrak h\mu$, as required
for this extension. The shear is a permutation. At step $t$ subtract
the corner $(A_\beta h'+t\sigma,B_\beta h'+t\sigma)$ from the two
scaled filtrations. This also shifts the splitting for the second
filtration by $-(B_\beta h'+t\sigma)$
\cite[\texttt{JetDuality/DistributionModel}, lines 100--115]{Sernau}.
Denote the resulting model filtrations by $\widehat x_\beta,\widehat y_\beta$.
The window now has weights $\ge0$ and the order condition is
$\widehat x_\beta\ge-\theta h'$.

We specify the annihilator, since using ordinary evaluation in its
place would lose the dimension estimate. In the model at
$t=-1/(8R)$ put $\pi_\beta=p^j$ for $\beta=(i,j)$ and let $H^+$
be the join over blocks of
\[
 (\widehat y_\beta)_{p^{a+1}}\vee
 (\widehat x_\beta(\pi_\beta))_{-N}\vee
 (\widehat x_\beta(0)\dotplus\widehat y_\beta)_{h'}.
\]
Write $L_{\beta,k}$ for the level projections of the model grading at
$\pi_\beta$ (integer parts clamped to $[0,p^{a+1}]$), and $T_\beta$
for its translation operators. For $|F|_1\le N-10wh'$ (here and below
weights of polynomials mean upper degrees), pair $F$ with a vector $v'$
by the following expression modulo $H^+$:
\[
 \sum_{\xi',\eta'}\mu(\xi',\eta') F(\xi')
 \prod_\beta^{\longrightarrow}\left[L_{\beta,k_\beta}
 T_\beta(\pi_\beta)T_\beta(\eta'_\beta)^{-1}\right]v'.
\]
The product is in the model order. The variables of the finitely
supported $k_p$-measure are a Witt point and a Witt point per block.
Use all levels and all measures satisfying the two pairing
rules below, simultaneously for \emph{every} test $G$ of unit degree at most $N-10wh'$, independently of the paired polynomial $F$; see \cite[\texttt{JetDuality/Pairing}, lines 252--281, 313 ff.]{Sernau}. In integrating
$G(\xi')\prod V'_\beta(\eta'_\beta)$ take $V'_\beta$ supported on
indices $\le\beta$ of unit degree $\le k_\beta$.
For coordinate factors $|a_\beta|\le1$, nonnegative unless the center
is zero, nonzero integral requires that the translated orders of all
factors at this common center, with digit weights multiplied by
$a_\beta$, sum to at most $\sum_\beta(a_\beta k_\beta+3h')$.
If every monomial of each $V'_\beta$ has unit weight $>k_\beta-3h'$,
the integral equals evaluation at $(0,(\pi_\beta)_\beta)$, with the
integer points cast in the Witt rows. The annihilator
$\operatorname{Ann}(\mathcal J_s)$ consists of the indicated low-degree
polynomials whose pairings vanish for every $v'\in(\mathcal J_s)_t$.
Translate the polynomial to the chosen origin in this definition.
The annihilator takes finite nonempty joins to intersections.

The last-point level and the unit degree cap are set here by $N$,
independently of the spectral normalization $\sigma$. We give the
comparison proving the two tests with this choice, using the local
projection rules of \cite[\texttt{JetDuality/DistributionModel}, lines
153--177; \texttt{JetDuality/Annihilator}, lines 76--176, 232--283,
350--409]{Sernau}. In both require $|F|_1\le(N_d-10w)h'$.
For a lower block set $T$, order \eqref{eq:active-formal} at least
$(|T|\theta+10w)h'$ suffices for annihilation by
$\mathcal E(z,T,\theta)$. For the weights specified above,
$|F|_\omega\le(\gamma-10w)h'$ suffices for annihilation by
$\mathcal H(\omega,\gamma)$. Both active sets are lower.

Indeed write $K_*=p^{a+1}$. In one block, windowed order at most $b'$
means the meet of weight at least zero with the join of order at most
$b'$ and weight at least $K_*$. Expand the pairing at a common centre
$u$ in digit monomials $(\eta'_\beta-_Wu)^{E_\beta}$; write
$|E_\beta|$ for their unit weight. On the window only indices within
the block and of weight at most $k_\beta$ need be considered at a
nonterminal projection, by weight raising. A terminal projection
already lands in high weight. Put $c_\beta=k_\beta+1-|E_\beta|$.
For each surviving scalar integral it suffices that the vector lie
in the sum over blocks of the following two spaces:
weight at least $c_\beta$, or windowed order at most $c_\beta-3h'$
at $u$. In fact on the former there are no components at levels
$l\le k_\beta-|E_\beta|$, as $l+1\le c_\beta$; raising then kills
the projection. On the latter the projected translation coefficient
has order at $\pi_\beta$ at most
\[
 c_\beta-3h'+|E_\beta|+h'=k_\beta+1-2h'\le k_\beta-h',
\]
so the projection gives total at least $h'$. Other blocks preserve
these subspaces. This coefficient argument does not require an
admissible measure.

Now use admissibility with $G=F$. For antitone multipliers $a_\beta$
as in the first rule, the translated monomials have orders at least
$a_\beta|E_\beta|$, and their expansions retain the support and upper
degree restrictions. Thus if $F$ has order at least $l$ in these
weights a nonzero integral forces
\[
 l\le\sum_\beta a_\beta c_\beta+4wh'
\]
since $-a_\beta\le1\le h'$. At the sample centre take
$a_\beta=\mathbf1_T(\beta)$. Then $\sum_T c_\beta\ge(|T|\theta+6w)h'$, so some
active $c_\beta>(\theta+3)h'$ (or there is a contradiction for empty
$T$). This gives the windowed order summand. At zero take instead
$a_\beta=-\omega_i$, constant along comparable blocks. Then
$l=-(\gamma-10w)h'$ works and
$\sum\omega_i c_\beta\le(\gamma-6w)h'$. The weighted mean of the
individual thresholds $t+B_\beta/R+c_\beta/\sigma$ is strictly below
the heavy cutoff. Hence the heavy step lies in the join of the weight
steps by the upper step inequality for cone sums. This proves the
two tests; the simultaneous interpolation assertion needs more.

\begin{lemma}\label{lem:point-two}
Suppose a filtration contains $\mathcal H(1,N_d)$,
$\mathcal H(\omega,\gamma)$ and $\mathcal E(z_g,T,\theta+2)$ for
every integral sample $z_g$. Let $0\le\gamma\le N_d$. Suppose that
every polynomial satisfying
\[
 |F|_1\le N_dh',\qquad |F|_\omega\le\gamma h',\qquad
 \operatorname{ord}_{z_g}F\ge h'\quad\text{for all }g
\]
vanishes at $y$. The orders here are in all coordinates. Then the
filtration contains $\mathcal E(y,T,\theta)$.
\end{lemma}

\begin{proof}
Work at each real step $t$, writing $J_t$ for the containing subspace.
Use the scaled model displaced at that step, not necessarily the
one at $-1/(8R)$. The meet of the model weight steps at levels $r_\beta$ lies in $J_t$
if either
\[
 \sum r_\beta\ge N_dh'\quad\text{or}\quad
 \sum\omega_{i(\beta)}r_\beta\ge\gamma h'.
\]
Indeed take $c_\beta=r_\beta/\sigma$ in the weighted mean calculation.
In particular no factor $s_\omega$ multiplies $\gamma$.

Take $v'$ in the target step and a linear functional $\phi$ killing
$J_t$. We use the translation expansion of
\cite[\texttt{JetDuality/Interpolation}, line 49 ff.;
\texttt{JetDuality/DistributionModel}, lines 399--426]{Sernau}.
For clarity, the finite
operator coefficients $u_{\beta,z,E}$ expand
$T_\beta(z+_W V)T_\beta(y)^{-1}$ in the increments. Form
\[
 F_z(V)=\sum_{(E_\beta)} V^{\sum E_\beta}
 \phi\left(\prod_\beta^{\longrightarrow}u_{\beta,z,E_\beta}\,v'\right).
\]
Evaluation of the product gives $F_z(V)=F_0(z+_W V)$ and
$F_0(y)=\phi(v')$ (the field is infinite). Insert the resolution of
the identity by level projections after each block operator. For the
degree bound these projections are centered at zero. For the order
bound use the least nonnegative representatives of the sample coordinates
modulo $p^n$ in the current origin. Their truncated Witt images are
the prescribed sample images. Neither choice calls for the last point
$\pi_\beta$ used to define the pairing. The
projection rules in that construction apply since $v'$ is in the
window: the projected term belongs to every weight step $r_\beta$
at its chosen levels. A nonzero operator product requires
$\operatorname{supp} E_\beta\subseteq\{\alpha:\alpha\le\beta\}$ and
$|E_\beta|\le r_\beta$. Consequently
\[
 \left|\sum E_\beta\right|_\omega
 =\sum\omega_{i(\beta)}|E_\beta|
 \le\sum\omega_{i(\beta)}r_\beta.
\]
Here it is essential that comparable indices are in the same row.
The two heavy tests therefore bound both degrees of the same $F_0$.
For an increment of weight $<h'$ at $z_g$, the first test still
disposes of total levels $\ge N$. Below $N$ no level can be the last
one, since $p^{a+1}>N$. Each such projected operator moves the order in its block
by at most $|E_\beta|+h'\le2h'$ by the translation estimate of that
construction. The projected product is thus in the sample step of
order $(\theta+2)h'$, and is killed. This proves full translated
order even though $T$ may omit blocks. Translation by a constant does
not raise either degree by triangular homogeneity within each row;
the same argument works after restoring the origin. By hypothesis
$\phi(v')=0$, and linear separation proves the inclusion.
\end{proof}

For our two tests take $\omega_i=d_i/d_{\max}$ and
$\gamma=N_F/d_{\max}+10w\le N_d$. The block sum is at least one
because of $Y$, also at step zero. We record the graph test with its
unequal sides. On the input $X_K$ put $z_i=219$ and on each of the
other 33 inputs put $z_i=235$ (here $z_i$ denotes an exponent).
Set
\begin{equation}\label{eq:unequal-grid}
 N_i=2^{z_i}+2^{z_i-23},\quad B_i=2^{z_i(n+1)+1},\quad
 B_K=2^{219(n+1)+1},\quad B_g=2^{235(n+1)+1}.
\end{equation}
Use the integer casts of $0,\ldots,B_i-1$ with $p>B_g$, hence
distinct bases within each list. Lemma~\ref{lem:one} and
Proposition~\ref{prop:gridtest} apply at length $n$ for these fixed
ratios at sufficiently large primes independently of the order unit:
the required side bound $(N_i+3)^{n+1}<B_i$ follows from
$(n+1)(2^{-23}+3\cdot2^{-219})<1/2<\log 2$. The input weights
satisfy $d_i\ge2^{259-z_i}-1$, using $2^{40}-1$ on $X_K$. Thus
\[
 d_iN_i-N_F\ge 2^{236}-N_i>10wd_{\max}.
\]
Pullback to any of the polynomial graphs preserves the upper form
bound by the separate homogeneity of multiplication and the joint
homogeneity of addition. After centering at any input $v$ the Witt
polynomial $\Phi(v+_W V)-_W\Phi(v)$ has zero constant in the Witt
variables. Every term uses an increment, so digit $j$ has minimum
weight \emph{at least} $p^j/q$; this lower bound is preserved under
Witt sums. Thus full order at the samples pulls back to unnormalized
order $\ge qh'$, whereas each supported monomial has unnormalized costs
with $\sum_i d_i d'_i\le q(N_F+10wd_{\max})h'$. Consequently
\[
 \sum_i d'_i/N_i\le
 \frac{q(N_F+10wd_{\max})h'}{\min_i d_i N_i}<qh'.
\]
Taking the maximum over the finite support contradicts the product test
unless the pullback is zero. This verifies the hypothesis at
$\theta=0$ on the whole graph, without inverting anything on the grid.

\subsection{The detection margin}
The spectral inputs we require of the height construction are as follows.
There is a one-entry digit-uniform integer of full norm for the lowest
digit with the stated band. Its reduction with noise to the uniform
residue model preserves distances in the limit and commutes with meets
and joins with constants. The normalized lowest digit is centered and
has exact norm one eventually. We also require the spectral model and
uniform double array described above. These are inputs about the
small integers and their reduction, not about an unspecified solution
of the graph equations.

\begin{lemma}\label{lem:point-detect}
Under these spectral inputs, eventually there is a corner with
arbitrarily large available units $h'$ for which the interpolation and
annihilation assertions hold, and at each specified $z$, with
$\lambda=2^{-(578w+70)}$,
\begin{equation}\label{eq:point-detect}
 F\in\operatorname{Ann}(\mathcal J_s),\quad e_{z,p}(F)\ne0
 \quad\Longrightarrow\quad
 [\mathcal E(z,\mathcal B,0):\mathcal J_s]\ge\lambda/(8R).
\end{equation}
The corner may be fixed on an eventual set of stages in the stage
ultrafilter. Availability is unboundedness, not cofiniteness.
\end{lemma}

\begin{proof}
We first improve the truncation radius by scaling the information
variable before taking the tail estimate. Write $V$ for the full-norm
integer and take independent uniform noise on $\mathbb Z/3$. Its
information point $f$ is represented by a constant Gaussian filtration
$F(\xi)$ of squared norm $\log3$, a local permutation translate of a
block profile \cite[\texttt{DigitHeight/ProjectionsAndTails}, lines
115--131, 141--175]{Sernau}. The Gaussian map is positively homogeneous
and its adelic extension satisfies
\[
 d(F(\xi),\operatorname{clip}_r F(\xi))^2
 \le\exp(2^{17}\|F(\xi)\|^2+5-r)\quad(r\ge0)
\]
by \cite[\texttt{Model/Gaussian/Model/Basic}, lines 76--80;
\texttt{Model/Adelic/Defs}, lines 52--61]{Sernau}. Apply this to
$\xi/64$ at radius 64. Scaling back multiplies step thresholds and
distances by 64. Passing to the constant representative limit gives
\[
 d(f,\operatorname{clip}_{4096}f)
 \le64\exp((32\log3+5-64)/2)<64e^{-11}.
\]
The digit point itself need not be Gaussian.

Let $U'$ be the digit point on the sum of $V$ and the least integer
representative of the noise. The noise has full norm by uniformity
on the one-digit period at 3 and domination by $\rho=3/2$ times
that window. For conditional projection $P_V$, independence gives
$P_VU'=0$; the profile is also bounded by the constant $\rho$, so
$P_V(U'\dotplus\rho f)$ is the digit point on $V$
\cite[\texttt{DigitHeight/ProjectionsAndTails}, lines 81--111,
147--175]{Sernau}. Replacing $f$ here by its clip at 4096 puts the
projection between the constants $\pm T_*$, $T_*=6144$, by monotonicity.
Sum with $U'$, projection and truncation are contractions. Comparing
to this bounded point twice gives distance from the original projection
to its clip at $T_*$ at most $192e^{-11}<1/32$. Thus eventually after
reduction the distance is at most $1/32$. For the uniform representative
write $u'$ for the centered reading of norm one. Cauchy--Schwarz and
centering give
\[
 31/32\le\E(u'\operatorname{clip}_{T_*}u')\le2T_*\E(-u')_+,
 \qquad \E(-u')_+\ge(31/24)2^{-14}>(5/4)2^{-14}.
\]
In particular $\Pr(u'<-2^{-27})^{1/2}\ge(5/4)2^{-14}-2^{-27}$,
so the mass strictly below $-2^{-27}$ exceeds $2^{-46}$. This gives
the bound for every argument. Indeed, the family evaluates by applying
a local permutation to the recorded point
\cite[\texttt{ModP/Family/Basic}, lines 72--99]{Sernau}.
Even off the uniform orbit the totalized inverse in that definition
returns some local permutation, preserving the norm and all individual
step dimensions, though it need not realize the argument. We use
equivariance only on the uniform orbit, where for each origin one
local permutation transports the entire fixed tuple by matching
fibres. No joint law across different shears is required.

For each block of depth $d'$ use a private pool of $P_0=2^{165}$
columns of uniform residues, reading the lowest $d',d'-1$ digits as
$x,h$. Use one shared pool of $P_0$ columns with readings $y,u'$ at
depths $n,1$. These are counting arrays, obtained by restriction of
the jointly uniform pools of size $R$ in \cite[jet duality, cell]{Sernau};
the eventual model only needs one pair per block. Read in units of
$\sigma$. Before any shear the product-filtration flatness and inner
product formulas of \cite[spectral measure, vector filtrations and
laws]{Sernau} apply to this finite jointly uniform array: the profiles on
one coordinate are extended by zero on the others. By
\cite[\texttt{Foundations/Filtration/Split}, line 59]{Sernau}, the steps
of the filtrations in this flat, including their cone sums, lie in one
distributive sublattice, to which we may adjoin the bounds. The inner
products are the lesser depth in a column and zero in different columns.

Here is the probability interpretation of that assertion. For finitely
many rational steps required or excluded, take the meet $V$ of the
required steps and join $J'$ of the excluded ones, with the empty
conventions $1,0$. Assign the pattern mass $[V:J']$. Splitting by one
more step preserves mass by modularity and distributivity. Subdivide
the unit interval successively for the countable list of rational
steps. The supremum of each decreasing cut is finite almost surely by
the tail limits. Its closed upper events represent real steps by
approximation from below and left continuity, also for finite lattice
expressions since meet and join contract distances in each argument.
For a sum $H=E\dotplus F$, the inclusions
$E_s\wedge F_t\le H_{s+t}\le E_s\vee F_t$ on rational thresholds
give the sum of readings by approximation from both sides. The second
moments are finite by the tail integrals. Integrating the centered
step indicators $\mathbf1_{X\ge t}-\mathbf1_{0\ge t}$ and their
pairwise products gives means and inner products by Fubini, justified
by square integrability. None of this asserts independence of readings.

Write $D_\beta=x_\beta-h_\beta$, with column indices suppressed, and
write bars for column averages. Thus
$\mathbb E D_\beta^2=1$ even at depth one, $\mathbb E x_\beta^2,
\mathbb E y^2\le n$, and the means across columns of $D_\beta$ and
$u'$ each have second moment $1/P_0$. We reserve the actual last-point
displacement, rather than using the mean tolerance as the degree ratio.
Put
\begin{align*}
 \epsilon&=N_d/R=2^{-16},\quad\eta_0=2^{-30},\quad c_1=\epsilon+2/R,\\
 B_s&=(\overline{(-u')_+}-c_1-\eta_0)_+,\quad
 E_\beta=\overline{D_\beta^2}+\overline{(u')^2},\\
 F_\beta&=(\overline{x_\beta^2}+\overline{y^2})/n,\quad
 G_0=(10w)^{-1}\sum_\beta(3E_\beta+2F_\beta).
\end{align*}
Thus $\E G_0\le1$, $B_s^2\le E_\beta$ and $\E B_s^2\le1$. Retain
\[
 B_s\ge2^{-18},\quad G_0\le K B_s^{6/5},\quad
 |\bar u'|,|\bar D_\beta|\le\eta_0\ (\text{all }\beta),\quad K=.97\cdot2^{17}.
\]
Initially $\E B_s\ge(5/4)2^{-14}-c_1-\eta_0$. The losses are at most
\[
 2^{-18},\qquad K^{-5/6}<.92\cdot2^{-14},\qquad
 \sqrt{(w+1)/(P_0\eta_0^2)}<2^{-38}.
\]
For the second use Jensen on $G_0^{5/6}$ and
$K^5(.92\cdot2^{-14})^6>1$; for the last use the union bound and
Cauchy--Schwarz. More than $2^{-21}$ remains, so the retained probability
exceeds $2^{-42}$. Since $G_0\ge.3 B_s^2$, we have
$B_s\le(K/.3)^{5/4}<2^{24}$. Partition from $2^{-18}$ in ratio
$51/50$ into at most 2048 intervals, since $(51/50)^{2048}>2^{42}$.
One interval of lower endpoint $b_0$ retains probability $>2^{-61}$.
There $G_0\le2^{17}b_0^{6/5}=T/2$ by $.97^5(51/50)^6<1$. Set
$q_\beta=E_\beta/T$, $r_\beta=F_\beta/T$; then
$\sum(3q_\beta+2r_\beta)\le5w$.

Fix a realization in this slice. In each block independently draw a
uniform private and a uniform shared column, with expectation $\E_*$.
Suppress $\beta$ and put $Z=(D-u'-c_1)_+$, $A_1=\E_*Z$. Restricting
to negative $u'$ and averaging over $D$ gives $A_1\ge B_s$. Also
$\E_* Z^2\le\E_*(D-u')^2\le E+2\eta_0^2$. Set $Z'=0$ on any at most
$w$ forbidden shared columns, $Z'=Z$ elsewhere, and $A'=\E_*Z'$.
Since $G_0\le2^{22}B_s$, $E,F\le5w2^{22}B_s$, we have
\[
 0\le A_1-A'\le\sqrt{(E+2\eta_0^2)w/P_0}<.001 B_s
\]
by $6w^2 2^{40}10^6<P_0$. Hence $\E_*[(Z')^2]/(A')^2\le1.04 E/b_0^2$.

Split the shift in half. Each of $(D-c_1/2)_+$ and $(-u'-c_1/2)_+$
has mean at most $A_1+c_1/2+\eta_0$, by convexity on averaging $Z$
over the opposite column. Their sum dominates $Z'$. Pairing each with
the opposite absolute reading, and using Cauchy--Schwarz for the larger,
gives
\begin{align*}
 \E_*[Z'\min(|x|,|y|)]&\le(A_1+c_1/2+\eta_0)\sqrt{2nF},\\
 \E_*[Z'\max(|x|,|y|)]&\le\sqrt{(E+2\eta_0^2)nF}.
\end{align*}
Dividing by $A'$ gives bounds $4.4\sqrt{nF}$ and
$1.02\sqrt{nEF}/b_0$, since $c_1/2+\eta_0\le2.001 b_0$.

Independently guess by a fair bit which modulus is smaller (break ties
in fixed order). Draw independent integers in guessed order with laws
proportional to $e^{-|k|/S_i}$, where
\[
 H_c=1024R,\qquad S_1=4.4H_c\sqrt{nT},\qquad S_2=1.02 H_c\sqrt n\,T/b_0.
\]
Both scales exceed $2^{30}$; the normalizers are at most
$1+2S_i\le2.01 S_i$ by integral comparison. Require $Z'>0$, a correct
guess, and integers in original order of the form
$(\lfloor H_c x\rfloor-i,\lfloor H_c y\rfloor-j)$ with $i,j\ge0$,
$i+j\le766$. These are $D_c=768\cdot767/2=294528$ disjoint choices.
Divide the integers by $H_c$ to obtain $A,B$. The deficits sum to
strictly less than $768/H_c$, and $D-u'>\epsilon+2/R$. Accordingly
\[
 x\ge A,\quad y\ge B,\quad x+y<A+B+3/(4R),\quad
 x+h+u'<2A-\epsilon-1/(8R),
\]
using $2(x-A)<3/(2R)$. The readings $|x|,|y|$ are at most
$\sqrt{nP_0\cdot5w2^{22}2^{24}}<2^{141}$, so $|A|,|B|<2^{142}$.

Put $L_c=H_c\min(|x|,|y|)/S_1+H_c\max(|x|,|y|)/S_2+768/S_1+768/S_2$.
Each admissible pair has exponential factor at least $e^{-L_c}$.
Cauchy--Schwarz with $Z'$ and Jensen with density $Z'/A'$ give
\[
 \E_*[\mathbf1_{Z'>0}e^{-L_c}]\ge
 \frac{(\E_*[Z'e^{-L_c/2}])^2}{\E_*[(Z')^2]}
 \ge\frac{(A')^2}{\E_*[(Z')^2]}\exp(-\E_*[Z'L_c]/A').
\]
The exponent cost is at most $\sqrt r+\sqrt{qr}+.001$, where
$q,r$ here denote the block ratios. The reciprocal success probability
is therefore at most
\[
 \frac{2(2.01)^2S_1S_2\,1.04T}{D_c b_0^2}\,q
 \exp(\sqrt r+\sqrt{qr}+.001).
\]
Forbid previously selected shared indices successively; the estimate
holds for every successful history without resampling. Since $q>0$,
$\log q+\sqrt r+\sqrt{qr}\le q-1+(1+r)/2+(q+r)/2$, whose block average
is at most two. Now $T^{5/2}/b_0^3=2^{45}$, $e^{2.001}<7.5$ and
\[
 2(2.01)^2(4.4)(1.02)(1.04)1024^2(7.5)n2^{45}<2^{76}D_c.
\]
Thus the joint reciprocal is bounded by $(R^2 2^{76})^w=2^{578w}$.
The laws of the draws use only the fixed interval, not the realization.
Integrating on the slice and averaging over the draws fixes columns
and corners with simultaneous mass $\ge2^{-578w-61}\ge2\lambda$.

The choice is now fixed, not a function of the sampled outcome.
The private pools are disjoint from one another and
from the shared pool, and the $w=52879176< P_0$ selected shared indices
are distinct. Thus selection is restriction along a fixed injection and
the entire selected double tuple of residues is jointly uniform.

Here $A,B$ are the unit-scale corners, not the readings. Multiply both
the readings $x,h,y,u'$ and the corners by $\sigma=Rh'$ for the model
comparison. The corner parameters are $A_\beta=RA$, $B_\beta=RB$, so
$A\sigma=A_\beta h'$ and $B\sigma=B_\beta h'$. For $A=k/(1024R)$
take $i=R^2/2+2^{19}k$ to write $RA=(2i-R^2)/2^{30}$; similarly for
$B$. Here $0\le i<R^2$ since $2^{142}<R/2^{30}$, and the absolute
corners have modulus below $RN$. Use the block comparison of
\cite[jet duality, cell]{Sernau}: in relative dimension
against the lower meet $x\ge A\sigma,y\ge B\sigma$, the excluded
join with the test $x+h+u'\ge2A\sigma-N-h'/8$ may be replaced by that
with the depth-$d'$ reading of $X+p^{d'-1}V$ at least $A\sigma-N-h'/8$,
without decreasing the surviving dimension. Here all readings have
been rescaled. Indeed the block distributive inequality there meets
the latter step with $x\ge A\sigma$ and adds the thresholds; the
sum filtration for $x$ and the sheared reading is that for
$x+h+u'$. The other excluded step, on $x+y$, is common to both sides
of that inequality and can be taken at $(A+B)\sigma+3h'/4$.
More precisely, \cite[\texttt{JetDuality/Distributive}, lines 41--48,
100, 117; \texttt{JetDuality/Cell}, lines 279--319]{Sernau} gives the
block inequality for arbitrary thresholds. We use this freedom
for the total cutoff, rather than the fixed cutoff in the cell definition.
For each fixed origin, match the fibres of the selected double tuple
to those of the full sheared residue tuple on the union of their finite
supports. The resulting single local permutation for that origin
induces a dimension-preserving lattice isomorphism by
Section~\ref{sec:balanced}. This transfers the cell bound, including
at zero, without a simultaneous law of different shears.

At step $-1/(8R)$ both corners have moved down by $h'/8$. The total
part of $H^+$ therefore has threshold $(A+B)\sigma+h'-2h'/8$,
exactly the chosen upper step. Its last-point threshold
$A\sigma-h'/8-N$ likewise agrees exactly. For the high-weight part
the absolute threshold is at least $p^{a+1}-RN-h'/8\ge p^{a+1}/2$
by \eqref{eq:point-margins}. The second moment bound and subadditivity
of dimension give loss at most
\[
 4wn\sigma^2/p^{2a+2}\le R^{-10w}\le\lambda.
\]
Thus for $V_0'$ the zero step of the full source, $[V_0':H^+]\ge\lambda$.

For an annihilated polynomial nonzero at the chosen origin, take a
vector in the intersection of the displaced full source and
$(\mathcal J_s)_{-1/(8R)}$. Resolve it into products of the last-point
projections, writing $e_k$ for the component at tuple $k$. Apply
\cite[\texttt{JetDuality/DistributionModel}, lines 379--426, 446--464;
\texttt{JetDuality/Annihilator}, lines 76--91, 282--326]{Sernau} in
the following order. Any terminal coordinate $k_\beta=p^{a+1}$ puts
$e_k$ directly in high weight, even for mixed tuples, by nonnegative
block weight. Otherwise if $k_\beta+1\le N$ in some block, the source
has total at least zero there by order at most zero and nonnegative
weight. The nonterminal total-to-order rule puts $e_k$ in order at
most $N$ at $\pi_\beta$, again in $H^+$.

Only now use existence of a pairing measure. All levels satisfy
$N\le k_\beta<p^{a+1}$, and $c_*=N-10wh'$, $\delta_*=3h'$ satisfy
$c_*+w\delta_*\le N$, $p^a\mid\delta_*$. The full block set is finite
and lower and the coefficient field infinite of characteristic $p$,
so \cite[\texttt{JetDuality/Pairing}, lines 304--330]{Sernau} supplies
an admissible measure. Subtract the Dirac mass at $(0,(\pi_\beta))$.
In the coefficient comparison at zero the second pairing rule forces
some $|E_\beta|\le k_\beta-3h'$ for each nonzero scalar integral of
the difference. Thus $c_\beta\ge1+3h'$ and the source gives the
windowed order summand. The difference pairing lies in $H^+$, as does
the admissible pairing by annihilation. Hence the Dirac pairing
$F(0)e_k$ lies there too, since the translation quotients cancel.
Summing shows that the intersection lies in $H^+$. On $[-1/(8R),0]$
the source contains $V_0'$ and the other filtration is contained in
its left endpoint step. Relative dimension is therefore at least
$\lambda$ throughout, proving \eqref{eq:point-detect} by integration.

Finally let $b_s$ tend to infinity in the stage filter. Eventually
$b_s\ge R(12n)$, $R\mid b_s!$, and $p\ge R^{10w}b_s!$.
Set $\Delta_0=b_s!/R$ \emph{before} varying $a\ge n$. This proves
\eqref{eq:point-margins}, since $2^{113}wn\le R$. The prime bound
is on $\Delta_0$, not on $h'$. The allowed corner values in units
of $h'$ are $(2i-R^2)/2^{30}$, $0\le i<R^2$. At each such stage a
corner works for unboundedly many units by finite pigeonholing, with
the same corner for all points by the permutation argument. A second
finite choice in the ultrafilter fixes it eventually.
\end{proof}

\section{Quantitative heights for the pointed construction}\label{sec:pointed-height}

There are two roles for a denominator in this argument. For a line of
arbitrary depth we pay for its denominator by a weight on the original
entries. For the distinguished line of depth one we need a congruence
at its \emph{numerator}. We use separate pencils for these purposes.
All filtration cones, stage limits and arithmetic heights in this section
are over $\mathbb Q$; the quadratic field used to compute a row need not
be fixed. Logs are natural unless a base is indicated.

We use the graph and the distribution models of the preceding construction.
In particular $M$ counts the two ranges on the ten finite edges (including
$01$) separately, without division by two. Write
\[
\begin{gathered}
 n=1468866,\quad w=36n=52879176,\quad D=2000\cdot2^{28},\quad r=2^{16},\\
 c=2^{24},\quad c_o=rc,\quad b=2^{108},\quad d_{\max}=4b+1,\\
 R=2^{251},\quad N_d=2^{235},\quad N_F=2^{259},\quad
 v=578w+70=30564163798,\quad \lambda=2^{-v}.
\end{gathered}
\]
The $w$ blocks come from 34 input and two output rows. Put
\begin{equation}\label{eq:ph-indices}
\begin{aligned}
 F_*&=\log_2(B_g^{33}B_K)=11712745492, &u_*&=46664325,\\
 j_*&=31+u_*+13=46664369, & e_*&=2^{C-124},\\
 C&=251(j_*+2)+v=42276920919, &\nu&=281850,\\
 N_*&=P\nu=63082539600, &P&=223816,\\
 A&=C-132+37N_*=2376330885987.&&
\end{aligned}
\end{equation}
Thus 37 enters through the lower endpoint of a floor interval.

\begin{lemma}[Scales and the base]\label{lem:ph-base}
Let $M\ge 2^A$ and put
\begin{equation}\label{eq:ph-scales}
\begin{gathered}
 J=256M/e_*,\quad L=\lfloor J^{1/N_*}\rfloor,\quad X=L^\nu,
 \quad W=L^{32n},\\
 H_0=X^7,\qquad U=X^{4062},\qquad \mathcal L=JX^{4067},
 \qquad r_0=2^CH_0.
\end{gathered}
\end{equation}
One can choose an integer $t_0\ge2$ avoiding the marked factors of the
graph with $J\le H_0\log t_0\le2J$. For $t=t_0^{e_*H_0}$ one has
\[
 256M\le\log t\le512M,\qquad q_0=(t^r)^b=t_0^{r_0},\qquad
 2^CJ\le D_0:=\log q_0\le 2^{C+1}J.
\]
The ordinary input exponents at this base are $r_0d_i/b$ for input
form weights $d_i$, except for exponent zero on $U_0$. All are integers
in $[0,r_0]$. The first output is $1+M'/q_0$ with
$0<2|M'|\le q_0$ and $(M',q_0)=1$.
\end{lemma}

\begin{proof}
At the endpoint $M=2^A$ we have $J=2^{37N_*}$ exactly. Throughout each floor interval,
$L\ge2^{37}>1000n$, $N_*<2L$, $2\log(L+1)\le L$, and
\begin{equation}\label{eq:ph-floor}
 X^P\le J<(L+1)^{N_*}\le e^{L^2}\le3^{X^{4064}}.
\end{equation}
The following comparisons will also be used:
\begin{equation}\label{eq:ph-basic}
\begin{gathered}
 B_g\le W\le J/R,\quad H_0\le W^4,\quad J/W^4\ge2L^2+L,
 \quad W^{16}\le U,\\
 r_0+4H_0\le U,\quad 2^{C+1}J+1\le JX^{4054},
 \quad 4^{n+1}\le X.
\end{gathered}
\end{equation}
Indeed $235(n+1)+1\le37\cdot32n$, $N_*-128n>10$,
$L^{10}>R+2L^2+L$, and
\[
\begin{aligned}
 128n-7\nu&=186041898,&4062\nu-512n&=392815308,\\
 4054\cdot37\nu-C&=15381,&37\nu&>2(n+1).
\end{aligned}
\]
In particular $2^C+4\le X^{4055}$, which suffices after multiplication
by $H_0$. None of these upper estimates replaces $J$ by its lower
endpoint when an upper bound on $J$ is needed.

Here are the chart inputs to the choice of base. The 22 finite entries
are integers of height at most $5\cdot2^{45}M$; the eight retained
infinite entries have absolute value at most one and height at most
$2048M$. Use the same-edge normalized charts, with
$h(R_f)\le512000M$, and the positive clearing integer $Q$ for
$1/\Lambda$ and the eight infinite entries, $\log Q<2^{42}M$.
Mark the six finite scales and $C_f,E_f,W_f$, and the three infinite
scales, the retained factor and $W_\infty$ (in their chart normalizations).
Before choosing the base form $I_0$ from $d_1Q$, $d_1=2^{40}16365!$,
by multiplying by the absolute numerators and positive denominators in
lowest terms of these fourteen nonzero entries and $R_f$. Since each
pair costs at most twice the rational height and
$40\log 2+16365\log 16365<2^{18}$,
\[
\begin{aligned}
 \log I_0&<2^{18}+(2^{42}+90\cdot2^{45}+10\cdot2048+1024000)M\\
 &<2^{55}M=2^{47}e_*J\le J^2
\end{aligned}
\]
by $37N_*>C+64$. By \eqref{eq:ph-floor}--\eqref{eq:ph-basic},
$x=\exp(J/H_0)\ge\max(100,J^2)$. The coprime interval lemma
\cite[\texttt{CoprimeIntegers}, lines 60--64]{Sernau} with degree
one, nonzero integer $I_0$, house bound $e^{J^2}$ and lower endpoint
$x$ gives $t_0\in(x,x^2]$ prime to $I_0$; primality of $t_0$ is not
required. The assertions on $t,q_0$ follow since $rb=2^{124}$.

Only now take $0<N_f<Qt_0$ congruent to $t^{c_o}$ modulo $Q$ and
to $1$ modulo $t_0$; for $Q=1$ take $1$. Put
$\Gamma=t^{c_o}-N_f$, $K'=\Gamma/\Lambda$ and $B_{a,i}=N_aZ_{a,i}$,
$N_\infty=\Gamma$. Integrality follows from $Q\mid\Gamma$ and the
finite integrality. The chart gain gives
\[
 r\log|\Lambda|\ge(0.0018D-104\cdot136r)M-2^{60}>r\log t,
\]
since $M\ge2^{60}$ and $0.0018D-104\cdot136r-1-512r=29360123/5$.
Thus $|K'|\le t^{c_o-1}$ for either sign, since
$\log N_f<(2^{42}+512)M<256(c_o-r)M$ implies
$0<\Gamma\le t^{c_o}$. Also $|B_{a,i}|\le t^{c_o}$ by
$2^{42}+512+5\cdot2^{45}<2^{48}=256c_o$ and the infinite normalization.
The graph inputs are therefore of modulus at most one, with denominators
dividing $(t^r)^{d_i}$: in particular the $K'$ coordinate is
$(K'/t^{c_o-1})^r$ and the $N_f$ coordinate is $N_f/t^{c_o-r}$.
Use $b\mid r_0$, $d_i\le c_o\le b$ and $U_0=1$.

For clarity, in the graph clearing identity let $H_p=2^{42}$,
$d_0=63H_p$, $k=2^{72}$, $l=2^{36}$. The cleared integer
$M_0=\Gamma^{d_0}B_*(B/\Gamma)^{H_p}\mathcal P(B/\Gamma)$ has
$\log|M_0|\le d_0c_o\log t+2^{64}\log 2$ by the homogeneous degree
and coefficient one-norm bounds of the decoder. At every prime of $t_0$,
$N_f,\Gamma$ have residues $1,-1$; each marked factor at $B/\Gamma$
is a unit, as are $d_1$ and $\mathcal P=R_f B_*^{H_p}$ there by the
decoder identity. Thus $M_0$ is a unit at these primes. The numerator
$N_f^{c+1}\Gamma^{H_p-c}M_0$ of $\mathcal D$ over $(t^r)^k$ is
nonzero, prime to $t_0$, and has log modulus at most
$(rk-r)\log t+2^{64}\log 2<rk\log t-1$, since
$(c+1)(c_o-r)+(H_p-c)c_o=c_oH_p-r$ and $c_o(H_p+d_0)=rk$.
Its $l$th power gives $M'$. In particular $q_0+M'>0$ is prime to $t_0$
and
\begin{equation}\label{eq:ph-wprime}
 D_0-1\le\log(q_0+M')\le D_0+1\le JX^{4054}.
\end{equation}
\end{proof}

\begin{lemma}[Integral interpolation and noise]\label{lem:ph-interp}
Let $a=\lfloor\log_{16}(16J)\rfloor$, $a_0=a+2$. At each of the two
centres in $a_0$ variables
\[
 \left(\frac1{t_0\ell},\ \left(\ell^{-16^h}\right)_{0\le h\le a}\right),
 \qquad \ell=2,3,
\]
every integer $x$ with $|x|\le t_0^i e^J$, $i\ge0$ integral, admits an
integral polynomial representing $x/t_0^{i+3H_0}$ modulo the $n$th
power of the rational centre ideal, of total degree $\le i+4H_0$ and
coefficient moduli $\le U$. The two denominator products have a common
multiple of log at most $XJ$. For every jet depth $1\le j\le n$, the
number of noise entries together with $2w$ original entries is at most
$X^3$.
\end{lemma}

\begin{proof}
All fractions are reduced with twice the numerator at most the denominator.
Move the power coordinates in increasing order, then the mixed one.
The preceding product is a power of $\ell$ dividing a power of the next
denominator. Write $d=1+\sum_{h=0}^a16^h$. Since $J<16^a\le16J$,
$d<19J$. The products $t_0\ell^d$ have gcd $t_0$ and lcm $t_0 6^d$
even if $t_0$ shares factors with 6. The latter has log at most
$J/2+19J\log 6<XJ$, since $\log(t_0\ell)\le2J/H_0+3\le J/2$.

For the division argument of \cite[\texttt{Interpolant/Fractions},
lines 64--160]{Sernau}, suppose a coordinate is $1/q$, $q\ge2$,
and $P$ represents $q^h y$ with coefficient bound $q^h B$, $h\ge1$.
With $z=1-qT$, truncate $(1-qT)^{-n}$ below degree $h$ to obtain $b_0$.
Then $b_0z^n\equiv1\pmod{q^h}$. Reduce the coefficients of $Pb_0$
modulo $q^h$ to $[0,q^h)$, obtaining $R_0$. The integral polynomial
$(P-R_0z^n)/q^h$ represents $y$ to the same order, costs at most $h+n$
additional degrees and has coefficients bounded by
$B+(1+q)^n\le B+q^{2n}$. Put $q_h=\ell^{16^h}$, $E_h=q_h^{32n}$.
Division by $E_h$ costs at most $33n(h+1)$ degrees and changes bound
$E_h B$ to $B+h+\ell^{2n}$. At zero use exponent $32n$. For $h>0$
first divide by $q_h^{30n}$ at cost $31n$, leaving coefficient bound
$q_h^{2n}(B+1)=E_{h-1}(B+1)$, and apply induction.

Set $i'=i+3H_0$. Start with the constant $\ell^{i'}E_a x$, bounded by
$(t_0\ell)^{i'}E_a$ since $e^J\le t_0^{H_0}$. Divide by
$(t_0\ell)^{i'}$, leaving bound $2E_a$ because $16^a>J$ and
$\log\ell>1/2$. Divide by $E_a$. Since $a\le4L^2$ by
\eqref{eq:ph-floor}, the overhead $n+33n(a+1)\le H_0$ and
$2+a+3^{2n}\le U$ by \eqref{eq:ph-basic} and $3^{2n}\le W$.
This works at $i=0$; for $x=0$ one may simply take zero.

The independent coefficients are indexed by multi-indices in the
coordinate box of side bound $U$ with \emph{total} exponent $<j$
\cite[\texttt{FractionHeight/TaylorCoefficients}, lines 28--45;
\texttt{Jets}, lines 198--202]{Sernau}. By stars and bars their
number is at most $\binom{a_0+n}{n}$. Now
\[
 a_0+n\le3+n+\tfrac14 N_*\log_2(L+1)\le1.01\,\tfrac14 N_*\log_2 L,
 \qquad 3N_*<140000n,
\]
using $(3+n)/N_*<.001$ and $\log_2(1+1/L)<.001$.
The inequality $35000\log_2 L\le0.9L^{41/74}$ follows at $2^{37}$
from $100\cdot1295000^2<81\cdot2^{41}$ and thereafter by the increasing
ratio $L^{41/74}/\log L$. Since $n!\ge(n/e)^n$ by integrating $\log$,
$1.01e<3$ and $222\nu-41n=2347194$,
\[
 \binom{a_0+n}{n}\le(35000\log_2 L)^n
 \le0.9^n L^{41n/74}\le0.9^n X^3.
\]
Adding $2w$ still fits in $X^3$ since $20w\le X^3$. Also
$a_0+2\le X/2$ by $a\le4L^2$. This order at a rational centre is only used for
the coefficient interpolation, not as an order on the Witt grid.
\end{proof}

\subsection{The cost of a digit point}
Write $H=H_{\mathcal L}$ for the regularized height (infimum of witness
height plus $\mathcal L$ times the distance to the witness). We use the
digit filtration calculus of \cite{Sernau}. A window of length $j$
gives weight one to the first $j$ digits on its indicated interval of
spectral parameters $\mu$. Full norm means equality of the filtration norm
with the profile norm, computed with $d\mu/\mu$ and summed in square over
entries and digits. A digit-uniform tuple has finite dependence and joint
full norm on $(1/2,3/2]$ at length $n$. Write $B_j$ for the band
$\mu\mathbf1_{(1/2,3/2]}$ on the first $j$ digits, zero elsewhere.
Digit weights here are nonnegative combinations of the $B_j$, $j\le n$.

\begin{lemma}\label{lem:ph-digit}
For a digit-uniform tuple of $s$ random rational integers with log-house
at most $X^{4064}$ and digit weights bounded entrywise by $a' B_n$,
$a'\ge0$, its point $x$ satisfies
\[
 H(x)\le sa'J/X^{12209},\qquad \|x\|^2\le2ns(a')^2.
\]
The norm estimate does not require the house bound.
\end{lemma}

\begin{proof}
The norm assertion follows from full norm, since the squared band integral
is $\int_{1/2}^{3/2}\mu\,d\mu=1$; see \cite[\texttt{DigitUniformTuple},
lines 228--240]{Sernau}. For the height use the following parameters:
\[
\begin{gathered}
 B_0'=X^{4064},\quad Q_b=3^{B_0'},\quad N=Q_b^3,\quad
 \chi=(JX^{20344})^{-1},\quad d=X^{-32556},\\
 M_1=X^{170917},\quad t_1=X^{-101738},\quad M_1t_1=X^{69179},
 \qquad (\chi\mathcal L)^2=X^{-32554}.
\end{gathered}
\]
Take a rank-one box pair $V,Y$ of sides $Q_b^6,Q_b^4$ as in
\cite[\texttt{DigitHeight/\allowbreak OneMoreDigit}, lines
121--166]{Sernau}. For $0\le j<n$, $1/2\le l_0\le3/2$, require
full norm of the windows of lengths $j+1,j$ on $(l_0,3l_0]$ on
$(V+uY,Y)$ for \emph{every} $u\in\mathbb Z$. Denote the corresponding
points by $x_u$, the cheapest lifts of their limit filtrations at price
$\chi H$ by $y_u$, and the right-window height by $h_Y$. We prove
\begin{equation}\label{eq:ph-step}
 H(x_u)\le 3h_Y+J/X^{12210}\quad\text{for some }u.
\end{equation}

\emph{Local conditions.}
The two windows are compact, interlace and have small gaps after scaling
by $l_0$: the only unit drop occurs at $\mu>l_0$. They are period sums
at $3$, and $\rho^2:=\|x_u\|^2=(2j+1)\log3\le X^2$.
Use the singleton integer basis and reduction modulo $3^{j+1},3^j$
respectively, with kernels $(3)^{j+1},(3)^j$. We have
$3^{j+1}\mid Q_b$, $(Q_b^3,3)=(3)$ as ideals, and $3Y$ fits the
bound $Q_b^5$. The right period records the class of a finite-dependent
variable uniform modulo $3^j$ under reduction at 3; for $j=0$ its
window is empty, the class constant and the kernel the unit ideal
\cite[\texttt{OneMoreDigit}, lines 81--94, 137--152]{Sernau}.

Use the local tests of \cite[\texttt{Lift/Residue/OneDigit}, lines
170--180, 239--254, 287--337]{Sernau} with loss zero:
$14+j\le B_0'$, $i=X^{13000}>0$, $2i^8\le Q_b$ and
$\chi l_0\le(3/2)X^{-244160}\le i^{-18}$. For the distance from a
box variable to its reduced class use the estimate \emph{before} the
final relaxation there, with $i'=X^{32690}$. Its only size test is
$2(i')^8\le Q_b$, since the carry margin is at most $2/Q_b$ of the
side. Both exponential comparisons follow from
$1+8\cdot32690\log X<X^{4064}$. In rank one the distance bound is
$2/(i')^2$. Thus at the six light marks $\infty,N,3,0,1,2$ one can
use radius $l_0 X^{2033}$ and error $l_0X^{-65378}$: the reduced
information points have height zero, weights at most $3l_0$, squared
norms at most $7\log Q_b$, and
\[
 3\sqrt{7B_0'\log3}\le X^{2033},\qquad
 6l_0X/(i')^2\le l_0 X^{-65378}.
\]

\emph{Node degree.} Full norm identifies the reduction of $x=x_u$
with the limit filtration. For $y=y_u$ the cheapest-lift inequalities
\cite[\texttt{Lift/Pencil/CheapestLifts}, lines 73--184]{Sernau}
on centered points give
\[
 \langle x,z\rangle-\chi H(z)\le\langle y,z\rangle,
 \qquad \|y\|^2\le\langle x,y\rangle-\chi H(y).
\]
Taking $z=x$ shows $D_y^2\le\chi(H(x)-H(y))\le\chi\mathcal L D_y$
for $D_y=\operatorname{dist}(x,y)$; also $\|y\|\le\rho$.
For $0<t'\le1/2$, the cosine identity gives
\[
 \operatorname{dist}(x,t'y)^2=(1-t')^2\rho^2+
 2t'(1-t')(\rho^2-\langle x,y\rangle)+(t')^2D_y^2.
\]
Use the tangent to the square root at $(1-t')^2\rho^2>0$.
The local degree forced by the scaled window is $l_0\rho^2$, with
distance charge $l_0\rho\operatorname{dist}(x,t'y)$: compact support,
finite dependence and the gap test above give translation absorption and
the scaled local condition of \cite[\texttt{Lift/DigitPoint/ParabolicDegree},
lines 92--154; \texttt{Lift/FullNorm/Main}, line 476]{Sernau}.
Subtracting $\chi H(l_0t'y)$, the remaining degree is at least
\[
 l_0t'\|y\|^2-l_0\frac{(t')^2D_y^2}{2(1-t')}
 \ge l_0t'\|y\|^2-l_0(t')^2(\chi\mathcal L)^2.
\]
We use this with $t'=t_1$, not a loss proportional to $t_1^2\rho^2$.

\emph{Fibre height.} Choose $u$ minimizing $\|y_u\|$ on the integers
in $[N+1,2N]$. Let $D_*$ be the product of the first 64 primes, each
to power $X^{3300}$. Then $\log D_*<X^{3301}$ (all these primes are
below 400), $D_*<(N-1)/2$, and $(1+X^{3300})^{64}>M_1$.
Use $M_1$ distinct positive divisors as offsets from $u$ towards the
longer side of the interval. This fixes the nodes before any subset of
distinct light marks is prescribed.

For a marking $z_v$ on these nodes and such a subset, let $f$ be its
Harder--Narasimhan fibre at $u$. If $n_v$ is divisible by each distance
to another finite point (including $u$), with the same rule at $u$,
put $D_v=\log(4N n_v)$. The pole-disc estimate gives
\begin{equation}\label{eq:ph-poles}
 H(f)-\sum_v H(z_v)\le 2\sum_v D_v\|z_v\|^2+
 2D_u\left(\sum_v\|z_v\|\right)^2.
\end{equation}
Indeed use radii $(4N n_v)^{-1}$, functions $n_v/(x-v)$ and
$n_\infty x$, and discs $x=w'+n_{w'}Z$ or $1/x=n_\infty Z$ at infinity.
In the pole-disc criterion of \cite[\texttt{Lift/FibreHeight/Poles},
lines 44--70; \texttt{Lift/Height/Lipschitz}, lines 252--261,
311--369, 423--434]{Sernau}, $Z$ times the function has integral
series by the two divisibilities. Its majorant divided by $n_v/n_{w'}$
is one on the diagonal, at most $(4N|w'-v|-1)^{-1}$ off the finite
diagonal, at most $(4N)^{-2}/(1-|v|/(4N))$ on the infinite disc for
finite $v$, and at most $|w'|/(4N)+(4N)^{-2}$ in the opposite case.
These are at most one since the finite houses are $\le2N$.
Clearing the linear local parameters gives the integral homogeneous
identities with zero finite loss. The witness bound has coefficients
$D_v/2,D_u/2$; witnesses of norms $\le2\|z_v\|$, the fibre norm bound
by their norm sum and the fibre distance bound by the sum of distances
give \eqref{eq:ph-poles} on taking infima.

Take $n_\infty=1$, $n_u=D_*\prod_{v\text{ finite light}}|u-v|$ and
at each other finite point the product of its incident distances.
Then $D_u\le100X^{4064}$, $D_v\le26X^{174981}$ elsewhere, since
$\log(4N)\le13X^{4064}$ and there are at most $M_1+6$ marks.
At nodes take $z_v=l_0t_1y_v$. The right side of \eqref{eq:ph-poles} is
at most
\[
\begin{aligned}
 E_f={}&l_0^2\big[52X^{174981}(M_1t_1^2\rho^2+6X^{4066})\\
 &\hspace{40mm}+200X^{4064}(M_1t_1\rho+6X^{2033})^2\big]
 \le1200l_0^2X^{179047},
\end{aligned}
\]
using $M_1t_1^2\rho^2\le X^{-32557}$ and
$4064+2\cdot69180=142424$.

\emph{Averaging.} Let $h$ be the joint Harder--Narasimhan filtration,
$\tau_u$ the limit filtration at $u$, $\Delta_{\rm orb}$ the orbit
degree bound, and $\beta_v$ the priced local values. The local-degree
sum for interlaced windows at the unmarked point $u$ gives
\[
 \sum_v\beta_v+\chi\sum_v H(z_v)-\Delta_{\rm orb}
 \le\langle\tau_u,\widehat f\rangle.
\]
Here $\widehat f$ denotes cone reduction. Subtract $\chi H(f)$, use
\eqref{eq:ph-poles} and the gradient inequality at $u$ for the centered
fibre, and use $\|f\|\le\|h\|$. Thus
$\sum_v\beta_v-\Delta_{\rm orb}-\chi E_f\le\|y_u\|\,\|h\|$.
Apply the mean-filtration degree inequality
\cite[\texttt{ModP/ParabolicBundle/HNFiltration/Basic}, lines 585--589;
\texttt{Lift/Pencil/CheapestLifts}, lines 198--270]{Sernau}
to the node mean with common positive weight $l_0t_1$.
The nodes are distinct, $\|y_v\|\ge\|y_u\|$ at every node, and the
light norm sum is at most $6l_0X^{2033}$. Thus the light penalty is at
most $(6l_0X^{2033})^2/(M_1l_0t_1)$. Including both node costs and
the light errors, the allowance above $\Delta_{\rm orb}$ divided by
$l_0$ is at most
\[
\begin{aligned}
 &M_1t_1^2 X^{-32554}+6X^{-65378}+36X^{4066-69179}
      +1800X^{179047-P-20344}\\
 &\hspace{10mm}\le1837X^{-65113}+6X^{-65378}<X^{-65112}=d^2.
\end{aligned}
\]
The same finite-degree mean works for all distinct light tests. Its
distance to a constant filtration is at most the largest node distance,
and its inner product with a constant preserves common lower bounds at
the nodes, by the mean inequalities in the cited proof.

\emph{Reduction and iteration.} Set $t'=l_0/(1+d)$. At infinity the
test of weight $3t'$ fits the radius. The orbit degree minus the gap
integral at $3t'$ is at most $3t'(j+1)d^2$. Consequently the loss in
the hub comparison is at most
\[
 \frac{3t'(j+1)d^2+l_0d^2}{l_0-t'}\le(3n+2)d.
\]
Here we use the residue comparison of \cite[\texttt{Lift/Residue/OneDigit},
lines 397--459, 472--551]{Sernau} before rounding its errors.
Specifically the mean inner-product bound applied to opposite information
(height zero) gives the fibre cap. The boxes for $V+NY,V,V+3Y$ have
exponents $7,6,6$ with the stated carry margin; each shift reduces to
zero at 3. Independence of the two box classes supplies the test at
infinity. The three-lattice inequality there, with
$(N,3)(3)^j=(3)^{j+1}$, loses at most
$3(\chi h_Y+(3n+2)d)$ in inner product. More explicitly, let
$m_L=(j+1)\log3$, $m_R=j\log3$, let $w_0$ be the fibre of the reduced
mean at zero, and $z$ the reduced information point of the joint residue
pair. Write $\phi_1,\phi_2,\phi_3$ for the inner products of $w_0$ with
the three box classes and $\psi$ for that with the class of $Y$ modulo
$3^j$. The hub bounds are $\phi_i\ge m_L-(3n+2)d$; the recorded right
period, seen at every shear, gives $\psi\ge m_R-\chi h_Y$.
The three-lattice inequality is
\[
 \phi_1+\phi_2+\phi_3+3\psi\le\langle w_0,z\rangle+2(m_L+m_R).
\]
Now $\|z\|^2=m_L+m_R=\rho^2$ by uniformity. The distance comparison of
the mean with zero and nonexpansion of reduction give some shear $s'$
with $\|w_0\|\le\|y_{s'}\|$. Expanding $\operatorname{dist}(w_0,z)^2$ gives
\[
 0\le\|y_{s'}\|^2-\rho^2+6(\chi h_Y+(3n+2)d).
\]
By full norm, $2\chi H(x_{s'})\le\rho^2-\|y_{s'}\|^2+(\chi\mathcal L)^2$
\cite[\texttt{OneMoreDigit}, lines 164--166]{Sernau}.
Since $6(3n+2)\le X^2$ and $(\chi\mathcal L)^2=\chi J/X^{12210}$,
this proves \eqref{eq:ph-step}.

For a single full window on an integer $V_0$ bounded by $Q_b^4$, add
independent box noise $T,Y$ so that $(V_0+T,Y)$ is a box pair. The
right window is full by uniformity modulo $3^j$, and $(T+uY,Y)$ is
independent of $V_0$ for every $u$. The full-norm sum and independent
restriction rules of \cite[\texttt{OneMoreDigit}, lines 184--238]{Sernau}
therefore supply the all-shear hypothesis and remove the noise after
\eqref{eq:ph-step}. The right variable again fits $Q_b^4$. Starting at
zero digits gives $4^jJ/X^{12210}$ at length $j\le n$.
Finally add a fresh uniform integer from $[0,9^n)$, independent of the
entry. It fills $(1/2,9/2]$ and has log-house $\le W^{16}\le U$;
the sum has log-house $\le4B_0'\le4\log Q_b$. For any
$1/2\le l_0\le3/2$ the intersection of $(1/2,3/2]$ and $(l_0,3l_0]$
is $(l_0,3/2]$. Restricting by the two windows costs a factor two and
integrating the ramp of height two costs another two
\cite[\texttt{DigitHeight/SmallIntegers}, lines 76--216]{Sernau}.
Independent restriction returns the original entry. Now $4^{n+1}\le X$;
the coefficients of the low bands on each entry sum to at most $a'$
after deleting $B_0=0$. Sublinearity proves the result.
\end{proof}

\subsection{Specialization of the spectral inputs}
\begin{lemma}\label{lem:noisy-specialization}
With the scales \eqref{eq:ph-scales}, the spectral hypotheses of
Lemma~\ref{lem:point-detect} hold. One may use a single noisy array
for all the order and weight tests for a fixed rational solution.
\end{lemma}
\begin{proof}
Take the tuple $G$ of $2w$ independent integer representatives modulo
$3^{2n}$ on fresh sites, and use a single additional such entry when
testing the lowest digit. The uniform-box full-norm calculation of
\cite[\texttt{DigitHeight/DigitUniformTuple}, lines 66--97, 114]{Sernau}
applies: the tuples depend on finite patterns, are independent of the
constant auxiliary variable and have the full window $(1/2,9/2]$ of
length $n$. Indeed their reductions modulo $3^{2n}$ are jointly uniform.
Their log-house is at most $2n\log 3\le U$. Restriction gives full
norm on $(1/2,3/2]$. Adjoin residue noise to the whole tuple as in
Section~\ref{sec:balanced}. It is uniform jointly with the determining
pattern, the condition of \cite[\texttt{Lift/DigitPoint/DigitFiltration},
lines 575--606]{Sernau}.

Here is the reduction argument, to specify which part of the
construction is independent of the numerical height scales. For a
fixed nonsingular integral linear map $g$ on the entries and digit
profiles $0\le A_i\le U B_n$, the point on $gG$ reduces with noise
to the digit filtrations on $g(G+D)$, where $D$ here denotes the fresh
noise. We follow the proof of
\cite[\texttt{FiltrationLiouville/ReductionWithNoise}, lines 101--112]{Sernau}
with $U=X^{4062}$, rather than invoking its packaged height scales.
The first equality identifies reduction of the digit point on $gG$
with its limit digit filtration. Full norm for the common profile
$UB_n$ passes through $g$ and then to the supported profiles $A_i$;
see \cite[\texttt{Lift/FullNorm/Rules}, lines 164--168;
\texttt{Lift/FullNorm/Main}, lines 148--151, 470--479]{Sernau}.
The common full norm on $G$ follows by restriction and scaling of the
window (the band is bounded by twice its indicator). For the second
equality, exchange beside the same noise, every output profile is
dominated by the common profile on every input it uses, and $g$ is
onto on residues away from the prime divisors of $\det g$; see
\cite[\texttt{Lift/DigitPoint/DigitFiltration}, lines 185--192,
707--767]{Sernau}. In particular this applies to the identity and
to replacing one entry by $t_0^i X_\beta+N'V_\beta$ while retaining
the other entries, with determinant $t_0^i$. Reduction at the latter
entry reads the sheared line: after shearing by $N'/t_0^i$ at this
entry, multiply just that first coordinate by $t_0^i$. This diagonal
map has determinant $t_0^i$ and uses only the equally weighted input
in each coordinate, so it fixes the filtration eventually by
\cite[\texttt{Lift/DigitPoint/Basic}, lines 119--129]{Sernau}.
This is the comparison of
\cite[\texttt{FiltrationLiouville/ModPrimes}, lines 175--208]{Sernau}
applied to one entry rather than all first entries.

Keep the same determining pattern, noise $D$ and dominating profile
throughout. We use the closure argument of
\cite[\texttt{FiltrationLiouville/ReductionWithNoise}, lines 34--59,
118--200]{Sernau}. Reduction is a monotone isometry, and the two
monotone projections beside noise are contractions inverse to one
another on exchanged pairs, so they preserve distances there; see
\cite[\texttt{Lift/FiltrationCone/GenericReduction}, lines 249--272;
\texttt{Lift/DigitPoint/DigitFiltration}, lines 614--669]{Sernau}.
For each of these three maps, monotonicity bounds the images of the
meet and join in opposite directions; the meet--join distance identity
and nonexpansion force equality in both comparisons. Thus exchange
persists under both operations. Constants and shifts are preserved,
and exchange of zero also gives inner-product convergence. In particular
distances to truncations converge, as do relative values.

For the one-entry identity map take $A=B_1$. Its profile is compactly
supported; the spectral norm identity at almost all stages gives
squared norm $\int_{1/2}^{3/2}\mu\,d\mu=1$. The filtration belongs to
the centered cone and depends on the uniform residue variable, which
has finite support in the sites. Its mean is therefore zero by
\cite[\texttt{ModP/Family/Basic}, lines 91--99;
\texttt{ModP/CenteredPoint/Main}, line 66]{Sernau}.
The low-digit identity transfers this filtration to depth one once
$b_s\ge n$, and local permutations preserve dimensions for all other
uniform one-digit variables.
These are the norm and transport steps of
\cite[\texttt{FiltrationLiouville/OneDigit}, lines 90--132;
\texttt{ModP/SpectralMeasure/Laws}, lines 120--132]{Sernau}.
The sharper clipping and corner estimates were proved in
Lemma~\ref{lem:point-detect}. Finally, reduction to depth $n$ and
the target shear change just the first readings to $x_\beta(z_i+\cdot)$
by \cite[\texttt{JetDuality/Main}, lines 55--98]{Sernau}, since
each first reading uses at most $n$ digits. This proves the assertion.
\end{proof}

\subsection{The two pencils}
For a positive integer $A'$ write $P_{A'}$ for the divisor pairing,
$e_{A'}(x,y)=P_{A'}(x,y)-\log A'\langle x,y\rangle$ for its excess,
and $\delta_{A'}(x,y)=\frac12\log A'(\|x\|^2+\|y\|^2)-P_{A'}(x,y)$
for its defect. Both are nonnegative. Use the jointly digit-uniform small
integers $(X_\beta,V_\beta)$ on the $w$ blocks, of log-house $\le U$.
One can take the fresh uniform box of side $9^n$ on each entry, as in
\cite[\texttt{DigitHeight/DigitUniformTuple}, lines 69--97]{Sernau}.
Write $x_\beta(i,N')$ for the point on
$t_0^i X_\beta+N'V_\beta$ with band $B_j$ for the depth $j$ of the block.
Write $\eta_\kappa$ for the point of weights $\kappa_\beta B_n$ on the
$V$ entries, with integers $0\le\kappa_\beta\le r_0$.

\begin{lemma}\label{lem:ph-pencil}
For $0\le i\le\kappa_\beta$ integral and $N'\in\mathbb Z$ with
$|N'|\le t_0^i e^J$, including zero,
\begin{equation}\label{eq:ph-line}
 H(x_\beta(i,N'))-e_{t_0}(x_\beta(i,N'),\eta_\kappa)\le(1+16wn)J.
\end{equation}
At depth one, with $w'=q_0+M'$ as in Lemma~\ref{lem:ph-base},
\begin{equation}\label{eq:ph-cong}
 \delta_{w'}(x_\beta(r_0,w'),x_\beta(0,0))\le4J/X^{4057}.
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:ph-line} give the $2w$ entries $G=(X,V)$ degree bounds
$\kappa'=(0,\kappa)+4H_0$ entrywise. Write the line as $\sum_\alpha z_\alpha G_\alpha$.
The nonzero slots are among the two with coefficients $t_0^i,N'$.
At each centre use Lemma~\ref{lem:ph-interp} to represent
$z_\alpha/D'$, $D'=t_0^{i+3H_0}$, to order $n$. For the first slot
use $x=1$ at exponent zero, for the second $x=N'\in\mathbb Z$ at
exponent $i$, and elsewhere take zero. Write the resulting polynomials
as $\Psi_\alpha(T)=\sum_e c_{\alpha,e}T^e$. The input is the ordinary
array $c_{\alpha,e}\in\mathbb Z$, with $|c_{\alpha,e}|\le U$ and
$c_{\alpha,e}=0$ for $|e|>\kappa'_\alpha$, not the cleared Taylor jets.
Here $\kappa'_\alpha\le U$.
Use the \emph{same} independent uniform noise
coefficients $a_e$ at both centres on the low exponents $|e|<j$;
they have log-house $\le U$ by the box construction. Form the Taylor
coefficients of $a+\sum G_i\Psi_i$ with jet weight $B_{j-|e|}$ for
$|e|<j$, zero otherwise. The flag gives weights $|e|B_n$ to the noise
and $\kappa'_iB_n$ to $G_i$. Exceptionally take just the order-one
system $X_\beta+(1+T)V_\beta$ with flag on $V_\beta$, centre $M'/q_0$,
previous product one, and two entries. The denominator of this move is
$q_0$, not $w'$.

Here and below the jet coordinates are cleared by the Taylor denominators
as in \cite[\texttt{FractionHeight/Jets}, lines 222--261, 320--371]{Sernau}.
Translation of one variable is the one-variable Taylor chart on the
full coefficient box. The low coefficient change with the original
entries retained is invertible (triangular Taylor shift on the noise
block with nonzero diagonal). Thus it preserves full norm, including at
each integral mark. Increasing an order by one drops at most one digit
and raises the degree weight by one. This gives interlacing, the small
gaps of the band and degree balance. A coefficient of order $e$ only
reads entries of degree weight $\ge|e|$, by the degree bounds on $\Psi$;
hence the flag absorbs the translations. Computing inner products in the
changed coordinates gives the profile inner product of jet and degree
weights, since only low orders count. These are the hypotheses for the
far-fibre identity, including for the two-entry triangular change in
the exceptional case. Adding a nonnegative multiple of the flag to the
jet preserves the identity by the flag-addition rule
\cite[\texttt{FractionHeight/OneStep}, lines 113--216]{Sernau}.

For a move to $t'/Q'$ with $(t',Q')=1$ and $2|t'|\le Q'$, let $A'$
be the previous denominator product, dividing a power of $Q'$. Let $\xi(s)$
be the moving jet at $s/Q'$ (possibly with previous flag shares),
$\omega$ the flag and $\dotplus$ the cone sum. Mark $-1,\ldots,-K$
by $\xi(-vQ')$ for $1\le v\le K$ and infinity by $\omega$.
The marks are distinct, and the far fibre equals $K\mathbf x$, where
$\mathbf x=\xi(t')\dotplus K^{-1}\omega$. Put
\[
 c_{m,A'}(z)=H_{m\mathcal L}(z)-e_{A'}(z,\omega).
\]
Use the following parameters: $T_1$ is the truncation radius, $M_2$
the norm bound for individual marks, $V_1$ the bound on $\log Q'$ and
$\log A'$, $V'_1$ the comparison log bound, $D_c$ the decrement of $m$,
$C_c$ its cap, $\theta$ the step allowance and $h_*$ the small height bound.
In this display only, use local exponents $k_1,t_2,a_1,b_1,d_1',f_1,e_1,g_1$:
\[
\begin{gathered}
 (K,T_1,M_2,V_1,V'_1)=(X^{k_1},X^{t_2},X^{a_1},JX^{b_1},JX^{b_1}),\\
 (D_c,C_c,\theta,h_*)=(X^{d_1'},X^{f_1},JX^{-e_1},2JX^{-g_1}),\\[2pt]
 \begin{array}{c|rrrrrrrr}
 & k_1&t_2&a_1&b_1&d_1'&f_1&e_1&g_1\\ \hline
 \text{ordinary}&8135&4067&4064&1&8138&8139&2&8144\\
 \text{exceptional}&8115&2&1&4054&8105&8106&4057&12209
 \end{array}
\end{gathered}
\]
The logs follow from Lemma~\ref{lem:ph-interp} and
\eqref{eq:ph-wprime}. In the ordinary chain the accumulated share
is at most $a_0/K\le1$. Even jet plus flag fits $UB_n$ since
$|e|+1\le n$ on the noise. Exceptionally the unmodified jet and flag
each fit $B_n$. At the near end keep the unmoved integral coordinates
of log-house at most $X$: these include all required marks since
$\log K\le X$. The input count and weight bounds $(s,a')$ are
$(X^3,U)$ and $(2,1)$. At integral centres use ordinary Taylor
coefficients with denominators reset to one, not the array cleared
for the rational endpoint. The two arrays differ by nonzero rational
coordinate scalings, units at almost all stages, so the represented
digit point is unchanged. The Taylor log-house at integral centres is
at most $3U+a_0U(X+2)\le X^{4064}$, with $a_0=1$ exceptionally:
the first term counts the input, coefficient and summation costs,
and in each variable the powers, binomial factors and sum over degrees
cost at most $U(X+2)$. Here $a_0+2\le X/2$ in the ordinary case.
Thus Lemma~\ref{lem:ph-digit} gives heights $\le h_*$ at the near end
and for the flag, and norms $\le M_2$ also away from the near end:
$12209-3-4062=8144$, $2n X^3\le X^4$, $4n\le X^2$.
In each column $M_2\le T_1$ and
$2a'(2^{18}sn+5+2X)\le T_1$, since $2^{20}n<X$.
The tail bound of \cite[\texttt{DigitUniformTuple}, lines 242--252]{Sernau}
with tail parameter $X$ is $4a'e^{-X}\le4U/J^2$ by $X\ge2L^2$.

For both pencils the six required comparisons are
\begin{equation}\label{eq:ph-six}
\begin{gathered}
 C_ch_*\le\theta,\qquad 2V'_1M_2\le\mathcal L,\qquad
 2V'_1h_*(2M_2)^2\le\theta^2,\\
 \frac{V_1M_2^2}{2K}+\frac{5K^2M_2^2}{2}\le\theta/2,\qquad
 6(2V_1+K)(K+1)T_1\le D_c\mathcal L,\\
 47(K+1)^4T_1^2+C_c\mathcal L(K+1)4U/J^2\le\theta.
\end{gathered}
\end{equation}
For an explicit check, split the two sums. The eight differences of
exponents, using $J\ge X^P$, are, in order,
\[
\begin{aligned}
 (&g_1-f_1-e_1,\ 4067-b_1-a_1,\ g_1-b_1-2a_1-2e_1,\\
  &k_1-b_1-2a_1-e_1,\ P-e_1-2k_1-2a_1,\ d_1'+4067-b_1-k_1-t_2,\\
  &P-e_1-4k_1-2t_2,\ 2P-e_1-f_1-4067-k_1-4062).
\end{aligned}
\]
They evaluate to
\[
\begin{array}{c|rrrrrrrr}
 \text{ordinary}&3&2&11&4&199416&2&183140&423227\\
 \text{exceptional}&46&12&39&2&203527&1&187295&419225.
\end{array}
\]
Indeed $K\le V_1$, $K+1\le2K$; after dividing by the indicated
right sides the multipliers are bounded by
$(2,2,16,1,5,36,752,8)$, with $752=47\cdot16$. Even the sums fit.

Here is how these tests enter the pencil law. For $1\le m\le C_c$
the first bounds $c_{m,A'}$ at the small points by $\theta$, by scaling
the regularization parameter. The next two give $c_{m,A'}(z)\ge-\theta$
for $\log A'\le V'_1$ and $\|z\|\le2M_2$: the excess is at most
$H(z)+\sqrt{2\log A' H(\omega)}\|z\|$ at level $\mathcal L$
\cite[\texttt{DigitHeight/Scales}, lines 229--244]{Sernau}.
For the cancellation in the pencil law, denote the marked points by
$z_v$ (including $\omega$), and write $p_*$ for the sum over the finite
marks of the pairings of $\mathbf x$ with $z_v$ at $t'+vQ'$.
The far-fibre terms other than heights are, by homogeneity,
\[
 K\big(P_{A'Q'}(\mathbf x,\omega)+p_*\big)
 -\sum_v P_{A'}(z_v,\omega)-\log Q'\,(K\|\mathbf x\|)^2.
\]
Since $\sum_v\langle z_v,\omega\rangle=K\langle\mathbf x,\omega\rangle$
by the far-fibre identity, inserting the excesses cancels $\log A'$
and leaves
\[
 K\big(e_{A'Q'}(\mathbf x,\omega)+p_*
 -\log Q'(K\|\mathbf x\|^2-\langle\mathbf x,\omega\rangle)\big)
 -\sum_v e_{A'}(z_v,\omega).
\]
This is the cancellation of \cite[\texttt{FractionHeight/OneStep},
lines 267--304]{Sernau}. The local pair sum retains the first defect. Indeed the weights at
$t'+vQ'$ are at most $\log Q'+K$; all other defects are nonnegative.
With $\|\mathbf x\|\le2M_2$, the cosine identity
\[
 \|\xi(t')\|^2=\|\mathbf x\|^2+\|\omega\|^2/K^2
 -2\langle\mathbf x,\omega\rangle/K
\]
leaves above $\log Q'(K\|\mathbf x\|^2-\langle\mathbf x,\omega\rangle)$
at most the fourth left side. The fifth comparison pays the Lipschitz
constant of the local terms with the decrement $D_c$; the sixth pays
the truncated pencil error and all $K+1$ tails. Thus, by the far-fibre
height and local-sum inequalities of \cite[\texttt{FractionHeight/OneStep},
lines 227--254, 314--385]{Sernau}, if
$c_{m+D_c,A'}(\xi(-vQ'))\le b_0$ at all finite marks and $m+D_c\le C_c$,
then
\[
\begin{aligned}
 K\big(c_{m,A'Q'}(\mathbf x)+\delta_{t'+Q'}(\mathbf x,\xi(-Q'))\big)
 &\le Kb_0+\theta+K\theta/2+\theta\\
 &\le K(b_0+\theta),
\end{aligned}
\]
since $K\ge4$. This uses divisibility of $A'$ by no new primes outside
$Q'$ (that is, $A'\mid (Q')^h$ for some $h$), not mutual coprimality
of successive denominators.

Ordinarily $5+a_0D_c\le C_c$. Inducting from the integral centres gives
$(a_0+1)\theta$ at multiplier 5. Add the degree part on the noise and
remove the extra flag share. In the common jet coordinates the desired
point is jet plus the noise-degree weight; the two summands used for
the comparison add to this weight plus $(a_0/K)$ times the flag.
Thus the flag inner-product inequality holds by nonnegativity of the
profile products and the distance is at most $a_0M_2/K$. Since
$V_1M_2\le\mathcal L$, the cone-sum estimate at multipliers 5 and 3
\cite[\texttt{OneStep}, lines 86--105; \texttt{Jets}, lines 467--513]{Sernau}
gives at multiplier 3
\[
 (a_0+2)\theta+4\mathcal L(a_0/K)M_2\le2J/X
\]
by $4067+4064-8135=-4$. We now identify the two points, including
the noise-degree part. Write $A_0(T)=\sum_{|e|<j}a_eT^e$ and
$A_1(T)=D'A_0(T)+\sum_\alpha z_\alpha G_\alpha$. For either centre
$c'$ the interpolation identity gives
\[
 D'\left(A_0+\sum_\alpha G_\alpha\Psi_\alpha\right)
 \equiv A_1\pmod{(T-c')^n}.
\]
Keeping $G$ fixed, in orders below $j\le n$ the cleared coefficients
are therefore, up to nonzero coordinate scalings, the Taylor coefficients
of $A_1$. The coefficient at $e$ reads only $e'\ge e$ with diagonal
one before clearing. At total degree $d'$ the combined weight is
$B_{j-d'}+d'B_n$; its forward difference is
$B_n-(B_{j-d'}-B_{j-d'-1})\ge0$. Thus both the triangular change and
its inverse read only equal or higher weights. They preserve the digit
point; restoring the constant also preserves the separate noise flag
since it has weight zero there. This identifies the filtered points,
not the noisy Taylor arrays, using the same noise and $G$ at both centres
\cite[\texttt{FractionHeight/Jets}, lines 94--102, 277--303, 425--459]{Sernau}.
Modularity of excess for the two factors $2^d$ and $3^d$, with
$d=1+\sum_{h=0}^a16^h$, gives the sum of the two bounds as a bound for the sum
at $t_0$ and at the common multiple. The latter is bounded below by
$-\theta$, so the charge at $t_0$ is at most $4J/X+J/X^2\le J/2$.

For the noise removal, the raised point on $G$ has norm at most
$X^{4064}$ and $(2J/H_0)X^{4064}\le\mathcal L$. The local functional
given by pairing at $t_0$ with this raised point is invariant under the
stabilizer of $G$, since the point depends only on $G$. At the information
point of the independent noise the pairing dominates a multiple of the
inner product, which is zero by independence. These are the conditions
for moving the functional across the independent restriction, from level
$3\mathcal L$ to $\mathcal L$; see
\cite[\texttt{FractionHeight/Main}, lines 157--173]{Sernau}.
Separately, the noisy point and flag have nonnegative inner product in
common coordinates.
Raising the weights on the noise from zero to their degrees increases
the pairing by at most
\[
 (2J/H_0)n(X^3n)^2=2Jn^3/X\le J/2
\]
by $4n^3\le X$; this is the count-dependent bound of
\cite[\texttt{FractionHeight/Main}, lines 39--76, 120--230, 285--337]{Sernau}.
Lowering the original weights by $4H_0$ costs at most
$4H_0 n(2w)\log t_0\le16wnJ$. In the nonsingular triangular coordinates
replacing $X_\beta$ by the line and retaining all $V$ entries, line and
weight have disjoint supports, hence inner product zero
\cite[\texttt{FiltrationLiouville/Fractions}, lines 103--144]{Sernau}.
The pairing is all excess, proving \eqref{eq:ph-line}.

Exceptionally $1+D_c\le C_c$. The near bound $\theta$, one move and
the lower bound $-\theta$ leave defect at most $3\theta$.
Removing $\omega/K$ changes the defect by at most
$(V_1+1)2M_2^2/K\le\theta$, since $4054+2-8115=-4059$.
The values at $M'/q_0$ and $-1$ are proportional to the asserted
lines with nonzero proportionality factors; this proves
\eqref{eq:ph-cong} by the order-one identity
\cite[\texttt{OneStep}, lines 388--411;
\texttt{FiltrationLiouville/Fractions}, lines 244--269]{Sernau}.
\end{proof}

\subsection{Residual heights and the cut}
Put $\epsilon_H=J/X$, $E_j=R^jJ$ and
\[
 c_\eta(T)=H(T)+\epsilon_H\|T\|-e_{t_0}(T,\eta).
\]
For a family of distribution filtrations, a representative is a point
reducing to that family with the independent noise in the distribution
model. Height index $j$ means a representative with $c_0\le E_j$;
for residual height replace $0$ by the prescribed denominator point.
Near containment of the Dirac family $T$ by $U'$ at index $j$ asks for
height index $j$ of $U'$ and eventually
$D_0\operatorname{rel}(T,U')\le E_j$, where $\operatorname{rel}$
integrates the normalized dimension of a step of the first filtration
modulo the corresponding step of the second.

\begin{lemma}\label{lem:ph-cut}
For a block subset with allowed exponents $\kappa_\beta\le r_0$ and
fractions as in Lemma~\ref{lem:ph-pencil}, the distribution family of
order $0\le\theta'\le N_d$ on that subset has residual height index 31
relative to $\eta_\kappa$. This gives height index 31 for integral
samples with exponent zero. At step zero use pole weights $\omega_i=d_i/b$
on inputs other than $U_0$, one on $Z$ and zero on $U_0,Y$, with $Y$
inactive. Denote by $Z_t$ the family of pole weight at least $t$, by
$O_g$ the order-at-zero family for the first block of $Z$, and by
$\mathcal W$ the window. If $U'$ nearly contains the step-zero Dirac
family at $j\ge31$, then, for $0\le\gamma_0$, $\gamma_0+2\le g\le N_d$,
\[
 Y'=(U'\vee Z_{N_d})\wedge\mathcal W,\qquad
 K'=(Y'\wedge Z_{\gamma_0})\vee(Y'\wedge O_g)
\]
give near containment by $K'$ at $j+6$.
\end{lemma}

\begin{proof}
Let $\eta=\eta_\kappa$, $\xi=x_\beta(0,0)$ for the depth-one block,
and $\xi'=x_\beta(r_0,w')$. By Lemma~\ref{lem:ph-digit},
\[
 H(\eta)\le2J/X^{8144},\quad \|\eta\|\le X^{4064},\qquad
 H(\xi)\le2J/X^{12209},\quad \|\xi\|\le X.
\]
Use $G=\mathcal L/5$. The local norm sum
$\log t_0\|\eta\|+\log w'\|\xi\|$ and twice each summand are at most
$2JX^{4064}\le G$ by \eqref{eq:ph-wprime} and $\log t_0\le J$.
The three quantities $2(\log t_0)H(\eta)$, $2(\log w')H(\xi)$ and
$2(\log w')\delta_{w'}(\xi',\xi)$ are respectively bounded by
\[
 4J^2/X^{8144},\qquad4J^2/X^{8155},\qquad8J^2/X^3,
\]
each at most $(\epsilon_H/2)^2$ since $X\ge32$.
In particular the excess estimate at level $G$ gives
$e_{t_0}(T,\eta)\le H_G(T)+(\epsilon_H/2)\|T\|$, hence
$c_\eta(T)\ge(\epsilon_H/2)\|T\|$, and similarly
$e_{w'}(T,\xi)\le c_0(T)$.

Write $\operatorname{gap}f=f(T)+f(T')-f(T\vee T')-f(T\wedge T')$.
Since $(t_0,w')=1$ the sum of the two divisor pairings is a local sum
of bound $G$. Its meet inequality at levels $\mathcal L,G$ bounds
the height of the meet plus $H_G$ of the join plus the pairing gap by
the sum of $H_{\mathcal L+4G}$ on the two arguments. Use
$H_{\mathcal L+4G}+H_G\le2H$ by concavity and the excess estimate
on the arguments and their join. The resulting norm errors together
with the meet norm are at most $2\epsilon_H(\|T\|+\|T'\|)$ by the
norm sum bounds for meet and join. This gives
\begin{equation}\label{eq:ph-meet}
 c_\eta(T\wedge T')+\operatorname{gap}P_{w'}(\cdot,\xi)
 +\log t_0\operatorname{gap}\langle\cdot,\eta\rangle
 \le 2(c_\eta(T)+c_\eta(T')).
\end{equation}
These are the local inequalities of \cite[\texttt{FiltrationLiouville/Main},
lines 91--184]{Sernau}; one may also put $w'=1,\xi=0$. With
$\eta=0$ the charge $c_0$ is subadditive for either join or meet.

Use the fixed corner of the distribution model, with absolute corner
entries at most $R^2$ before any relaxation. For block weights
$b_\beta\ge0$ of sum $s\ge1$, the representative of weight at least $t$
is the weight point $\zeta$ on $V$ of weights $b_\beta/s$, shifted by
\[
 -\frac{\sum b_\beta B_\beta^{\rm corner}+t}{sR}.
\]
Its unshifted norm is at most $X$ and height at most $2wJ/X^{12209}$.
The corresponding order shift is $(\theta'-A_\beta^{\rm corner})/R$.
For $0\le t,\theta'\le N_d$ the shift numerators after normalization
are bounded by $R^2+N_d<X$. A shift keeps excess, does not raise height
and increases the norm by at most its modulus, so costs at most $J$.
Ordinary line norms are at most $X$ without using a small-house assumption
on the line. By \eqref{eq:ph-line} every individual constraint therefore
costs at most $(16wn+3)J\le RJ$; for weights use $c_\eta\le c_0$.

The reduction rules used here are those of
\cite[\texttt{FiltrationLiouville/ModPrimes}, lines 294--331,
385--485]{Sernau}: a weighted tuple of the unchanged $V$ entries
reduces with noise to the weighted blocks, and the invertible triangular
line change gives the order block at the fraction for primes not dividing
$t_0$. These are simultaneous for the fixed finite data and the same
corner. The small-pair and exponent tests are $2w,R\le W$,
$1\le r_0\le U$, $\log t_0\le2J/H_0$; the norm and height inputs were
proved above. All steps of these weight and order constraints belong to
the common distributive lattice of the sheared model at the point.
It is closed under meets, and inner products with the weight family are
additive there (in particular the limiting gap is nonnegative).
Consequently \eqref{eq:ph-meet} with $w'=1$ increases the index by at
most one per binary meet since $4\le R$. There are one mean-weight
condition, $w$ individual weight conditions and at most $w$ order conditions.
Pad by repetitions to $2^{30}$ since $1+2w\le2^{30}$; thirty layers from
index one give 31. This includes the empty subset and zero exponents.

For the cut let $s=\sum_\beta\omega_{i(\beta)}\ge1$, with weights repeated
over blocks. The actual denominator point is $(sr_0)\zeta$, since
$\kappa_\beta=r_0\omega_{i(\beta)}$ is integral. The input bounds of
Lemma~\ref{lem:ph-base} and $|w'|\le q_0 e^J$ apply, the latter as an
ordinary bound for the Dirac representative; the extra defect uses only
the depth-one block. A threshold $t$ shifts $\zeta$ by $-t/(sR)$ from
its origin, so its cost in the denominator gap is $tD_0/R$. The two
origins of order for $\xi',\xi$ coincide, and the order increment is
$g/R$. Thus the net slope is at least $D_0/R$:
\[
 g\log w'-\gamma_0D_0\ge(g-\gamma_0)D_0-g\ge D_0,
 \qquad g\le N_d\le J\le D_0.
\]

A join with a small-height family adds heights and cannot increase the
relative error; a meet of two approximations adds at most their errors.
The window contains the Dirac family and has index 31; $Z_{N_d}$ has
height index one. Thus $Y'$ has index $i=j+2$ for near containment. It
lies between $Z_{N_d}\wedge\mathcal W$ and $\mathcal W$. The two meets
and their join give height index $i+2$ for $K'$, using the initial
estimate for $O_g$. Take representatives $T,Y',K'$ (using the same
notation), $T$ for the Dirac family; $c_\eta(T),c_0(Y'),c_0(K')\le E_{i+2}$.
Set $Z'=T\wedge Y'$. The weight gap inequality for a shifted weight
point gives, from \eqref{eq:ph-meet},
\[
\begin{aligned}
 c_\eta(Z')&\le2(c_\eta(T)+c_0(Y'))+
 (N_dD_0/R)\operatorname{rel}(T,Y'),\\
 c_\eta(Z'\wedge K')+\operatorname{gap}_{Z',K'}P_{w'}(\cdot,\xi)
 &\le2(c_\eta(Z')+c_0(K'))+
 (\gamma_0D_0/R)\operatorname{rel}(Z',K').
\end{aligned}
\]
Indeed $T$ lies in weight zero, $(T\vee Y')\wedge Z_{N_d}\le Y'$
by the window, and $Y'\wedge Z_{\gamma_0}\le K'$. For the order gap,
$Z'$ lies below the order-zero shift of $\xi'$, $Z'\vee K'\le Y'$ and
$Y'\wedge O_g\le K'$; hence the pairing gap in the second line is at least
\[
 (g/R)\log w'\operatorname{rel}(Z',K')-e_{w'}(Y',\xi)
 -\operatorname{dist}(Z',Z'\wedge K')\sqrt{2\log w'\delta_{w'}(\xi',\xi)}
\]
by the two gap inequalities in \cite[\texttt{FiltrationLiouville/Main},
lines 220--267; \texttt{ModPrimes}, lines 632--710]{Sernau}.
The last loss is at most $c_\eta(Z')+c_\eta(Z'\wedge K')$ by the third
square-root test. Substitution bounds $(D_0/R)\operatorname{rel}(Z',K')$
by $3c_\eta(Z')+c_0(Y')+2c_0(K')$. Since $K'\le Y'$, this yields
\[
 D_0\operatorname{rel}(T,K')\le
 (1+3N_d)D_0\operatorname{rel}(T,Y')+15E_{i+3}.
\]
Here relative values on representatives are limits of the stage values
by reduction with noise. The right side is at most
$(1+3N_d)E_i+15E_{i+3}<E_{i+4}$, since $1+3N_d<R$ and $16<R$.
The strict inequality passes to eventual stages. This proves the cut
at $j+6$, using $j\ge31$ only for the initial families, not a lower
bound proportional to the number of blocks.
\end{proof}

\subsection{The grid and the top degree}
\begin{lemma}\label{lem:ph-end}
The two heavy families and the entire product grid for each graph cost
$u_*$ indices beyond 31. The top degree below fits both heavy ceilings,
and after the graph sum, cut and final sum the error is strictly below
the detection threshold.
\end{lemma}

\begin{proof}
Use unit weights at threshold $N_d$ and normalized form weights
$d_i/d_{\max}$ at $\gamma=N_F/d_{\max}+10w$. Both sums over blocks are
at least one, since $Y$ has maximum form weight, and $\gamma\le N_d$
since $d_{\max}>2^{110}$ and $10w<2^{30}$. Retain both families, not
just their annihilation consequences. Use \eqref{eq:unequal-grid}
with the smaller side on $X_K$, the integer samples $0$ through
$B_i-1$ in each input and $p>B_g\ge B_K$. The polynomial graphs have
degree $\le5b$ and binary
log coefficient one-norm $\le2^{116}$. Thus all input and output samples
are integral of log-house at most
\[
 2^{116}+5b\log B_g\le2^{116}+5bJ/R\le J,
\]
by \eqref{eq:ph-basic}, $J\ge2^{117}$ and $10b\le R$.
The order-two families at all samples have height index 31 by
Lemma~\ref{lem:ph-cut} with zero allowed exponents. Together with the
two heavy families their join contains the order-zero family at the
graph point by the two-weight interpolation clause at order zero. Its
height is at most the sum of the heights by subadditivity of $c_0$ and
compatibility of reduction with finite joins. Now
$251u_*-F_*=83$, so $2+B_g^{33}B_K=2+2^{F_*}<R^{u_*}$.
This proves near containment at $31+u_*$ for each graph.

For the top degree put
\[
\begin{aligned}
 d_*&=20w+2=1057583522,&m_0&=34d_*=35957839748,\\
 a_*&=20b,&m_1&=(a_*+3)m_0,\qquad g'=6(a_*+2)m_0.
\end{aligned}
\]
Here $m_0<2^{36}$, so $d_*\le g'<2^{152}<N_d$ and
$10wd_{\max}<2^{141}<N_d$. An integer certificate for the tight comparison is
\[
 1000\cdot11bm_1<952N_F<1000(c-1)(N_d-10w).
\]
For the first inequality divide by $b^2$ and use
$11000(20+3/b)m_0<11000\cdot21\cdot35957839748<952\cdot2^{43}$.
For the second, $(1-2^{-24})(1-10w/2^{235})>0.952$.
Hence at any available positive integer unit $h'$ every monomial of
form degree $11bm_1h'$ has unit weight at most
$11bm_1h'/(c-1)<(N_d-10w)h'$ and normalized form weight
$11bm_1h'/d_{\max}<(\gamma-10w)h'$. The order-two loss
$(2\#\{\text{active blocks}\}+10w)h'$ is at most $d_*h'$.

Set $r'=d_*h'$, $s=m_0h'=34r'$, $a=a_*s$ and $e=a+2s$.
The degree identity for the powered link is
\[
 11bm_1h'-(4b+1)a=b(7e-s),
\]
since $a=20bs$. Thus after removing the pole-free factor of degree
$be$, the complementary degree divided by $b$ is $6e-s$.
Fewer than $r'$ substitutions of errors of degree $4b+1$ cost at most
$5r'$ further pole units, and $6e-s+5r'\le6e-r'$.
Here $6e=g'h'$ and
\[
 0\le\gamma_0=g'-d_*+10w,\qquad
 \gamma_0+2=g'-10w=g\le N_d.
\]
This is exactly the two-unit gap of Lemma~\ref{lem:ph-cut} at step zero;
there is no pole test after $Y$ is activated.

For the common-stage argument first fix the actual rational solutions
for every row of the finite list. Intersect the eventual stage conditions
over $\mathbb Q$, including avoidance of all denominator primes and all
nonzero factors needed for decoding and cancellation (in particular
$I_0,t,N_f,\Gamma,M_0,q_0+M'$), the grid and auxiliary prime bounds,
$p>\max(B_g,2(n-1)+10^5)$, and the distribution conditions. In particular
one can require a factorial $R\Delta_0$ with $12n\le\Delta_0$ and
$R^{10w}R\Delta_0\le p$; $R\ge2^{113}wn$ and $R^{-10w}\le\lambda$.
The construction gives arbitrarily large available units, not every
unit. At such a stage fix the dependence ideal before choosing $h'$
large enough for its integral-closure shift; different rows may use
different $h'$. All comparisons above are uniform in this choice.

For a sum of two negligible ideals use the meet of their witnessing
families; height and relative errors add, costing one index. Since
$34\le2^6$, the graph sum costs six balanced layers. The cut costs
six, and the final sum after enlarging the active set costs one
(enlargement alone shrinks the Dirac family). Thus $13=6+6+1$ and
\eqref{eq:ph-indices} gives
\[
 \frac{R^{j_*}J}{\log q_0}\le2^{251j_*-C}=\frac{\lambda}{R^2}
 <\frac{\lambda}{8R}.
\]
This is strict even when $M=2^A$.
\end{proof}

\section{Vanishing at the prescribed points}\label{sec:vanishing}
\subsection{The common stage and the point ideal}\label{sec:point-ideal}

Here are the data from the graph construction and the height estimates
that we use. Put
\[
\begin{gathered}
 c=2^{24},\quad c_o=2^{40},\quad l=2^{36},\quad b=2^{108},
 \quad d_{\max}=4b+1,\\
 w=36n=52879176,\quad N_d=2^{235},\quad N_F=2^{259},\quad
 \gamma=N_F/d_{\max}+10w,\\
 R=2^{251},\quad v=578w+70,\quad \lambda=2^{-v},\quad C=42276920919.
\end{gathered}
\]
For each row first fix its charts and avoidance datum, then choose
$t_0,H_0$ by the height estimates. With $e_*=2^{C-124}$ we have
\[
 J=256M/e_*,\quad J\le H_0\log t_0\le2J,\quad t=t_0^{e_*H_0},
 \quad q_0=(t^r)^b=t_0^{2^CH_0},\quad D_0=\log q_0\ge2^CJ.
\]
In particular $256M\le\log t\le512M$. The inputs are the thirty
retained $X_{a,i}$ and $U_0,X_f,X_K,S$. Their degrees are $c$, except
for $X_f,X_K$ of degrees $c-1,c_o-1$. Write $A_f=U_0-S$,
$A_\infty=S$, $T=A_f/X_f$, and $x_{a,i}=X_{a,i}/S$. In the notation
of the decoder the cleared polynomial is
\[
 \mathcal D=X_f^c A_f S^{H_p-c}S^{63H_p}B_*^{H_p}\mathcal P,
 \qquad H_p=2^{42},\quad B_*=(2^{40}16365!)\prod_{\rm marked} x_{a,i}.
\]
Use the two inverse identities of the decoder
\[
 d_1(d_1^{-1})=1,\quad d_2(d_2^{-1})=1,\qquad
 d_1=2^{40}16365!,\quad d_2=d\prod_{a=f,\infty}P_a C_a E_a R_a,
\]
where $P_a$ is the product of the chart scales and $d=\tau^2$ at the
point. These hold in the localization inverting $S,B_*,\mathcal P$:
marked reciprocals are complementary products and
$R_f^{-1}=B_*^{H_p}/\mathcal P$. Keep the stored parameter $J'$
independent in matrix inversion; the forward recomputation uses
$\delta(X)/W_f$, not an identity with the stored entry off the solution.
The graph outputs are
\[
 Z=U_0^{b/c}+\mathcal D^l+\mathcal D^l\rho_i/S^{d(\rho_i)/c},
 \qquad Y=T\mathcal D^{4l}.
\]
Here $\rho_i$ runs through $S^r-TX_K\Lambda^r$, the thirty
$X_{a,i}-A_a Z_{a,i}$, $c_\infty V_1^*-1$, and two zeros (one indexed
by $0$); omit the last summand of $Z$ for zero residuals. The displayed
outputs are the cleared polynomials, including off the decoder open set.
Their degrees are $b,d_{\max}$. Fix the actual common solution
\[
 (U_0,X_f,X_K,S,X_{a,i})=
 (1,N_f/t^{c_o-r},(K'/t^{c_o-1})^r,\Gamma/t^{c_o},B_{a,i}/t^{c_o}),
\]
where $\Gamma=t^{c_o}-N_f$, $K'=\Gamma/\Lambda$ and
$B_{a,i}=N_a Z_{a,i}$ with $N_\infty=\Gamma$. There $T=t^{-r}$,
$\mathcal D^l=M'/q_0$, $Z=(q_0+M')/q_0$,
$0<2|M'|\le q_0$ and $\gcd(M',q_0)=1$.

\begin{lemma}\label{lem:common-stage}
For a nonempty fixed list there are preliminary stages with arbitrarily
large common prime $p$, avoiding any prescribed finite set of primes,
at which each fixed point has its pointed distribution model, the
height estimates for the fixed families, interpolation and the detection
implication, with arbitrarily large available units. All denominators
and all nonzero factors required for decoding and cancellation may be
taken to be units at all these points. No annihilation conclusion for
the top forms is part of this choice.
\end{lemma}
\begin{proof}

Fix one of the rational solutions. Map its coordinates into $\mathbb Z_p$ on their denominators. This preserves every graph equation and all decoder identities on the unit locus. In the construction of Section~\ref{sec:pointed} use the small entries and noise of Lemmas~\ref{lem:ph-digit} and~\ref{lem:ph-pencil}. Section~\ref{sec:balanced} proves the joint residue hypothesis. Lemma~\ref{lem:point-detect} gives the eventual corner and arbitrarily large available units, for the specified solution in particular. The two degree tests and the graph interpolation apply at those units. The finite arithmetic families used in Lemmas~\ref{lem:ph-cut} and~\ref{lem:ph-end} use this fixed corner; their eventual estimates may therefore be imposed on the same stages. This step does not presuppose vanishing of any ideal. The field, not the configuration, determines
the filter. In particular the spectral hypotheses just used are verified
by Lemma~\ref{lem:noisy-specialization}. Intersect these finitely many events with a prime lower
bound and the finite exclusions. In addition to all coordinate
denominators exclude primes dividing $t,N_f,\Gamma,M_0,q_0+M'$ on
any row, where $M_0$ is the unpadded numerator of $\mathcal D$; exclude
also the numerators and denominators of the nonzero decoder denominators,
marked factors and multipliers. Dominance gives $q_0+M'\ne0$.
In particular $X_f,A_f,S$ are units. Include $p>2m+10^5$, the fixed
large-prime requirements of the auxiliary, grid, membership and
projection lemmas and the stage size conditions. Properness gives a
stage in the intersection for each lower bound. This uses no assertion
that separate unbounded sets of primes intersect.
\end{proof}

Fix such a stage and one row. Give digit $j$ in row $i$ of the polynomial
jet ring $\mathcal A$ over $k_p$ degree $d_i p^j/q$ and unit weight
$p^j/q$. A bar on a Witt expression means the $q$th power of its base
digit. Write
\[
 \delta=\overline{\mathcal D}^{\,l},\quad \upsilon=\bar U_0^{b/c},
 \quad \zeta=\bar Z,\quad B=\overline{T\mathcal D^{4l}},
 \qquad \eta=\zeta^6\delta^3\upsilon.
\]
At step zero use the $35n=51410310$ blocks of inputs and $Z$, and
at step one all $w$ blocks. Order on a graph is the minimum, at its
integral-at-$p$ points, of the least unit weight after Witt translation
in the active rows, leaving inactive increments free with weight zero
as in \eqref{eq:active-formal}. Zero has
infinite order. Pointwise orders add on products by multiplication of
initial parts, and the minimum is superadditive. Let $V_0$ be generated
by degree-$b$ forms of order at least one on some graph at step zero.
Set $I=V_0+(B)$ and let $V_1$ be generated by degree-$b$ forms $f$
with $\delta^3\upsilon f\in\overline I$, the integral closure of $I$.

For a polynomial graph output, its centered change in digit $j$ has
least increment weight at least $p^j/q$: expand the difference as a
Witt polynomial in increments with no constant term, then use digit
homogeneity for addition and separate homogeneity for multiplication.
Thus a digit of the Witt error for $Z$, raised to $p^{m-j}$, has order
at least one on that graph and degree $b$. In particular
$\zeta-\upsilon-\delta\in V_0$. At step one $\bar Y-B$ has order at
least one on graph zero. Lemmas~\ref{lem:dep-graph-errors},
\ref{lem:dep-form} and~\ref{lem:dep-membership} give
\begin{equation}\label{eq:cv-membership}
 \delta^5\in(B),\qquad f_G=\delta(\mu_f)_0^qG\in V_1
\end{equation}
for each coefficient in Lemma~\ref{lem:cv-aux}, evaluated on the decoded
rows as a rational expression and then cleared. Indeed the lemma uses
exactly the two chart bounds there and weight $\le800Dq$;
$n\,800D+2^{66}<l2^{34}$, and $\mathcal D^l/T$ is polynomial by the
padding. No bound $|T|\le1$ on the valuative test space is required.

Choose the available unit $h'$ only now, large enough that
\begin{equation}\label{eq:cv-Rees}
 (\overline I)^{i+h'}\subset I^i\quad(i\ge0).
\end{equation}
Indeed $\mathcal A$ is Noetherian. For each of finitely many generators
$x$ of $\overline I$, $xt$ is integral over $\mathcal A[It]$ by the
defining equation for integral dependence over an ideal (here $t$ is
an indeterminate). Adjoining them gives a finite graded module, generated
by finitely many homogeneous products by reduction of powers. If $h'$
dominates their degrees, its component of degree $i+h'$ has coefficients
in $I^i$, as asserted. The unit need not be common to different rows.

Set
\[
\begin{aligned}
 d_*&=20w+2=1057583522,& m_0&=34d_*=35957839748,\\
 a_*&=20b,& m_1&=(a_*+3)m_0,& g'&=6(a_*+2)m_0,\\
 r'&=d_*h',& s&=m_0h',& a&=a_*s,\\
 e&=a+2s,& G_*&=6e,& L'&=11b(e+s).
\end{aligned}
\]
For a linear condition on degree $L'$ the core is the homogeneous
ideal whose degree-$d$ part consists of forms all of whose multiples by
forms of degree $L'-d$ satisfy the condition. Negative degree spaces are
zero. This is an ideal by associativity. Denote by $\mathfrak g_{i,j}$
the core for order at least $r'$ on graph $i$ at step $j$.

\begin{lemma}\label{lem:cv-ann}
At either step every $\mathfrak g_{i,j}$ is negligible at index
$31+46664325$. At step zero put $\mathfrak n_0=(\eta V_0)^s$ and
\[
 \mathfrak l=(\mathfrak n_0+\operatorname{core}(\mathrm{pole}_0\le G_*-r'))
       \cap(\mathfrak n_0+(\zeta^{G_*})).
\]
Then $\mathfrak l$ is negligible at index $31+46664325+12$.
\end{lemma}
\begin{proof}
Recall that the certificate at index $j$ is a distribution family
annihilating the degree-$L'$ component, of height at most $R^jJ$, with
relative value of the prescribed order-zero distribution modulo the
family at most $R^jJ/D_0$. We use the two heavy annihilation tests,
the translated product-grid interpolation lemma and the height rules
of the preceding sections. The numerical checks, after dividing out
$h'$, are
\[
 d_*\le g'\le N_d,\quad 10wd_{\max}<N_d,\quad
 1000\cdot11bm_1<952N_F<1000(c-1)(N_d-10w).
\]
For example the first ratio $11bm_1/N_F$ is between $899/1000$
and $900/1000$ by substitution of $m_0$ and $b$. Each monomial of
degree $L'$ has unit weight at most $L'/(c-1)$ and weight for the
row weights $d_i/d_{\max}$ exactly $L'/d_{\max}$. These are at most
$(N_d-10w)h'$ and $(\gamma-10w)h'$, respectively. Thus both heavy
families annihilate even the whole top space. The sample distributions
of order two annihilate the core component since for $w'$ active blocks
$(2w'+10w)h'\le r'$, including when $w'=w$.

Use the full product in \eqref{eq:unequal-grid} with $p>B_g$, including
the shorter side on $X_K$. Each graph sample has denominator one
and log-house at most $2^{116}+5bJ/R\le J$. The two heavy weights have
sums at least one and thresholds at most $N_d$. The height estimates
therefore start all these families at index $31$. Joining preserves
annihilation, and the total count is less than $R^{u_*}$ since
\[
 251u_*-\log_2(B_g^{33}B_K)=83,\qquad u_*=46664325.
\]
The join contains the order-zero distribution at the solution by
Lemma~\ref{lem:point-two} at parameter zero and the graph test following it.
Indeed the dual polynomials obey both caps, and full translated order
$h'$ gives order $qh'$ on pullback while each monomial has cost strictly
below $qh'$ with the indicated $N_i$. This is one interpolation on the
product, not iteration of the order loss. The height join and the
inclusion give the asserted certificate.

As $s=34r'$, in a product of $s$ generators of $V_0$ at least $r'$
belong to one graph. Further multiplication cannot lower the order.
Hence $\mathfrak n_0\subset\sum_i\mathfrak g_{i,0}$. Meeting the
annihilators in six binary layers, repeating leaves up to $64$, costs
six indices and certifies the smaller ideal as well.

For clarity, the step-zero Liouville rule used here takes a certified
ideal and two tests: a heavy threshold $\alpha$ annihilating the low-pole
component, and order $\xi$ at zero on the depth-one $Z$ block annihilating
the high-power component. For $0\le\alpha$, $\alpha+2\le\xi\le N_d$
and the ordinary and exceptional pencil estimates, the window cut
certifies the intersection of the two enlarged ideals at cost six.
Here the pole weights are $d_i/b$ except zero on $U_0,Y$. The input
exponents $2^CH_0d_i/b$ (zero on $U_0$) are integral, at most $2^CH_0$,
and the input numerators at the corresponding denominators are no larger
in modulus than those denominators. The exceptional pencil uses the
coprime $M',q_0$ with $0<2|M'|\le q_0$, so
$|\log|q_0+M'|-D_0|\le1$. These are exactly the pencil hypotheses of
the height estimates. Take
\[
 \alpha=g'-d_*+10w,\qquad \xi=g'-10w.
\]
The pole cap is $(\alpha-10w)h'$; and $\zeta^{G_*}$ has order
$(\xi+10w)h'$ on the indicated block since $\zeta=Z_0^q$.
Both statements persist for the required top components, the former by
the core definition. The slope gap is exactly two. The rule proves the
second assertion.
\end{proof}

\begin{lemma}\label{lem:cv-point}
The evaluation at the prescribed solution kills $V_1$.
\end{lemma}
\begin{proof}
Put $\mathfrak n_1=(\eta V_1)^{e+s}$. By \eqref{eq:cv-Rees} and
$e=a+2s\ge a+s+h'$ we have $(\delta^3\upsilon V_1)^e\subset I^{a+s}$.
In an element of $\mathfrak n_1$ factor out $\eta^s\zeta^{6e}$.
The remaining factor belongs both to $(\upsilon^e)$ and to $I^{a+s}$;
write it $B^a w_0+x$ with $x\in V_0^s$, by expansion of the ideal
power. Thus $B^a w_0\in(\upsilon^e)+V_0^s$, and so too is
$\delta^{5a}w_0$ by \eqref{eq:cv-membership}. Expand
$\zeta^{6e}=(\upsilon+\delta+(\zeta-\upsilon-\delta))^{6e}$.
Since $6e\ge e+5a+s$, each term supplies $e$ factors of $\upsilon$,
$5a$ of $\delta$, or $s$ from $V_0$. Consequently modulo $\mathfrak n_0$
the original element is $B^a w'$ with
\[
 w'=\eta^s\zeta^{6e}w_0\in (\zeta^{6e})\cap((\upsilon^e)+\mathfrak n_0).
\]
For a top form take the homogeneous component of $w'$ of degree
$L'-(4b+1)a$; both memberships are homogeneous.

Expand $B^a=(\bar Y+(B-\bar Y))^a$. Terms with at least $r'$ errors
lie in $\mathfrak g_{0,1}$ by the order bound. Denote the other sum by
$y$. It has step-zero pole at most $5r'$: $\bar Y$ costs zero and the
polynomial $B$ costs at most $(4b+1)/b\le5$, even with its dependence
on $U_0$. First, $yw'\in(\zeta^{G_*})$. Second, modulo $\mathfrak n_0$
we can use $y\upsilon^e$ times a form of degree $L'-(4b+1)a-be$.
Indeed $a=20bs$ gives
\[
 L'-(4b+1)a=b(7e-s).
\]
Every complementary monomial therefore costs at most $6e-s$ in pole,
and $\upsilon$ costs zero. The sum $6e-s+5r'\le6e-r'$ proves the
other membership in the cut, with the full top-degree core test.
This puts $(\mathfrak n_1)_{L'}$ in $(\mathfrak l+\mathfrak g_{0,1})_{L'}$.

Pass the step-zero certificate to step one by monotonicity for the
order-zero distribution and apply one more binary sum. There is no
pole estimate with $Y$ active. Lemma~\ref{lem:cv-ann} gives index
$j_*=31+46664325+6+6+1=46664369$. Since $j_*+2\le10w$ and
$C=251(j_*+2)+v$,
\[
 R^{j_*}J/D_0\le\lambda/R^2<\lambda/(8R).
\]
The detection lower bound \eqref{eq:point-detect} for a nonzero evaluation of an annihilated
top form is therefore impossible. As $\deg\eta=10b$, the top forms
generate $\mathfrak n_1$. The kernel of evaluation in the field is
prime and $\eta$ is outside it: $U_0=1$, $Z$ is a unit and the numerator
of $\mathcal D$ is $N_f^{c+1}\Gamma^{H_p-c}M_0$, a unit. Hence $V_1$
is killed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:common-six}]
Use $1$ for the empty list. Otherwise suppose the rational evaluation
matrix on all monomials of degree at most $\Delta$ has full column rank.
Fix a nonzero full-column minor. In Lemma~\ref{lem:common-stage} exclude
also the prime divisors of its numerator and denominator. Choose the
same nonzero formal $F_p$ of Lemma~\ref{lem:cv-aux} for every row.

For each solution the field evaluation extends to the localization at
its kernel by evaluating numerator and denominator separately. The
base digit of a $p$-integral rational number under the Witt evaluation
is its ordinary reduction. Thus for every retained coordinate we obtain
\[
 (X_{a,i}/S)_0=(B_{a,i}/\Gamma)\bmod p,
\]
by cancellation of the equal powers of $t$, including when $B_{a,i}=0$.
Undo infinity scaling and sum its tree links. This gives the three
original sums, $d=W_\infty(E_\infty/C_\infty)^2$ and the two ratios
$c_\infty V_i^*$, $i=2,3$; the first ratio is one by the last residual.
On the finite side $x_W x_E^2/(d x_C^2)=N_f/\Gamma$ at the point, so
division restores the original finite entries. The stored and forward
matrix parameters now agree. Both inverse identities hold by the unit
exclusions, and $T=(U_0-S)/X_f$ has unit denominator and changes none
of these slots. This gives one Witt tuple above the prescribed reduction
of $u$ for all the coefficient tests on that row.

By Lemma~\ref{lem:cv-point} and \eqref{eq:cv-membership}, cancellation
of the unit $\delta(\mu_f)_0^q$ gives translated order at least $q$ for
$F_p$ there. The higher digits need not be shared. Apply
Theorem~\ref{th:project} with $(r,s,A)=(6,n,800D)$ and $P=q$.
The resulting nonzero polynomial of degree at most $\Delta$, with
$6m+2=8813192$, contradicts preservation of the minor over $k_p$.
Thus a nonzero rational kernel vector gives the desired equation.
\end{proof}

\section{A chart of small mean height}\label{sec:mean-chart}

We choose a single chart for two disjoint sets of labels.  We first
compare the mean height of a fourth image with the mean of the two
local ranges summed over all places.  We then separate the two sets
at $3$ before choosing the chart.  In this order we can give the sets
different weights in the height estimate without losing the separation.

\subsection{Heights of fourth images}\label{subsec:fourth-images}

We use the conventions of Section~\ref{sec:normalization}.  For distinct
finite labels $a,b,c,d$ in an imaginary quadratic field $K\subset\mathbb C$
write
\begin{equation}\label{eq:fourth-image}
 x(a,b,c,d)\coloneqq T_{a,b,c}(d)
 =\frac{(d-a)(b-c)}{(d-c)(b-a)}.
\end{equation}
Thus the first three labels go to $0,1,\infty$, in order, by
\eqref{eq:triple-chart}.  On a sextuple the five finite images are
$0,1,z_1,z_2,z_3$, with the last three in the order of the remaining
labels.  At each rational place $v$ we read $f$ and $\bar f$ at one
extension of the absolute value, with $|p|_p=p^{-1}$ and ordinary complex
modulus at infinity.  We count both readings even when they coincide.
In \eqref{eq:two-ranges}, $M$ is the sum over $v$ of the two separate,
unhalved ranges of the negative logarithms of the ten finite difference
magnitudes, including the edge $01$.  All logarithms here are natural.
By \eqref{eq:quadratic-height} and prime factorization of
$x\bar x\in\mathbb Q^\times$, for $x\ne0$ we have
\begin{equation}\label{eq:chart-absolute-logs}
 4h_K(x)=2\sum_v\big(\log^+|x|_v+\log^+|\bar x|_v\big)
 =\sum_v\big(\lvert\log|x|_v\rvert+\lvert\log|\bar x|_v\rvert\big),
\end{equation}
where $\log^+ t=\max(0,\log t)$ and $h_K(0)=0$.  Only finitely many
terms are nonzero, as in Section~\ref{subsec:two-ranges}.  In each
range the log for $01$ is zero, so comparison with the edge $0z_i$
gives $4h_K(z_i)\le M$ for each $i$.  These definitions and comparisons
apply to arbitrary distinct field elements, independently of any
geometric conditions.

\begin{lemma}\label{lem:sample-height}
Let $D$ consist of $n\coloneqq 10^{10}$ distinct finite elements of an
imaginary quadratic field $K$.  Write $\mathbb E_k$ for the uniform
average over the $(n)_k=n(n-1)\cdots(n-k+1)$ ordered tuples of distinct
elements of $D$.  With $x$ as in \eqref{eq:fourth-image},
\begin{equation}\label{eq:sample-height}
 4\mathbb E_4 h_K(x)\le 0.3734\,\mathbb E_6 M+1000.
\end{equation}
\end{lemma}

\begin{proof}
Fix one reading at one place.  For distinct labels $i,j$ put
$d_{ij}\coloneqq-\log|i-j|$ in this reading.  On an ordered quartet
$(a,b,c,d)$ and on a sextuple with third label $c$, respectively, set
\begin{align*}
 L&\coloneqq |d_{da}+d_{bc}-d_{dc}-d_{ba}|,\\
 R&\coloneqq\operatorname{rng}_{i,j\ne c,\ i\ne j}
           (d_{ij}-d_{ic}-d_{jc}),
\end{align*}
where the pairs in the second line come from the other five labels and
$\operatorname{rng}$ denotes maximum minus minimum.  These are the
absolute log of the fourth image and the local range, by
\eqref{eq:fourth-image} and subtraction in \eqref{eq:triple-chart}.
The summand omitted before taking the range is $d_{bc}+d_{ac}-d_{ba}$.
Adding $s_i+s_j$ to $d_{ij}$ leaves $L$ unchanged and shifts the entire
list in $R$ by $-2s_c$.  We call such additions leaf terms.

At a finite place the distances are ultrametric.  For either reading
at infinity, replace the distances on $D$ by
\[
 \delta(i,j)\coloneqq\min_{i=i_0,\ldots,i_m=j}
               \max_{1\le k\le m}|i_k-i_{k-1}|\qquad (i\ne j),
 \qquad \delta(i,i)\coloneqq0.
\]
The paths lie in $D$.  We may erase loops, so a minimizing path has at
most $n-1$ edges.  By the triangle inequality and the one-edge path,
$|i-j|/(n-1)\le\delta(i,j)\le |i-j|$.  Concatenation proves the
ultrametric inequality.  Using $-\log\delta$ in place of $d$ changes
$L$ by at most $4\log n$ and $R$ by at most $6\log n$, since each entry
of the latter list changes by at most $3\log n$.

We now prove $\mathbb E_4 L\le 0.3734\,\mathbb E_6 R$ for an
ultrametric on $D$.  Let $m_0,m_1$ be the minimum and maximum off the
diagonal of its negative log array $d$.  For $m_0<t\le m_1$ partition
the labels into classes by $d_{ij}\ge t$, with each label equivalent
to itself.  The integral over $t$ of the indicator of membership in
the same class is $d_{ij}-m_0$.  The classes are nested or disjoint
and form a rooted tree under inclusion, adjoining $D$ and all singletons.
Thus, up to leaf terms, $d$ is a sum of arrays
\[
 \lambda_B\,\mathbf 1_B(i)\mathbf 1_B(j),\qquad \lambda_B\ge0,
\]
one for each edge to a class $B$, with length the measure of the levels
at which $B$ occurs.  The constant $m_0$ is a leaf term.  We may use
either side of an edge since replacing $B$ by its complement adds
$1-\mathbf 1_B(i)-\mathbf 1_B(j)$ to the indicator product.

Discard singleton splits and regard the tree as unrooted, keeping the
leaves with zero pendant lengths.  Suppress a root of degree two by
adding lengths, and resolve vertices of degree greater than three into
trivalent vertices joined by edges of length zero.  On restricting to
six leaves, take their minimal spanning subtree and again add lengths
along chains of degree-two vertices.  Indeed, the edges of such a chain
give the same split on the six leaves, and an edge with zero or one
selected leaf on one side contributes only leaf terms.  These operations
therefore preserve both statistics.

Fix the six leaves.  Write $u$ and $v$ for the sums of internal lengths
on splits of types $2:4$ and $3:3$, respectively.  On a uniform ordered
quartet among these leaves the mean of $L$ is at most
\begin{equation}\label{eq:quartet-charge}
 \frac4{15}u+\frac25v.
\end{equation}
In fact $L$ compares the sums on two of the three perfect matchings.
An edge contributes to their difference only on a $2:2$ split of the
quartet.  There are $\binom22\binom42=6$ or $\binom32^2=9$ such
four-subsets out of $15$.  Exactly one matching joins the two pairs
within their respective sides.  By uniform ordering it is compared
with probability $2/3$, in which case the absolute contribution is the
edge length.  Summing by the triangle inequality gives
\eqref{eq:quartet-charge}.

For $R$, choose the side of every edge away from the pole $c$.  Up to
a common shift, each pair score is the length of the common initial
path to the two leaves from the internal vertex adjacent to $c$.
The minimum is zero by choosing leaves in different initial branches.
The maximum is the greatest distance from that vertex to an internal
vertex.  Indeed, choose a farthest internal vertex, breaking ties by
the largest number of edges, and take a leaf in each of its two outward
branches.

A trivalent tree with six leaves has four internal vertices by the
degree sum formula.  They form either a path or a star.  On a path
with successive lengths $\alpha,\beta,\gamma$, four poles give range
$\alpha+\beta+\gamma$ and the other two give at least $\beta+\gamma$
and $\alpha+\beta$.  Here $u=\alpha+\gamma$ and $v=\beta$.  On a star
there are two poles per arm, and the range for each is at least the
arm length plus the mean of the other two lengths.  In this case $v=0$.
Consequently the mean over the six possible poles is at least
\begin{equation}\label{eq:sextuple-charge}
 \begin{cases}
  5u/6+v &\text{on a path},\\
  2u/3   &\text{on a star}.
 \end{cases}
\end{equation}

To account for the smaller coefficient on stars, fix an internal edge
of the full trivalent tree with side sizes $r,t\ge2$, $r+t=n$.  Put
\[
 U\coloneqq\binom r2\binom t4+\binom t2\binom r4,
 \qquad V\coloneqq\binom r3\binom t3,
\]
taking binomial coefficients to be zero for insufficient size.  These
count six-subsets on which this edge contributes to $u$ and $v$,
respectively.  Let $Z$ count those among the $U$ giving a star.  We show
\begin{equation}\label{eq:star-frequency}
 Z\le 0.429U,\qquad V\le 0.668U.
\end{equation}

For the first term of $U$ root the $t$ side at its endpoint of the
edge.  At the first branching of the four chosen leaves on that side,
they must separate two and two for a star.  A one-three separation
would give a $3:3$ edge in the induced tree.  In a rooted binary tree
on $t$ leaves the number of four-subsets separating two and two at
their first branching is at most $t^4/56$.  For a single leaf this
holds trivially.  At a root with subtree sizes $i,j$, the count is the
sum of the subtree counts plus $\binom i2\binom j2$.  Induction applies
since
\[
 (i+j)^4-i^4-j^4-14i^2j^2=4ij(i-j)^2\ge0.
\]

If $r,t\ge10^4$, the proportion of these balanced four-subsets on
either side is at most $(3/7)/(1-6/10^4)<0.429$.  Here we used
$\prod_k(1-x_k)\ge1-\sum_k x_k$ for $0\le x_k\le1$ in the falling
product for $\binom t4$ or $\binom r4$.  Similarly,
\[
 U\ge(1-7/10^4)\frac{r^2t^2(r^2+t^2)}{48},\qquad
 V\le\frac{r^3t^3}{36},
\]
so $V/U\le (2/3)/(1-7/10^4)<0.668$.  If $2\le r<10^4$, then
$t>9\cdot10^9$.  Relative to $U_1\coloneqq\binom r2\binom t4$,
\[
 \frac{U-U_1}{U_1}=\frac{(r-2)(r-3)}{(t-2)(t-3)}<10^{-10},
 \qquad \frac{V}{U_1}=\frac{4(r-2)}{3(t-3)}<10^{-5}.
\]
The balanced proportion on the $t$ side is at most
$(3/7)/(1-6/t)<0.4286$, so even counting the whole reverse term
gives $Z\le0.429U$.  Interchanging the sides covers the remaining case.

Sum over six-subsets, averaging over their ordered quartets in
\eqref{eq:quartet-charge} and their poles in \eqref{eq:sextuple-charge}.
Per unit length of the fixed original edge, the upper and lower bounds
contribute $(4/15)U+(2/5)V$ and $(5U-Z)/6+V$, respectively.  This
accounts also for lengths added along suppressed chains.  Since $U>0$,
the ratio is at most
\[
 \frac{4/15+(2/5)\cdot0.668}{(5-0.429)/6+0.668}
 =\frac{16016}{42895}<0.3734.
\]
Indeed, after bounding $Z/U$ by $0.429$ in \eqref{eq:star-frequency},
the quotient increases with $V/U$ because
$(2/5)(5-0.429)/6>4/15$.  Sum with the nonnegative lengths and divide
by $\binom n6$.  A uniform six-subset with a uniform ordering has a
uniform pole, and a uniform ordered quartet within a uniform six-subset
has the law of $\mathbb E_4$ by symmetry.  This proves the local
inequality for ultrametrics.

Sum over the two readings at every rational place.  Returning to the
original distances at infinity adds at most
$2(4+6\cdot0.3734)\log n<288$ on the right.  Equation
\eqref{eq:chart-absolute-logs} now gives \eqref{eq:sample-height}.
\end{proof}

\subsection{Simultaneous separation at three}\label{subsec:joint-cells}

For disjoint finite sets $A,W\subset K$ put
\begin{equation}\label{eq:pool-ratio}
 Q(u,b;z,y)\coloneqq\frac{(u-b)(z-y)}{(z-b)(y-u)}
 \qquad (u,b\in A,\ z,y\in W).
\end{equation}
By subtraction in a fractional linear map, the factors at the four
labels cancel in this quotient.  Thus it is invariant when the images
are finite. At a pole we cancel the two factors involving the infinite
image in absolute value, so that the orientation sign is immaterial.
This holds also after conjugation.

\begin{lemma}\label{lem:joint-cells}
Let $D\subset K$ consist of $N\ge10$ distinct finite labels in an
imaginary quadratic field, with rational Euclidean distances.  Fix an
extension of $|3|_3=1/3$.  There are disjoint $W,A\subset D$ with
\[
 |W|\ge0.49N,\qquad |A|\ge N/1800
\]
such that for every nonempty $A'\subseteq A$ and every integer $s\ge1$
there exists $C\subseteq A'$ with $|C|\ge |A'|/3^s$ satisfying
\begin{equation}\label{eq:joint-cells}
 \max\{|Q(u,b;z,y)|_3,|\overline{Q(u,b;z,y)}|_3\}\le3^{-s}
 \quad(u,b\in C,\ u\ne b,\ z,y\in W).
\end{equation}
\end{lemma}

\begin{proof}
Write $\nu_1(x)=-\log_3|x|_3$, $\nu_2(x)=\nu_1(\bar x)$, with
order $+\infty$ at zero.  For every nonzero difference $f$ of labels,
$f\bar f$ is the square of a nonzero rational.  Thus
$\nu_1(f)+\nu_2(f)\in2\mathbb Z$.  If the orders differ, their minimum
is the order of the nonzero rational trace $f+\bar f$, and otherwise
each is half the sum.  Both orders are therefore integers.

In either reading partition the labels at depth $k\in\mathbb Z$ by
order of difference at least $k$.  Each class has at most three
occupied children at depth $k+1$.  To prove this, subtract one label
in the class and divide by $3^k$.  The resulting elements are integral
in the chosen reading, and their distinct residues correspond exactly
to the children by integrality of difference orders.  The residue field
has dimension at most two over $\mathbb F_3$.  Indeed, lifts of
independent residues are independent over $\mathbb Q$, as one sees by
scaling a putative rational relation to minimum coefficient order zero
and reducing.  For residue field $\mathbb F_3$ the assertion follows.

In the remaining case choose a unit $v$ whose residue $\xi$ is outside
$\mathbb F_3$.  Its conjugate is a unit as well.  If $|\bar v|<1$ in
this reading, $v$ has the residue of its rational trace.  If
$|\bar v|>1$, it has the residue of the rational number
$v\bar v/(v+\bar v)=v/(1+v/\bar v)$.  Both are impossible.
The monic polynomial with roots $v,\bar v$ reduces to the irreducible
quadratic of $\xi$, whose other root is $\xi^3$ by cubing the equation
over $\mathbb F_3$.  In the rational basis $1,v$ the order of a nonzero
linear combination is the lesser coefficient order, by independence of
$1,\xi$ after scaling.  Thus every integral element has integral
coefficients and conjugation on residues is cubing.  Each nonzero
residue difference $\eta$ of the rescaled labels satisfies $\eta^4=1$,
since its lift has norm a rational square unit.  Of the eight nonzero
residues at most four satisfy this equation.  Choose one that does not.
Neither it nor its negative is a possible difference, so at most one
occupied residue lies in each of the three cosets of its
$\mathbb F_3$-span.  This proves the branching bound in both readings.

In each reading form the rooted tree of these partitions, keeping
levels from one class down to singletons and omitting repetitions of
classes.  Its unrooted degree is at most four.  A side of an edge is
the set of leaves in either component after cutting the edge.  In each
tree we can choose at most six pairwise disjoint sides of sizes at most
$0.255N$ covering at least $0.51N$ leaves.  Indeed, the edges with
both sides larger than $0.255N$ form a connected subtree if nonempty,
since each intervening edge separates two such large outer sides.
At each of two distinct terminal vertices of this subtree take all
branches off the subtree.  There are at most three at each vertex.
Each has size at most $0.255N$, since its complement contains the far
side of the incident subtree edge.  The two groups are disjoint and
each covers more than $0.255N$.  If the subtree is empty, orient each
edge towards its larger side.  At a sink, which cannot be a leaf for
$N\ge10$, the at most four incident branches cover all leaves and
each has size at most $0.255N$.

The two unions of selected sides intersect in at least $0.02N$ leaves.
Some pair of sides, one in each reading, therefore has intersection
$A$ of size at least $0.02N/36=N/1800$.  Take $W$ to be the complement
of their union, so $|W|\ge0.49N$.  In each reading one of $A,W$ is in
the child class of the cut edge and the other is outside it.  If the
child class occurs at depth $k$, its internal distances are at most
$3^{-k}$ and each cross distance is at least $3^{1-k}$.  The distance
between the two outside labels is at most the larger of the two cross
distances in the denominator of \eqref{eq:pool-ratio}, by the
ultrametric inequality through the two inside labels.  This proves
\eqref{eq:joint-cells} at $s=1$ on all of $A$, whichever side is inside.

To refine, assume $|A|,|W|\ge2$, since otherwise we may take $C=A'$.
Fix $w_0\in W$ and invert by $F(x)\coloneqq1/(x-w_0)$.  The finite
images still have rational Euclidean distances, since each distance is
divided by the product of the two distances to $w_0$.  Use $y=w_0$ in
the depth-one inequality.  In either reading and for $z\in W\setminus
\{w_0\}$ it gives
\[
 |F(u)-F(b)|\le\tfrac13|F(z)-F(b)|\qquad(u,b\in A).
\]
Hence for fixed $z$ the right-hand distance is independent of $b$, by
ultrametricity, and dominates three times the diameter of $F(A)$.

Let the two diameters be $3^{-k_1},3^{-k_2}$ with $k_i\in\mathbb Z$.
If $k_1,k_2$ have the same parity decrease the first by one, obtaining
starting depths $l_1,l_2$ of opposite parity with $k_i-1\le l_i\le k_i$.
Otherwise use $l_i=k_i$.  All of $F(A')$ starts in one joint class.
Refine both depths together for $s$ steps.  At step $j$, starting at
$j=0$, two occupied child pairs of the same joint class cannot differ
in both indices.  Witnessing labels would have difference orders
$l_1+j,l_2+j$ by integrality, with odd sum.  Thus all occupied pairs
lie in one row or one column.  Indeed, if two pairs differ in their
first index, their common second index is forced on every other pair.
There are at most three joint children by the branching bound for the
finite inverted labels.

Choose a largest final class and let $C$ be its preimage in $A'$.
It has size at least $|A'|/3^s$.  In reading $i$ its image has diameter
at most $3^{-l_i-s}\le3^{1-s}3^{-k_i}$, hence at most $3^{-s}$ times
every finite cross distance.  For finite outside images their mutual
distance is at most the larger of their two cross distances through a
common member of $F(A)$.  This gives \eqref{eq:joint-cells} by division.
If one outside image is infinite, cancellation leaves just the inside
difference divided in magnitude by the other cross distance.  For
$z=y$ the original numerator is zero.  Invariance of
\eqref{eq:pool-ratio} now proves the assertion in the original coordinates.
\end{proof}

\subsection{Choosing the chart}\label{subsec:choosing-chart}

The comparison $6w+2a$ in the determinant estimate weights the two
means in the ratio $3:1$, before accounting for the rounding and
interpolation losses. We use this ratio in the sampling law, and penalize
fourth images of height at least $H$ so that few labels need be removed
from either set.

\begin{lemma}\label{lem:mean-chart}
Let $h\ge2^{41}$ be an integer, $H=2^h$ and $N=44H^2$.  Let $S$ be a
strict planar rational-distance set of size $N$.  Suppose
\begin{equation}\label{eq:rare-high}
 \rho_H(S)=\frac{\#\{\sigma\in S^{\underline 6}: M(\sigma)\ge4H\}}
                    {(N)_6}\le10^{-100}.
\end{equation}
Fix an extension at $3$ in the field of Lemma~\ref{lem:common-field}.
In one chart \eqref{eq:triple-chart} based on three distinct labels of
$S$ there are disjoint sets $W_0,A_0$ of finite images, excluding the
three chart labels, with
\begin{equation}\label{eq:mean-chart-sizes}
 |W_0|\ge0.48999N,\qquad |A_0|\ge0.99999N/1800.
\end{equation}
All their heights are less than $H$.  Their means satisfy
\begin{equation}\label{eq:mean-chart-heights}
 \begin{gathered}
 wH\coloneqq\frac1{|W_0|}\sum_{z\in W_0}h_K(z),\qquad
 aH\coloneqq\frac1{|A_0|}\sum_{u\in A_0}h_K(u),\\
 0\le w,a\le1,\qquad 6w+2a<2.99.
 \end{gathered}
\end{equation}
For every nonempty $A'\subseteq A_0$ and integer $s\ge1$ some
$C\subseteq A'$ of size at least $|A'|/3^s$ satisfies
\eqref{eq:joint-cells} for every distinct $u,b\in C$ and all $z,y\in W_0$.
\end{lemma}

\begin{proof}
Use the similarity coordinates of Lemma~\ref{lem:common-field}.
They lie in one imaginary quadratic field and the similarity has
rational scale, so Lemma~\ref{lem:joint-cells} applies to the whole
set.  For the resulting $W,A$ put
\[
 \mu\coloneqq\tfrac34\operatorname{Unif}(W)+\tfrac14\operatorname{Unif}(A).
\]
Since the two sets are disjoint, each atom has mass at most
$\max\{3/(4\cdot0.49N),1800/(4N)\}=450/N$.

Take $n=10^{10}$ independent draws $X_1,\ldots,X_n$ with law $\mu$.
Call a sample bad if two draws agree or if some ordered sextuple of
distinct indices has distinct labels and $M\ge4H$.  A given pair agrees
with probability $\sum_x\mu(x)^2\le450/N$.  For fixed ordered distinct
indices, each prescribed high sextuple has probability at most
$(450/N)^6$, and by \eqref{eq:rare-high} there are at most
$10^{-100}(N)_6$ such sextuples in $S$.  Counting index choices gives
\begin{equation}\label{eq:chart-bad-event}
 \Pr(\text{bad})\le n^2\frac{450}{N}+n^6 450^6\,10^{-100}<10^{-12},
\end{equation}
where even $N\ge10^{50}$ suffices.

Define $g$ on four labels to be $1$ if any two agree, and otherwise
$\min\{1,h_K(x)/H\}$ for their fourth image \eqref{eq:fourth-image}.
On a good sample every ordered quartet of distinct indices extends in
order to a sextuple with $M<4H$.  Thus $4h_K(x)\le M<4H$, and the
truncation never acts.  Apply Lemma~\ref{lem:sample-height} to the
realized set of $n$ distinct labels.  Its mean of $g$ over the $(n)_4$
ordered distinct index tuples is at most $0.3734+250/H$.  On a bad
sample this mean is at most one.  By exchangeability its unconditional
expectation equals $\mathbb E g(X_1,X_2,X_3,X_4)$.  Writing $g$ for
this random variable, we obtain
\[
 \mathbb E g\le0.3734+250/H+\Pr(\text{bad})<0.37341,
 \qquad \Pr(g=1)\le\Pr(\text{bad})<10^{-12}.
\]
In particular the expectation of $g+10^7\mathbf 1_{\{g=1\}}$ is less
than $0.37342$.  Fix values of the first three draws for which the
conditional expectation is less than this number.  They are distinct,
since a repeated label among them would make $g=1$ for every fourth
draw.  The fourth draw still has law $\mu$.

Delete from both sets every fourth label with $g=1$, including the
three chart labels.  The deleted $\mu$-mass is less than
$0.37342/10^7$.  Since each mixture weight is at least $1/4$, the
fraction lost in either set is less than $\epsilon\coloneqq2\cdot10^{-7}$.
Take the images of the remainders in this fixed chart as $W_0,A_0$.
They satisfy \eqref{eq:mean-chart-sizes} and have individual heights
less than $H$.  On them $g$ equals the height divided by $H$.  Their
contribution to the conditional expectation is therefore at least
$(1-\epsilon)(3w+a)/4$.  In particular
\[
 \frac{3w+a}{4}<\frac{0.37342}{1-2\cdot10^{-7}}<\frac{2.99}{8},
\]
which proves \eqref{eq:mean-chart-heights}.  By
Lemma~\ref{lem:triple-chart} the finite images remain strict with
rational distances.  For any specified $A'\subseteq A_0$ as in the
statement apply Lemma~\ref{lem:joint-cells} to its preimage in $A$
using the original $W,A$.  Restrict the outside labels to the retained
ones and use invariance of \eqref{eq:pool-ratio} in both readings.
This proves the simultaneous inequalities in the selected chart.
\end{proof}

In particular, \eqref{eq:mean-chart-sizes} gives
$|W_0|\ge21.55956H^2>21.54H^2$ and $|A_0|\ge0.0244442H^2$.
For the two cuts we will use \eqref{eq:mean-chart-heights} to bound
sums of heights, with $wH$ and $aH$ as means rather than individual
bounds.

\section{Density of sextuples of large range}\label{sec:range-density}

Let $S$ be a finite planar set of $N$ points at rational Euclidean
 distances, with no three collinear and no four concyclic. We call such
 a set strict. For the sextuple argument we may assume $N\ge6$.

\begin{theorem}[Range density]\label{thm:range-density}
Let $h\ge 2^{41}$ be an integer and $H=2^h$. If $N\ge44H^2$, then
\begin{equation}\label{eq:high-density}
 \frac{\#\{\text{ordered distinct sextuples in }S:M\ge4H\}}{(N)_6}
 >10^{-100},\qquad (N)_6=N(N-1)\cdots(N-5).
\end{equation}
\end{theorem}

For the rest of this section fix $h,H$ as in
 Theorem~\ref{thm:range-density}. Apply Lemma~\ref{lem:mean-chart}.
 If $N=44H^2$ and
 \eqref{eq:high-density} fails, there are disjoint finite sets $W_0,A_0$
 in a single triple chart with
\begin{equation}\label{eq:pool-sizes}
 |W_0|\ge .48999N,\qquad |A_0|\ge .99999N/1800.
\end{equation}
Their points have heights below $H$, with respective \emph{means}
 $wH,aH$ satisfying
\begin{equation}\label{eq:pool-cost}
 0\le w,a\le1,\qquad 6w+2a<2.99.
\end{equation}
For every nonempty $A'\subseteq A_0$ and every integer $s\ge1$ there
 is a cell $C\subseteq A'$ of size at least $|A'|/3^s$ such that
\begin{equation}\label{eq:cell-increments}
 v_{u,b}(z,y)=\frac{(u-b)(z-y)}{(z-b)(y-u)},\qquad
 \max\{|v_{u,b}(z,y)|_3,|\overline{v_{u,b}(z,y)}|_3\}\le3^{-s}
\end{equation}
for distinct $u,b\in C$ and all $z,y\in W_0$. In particular the row
 set does not change when candidates are deleted before refining.

We will rule out these two sets. Each of two cells supplies anchors
 whose distances to the rows can be signed so that they admit expansions
 about a single pole. Two equations on these signed lifts isolate most
 of the rows. Interpolating at the isolated lifts gives a nonzero
 determinant; the two poles make its order at $3$ too large for the
 height budget \eqref{eq:pool-cost}.

\subsection{Two equations on signed lifts}

For an anchor $u_i$ use a variable $Z_i$ with
\begin{equation}\label{eq:lift-roots}
 Z_i^2=(X-u_i)(Y-\bar u_i),\qquad Z_I=\prod_{i\in I}Z_i.
\end{equation}
Give $X,Y,Z_i$ respective weights $(1,0),(0,1),(1/2,1/2)$; a bound on
 both weights is imposed term by term. For a polynomial $F$ in the
 plane variables and a block of roots, take the product of
 $F(X,Y,(\sigma_i Z_i)_i)$ over \emph{all} individual choices
 $\sigma_i=\pm1$. This is even in each variable $Z_i$. Replacing the
 squares by \eqref{eq:lift-roots} gives the \emph{sign product} $P_F$.
 It belongs to the ideal generated by $F$ and the root equations: before
 substitution one factor is $F$, and substitution changes the product
 by an element of the root ideal. For a block of size $b$,
 $\deg P_F\le2^b\deg F$ in ordinary total degree.

We use the following field observation. If nonzero radicands are
 independent modulo squares in a field of characteristic zero, the
 squarefree products of their roots are linearly independent over that
 field. Indeed, inductively the earlier products are a basis and the
 earlier flips act independently. A square root of the next radicand
 in that extension would transform by a sign under each flip. The basis
 products have distinct sign characters, so this root would be a scalar
 times one basis product, contradicting independence modulo squares.
 Thus the next extension is quadratic, with the stated basis and flips.
 In particular a nonzero squarefree combination with coefficients in
 the field remains nonzero under every flip.

\begin{lemma}[Choosing roots on a curve]\label{lem:fiber-root-choices}
Let $G\in\mathbb C[X,Y]$ be irreducible of degree $e$, with
 $q=\deg_YG\ge\deg_XG$ and $q\ge2$. For candidate pairs $(u,v)$ with
 each projection injective, consider the classes of $(X-u)(Y-v)$
 modulo squares in the function field of $G=0$. Fix a positive integer
 $r$.
\begin{enumerate}
\item If $q\ge2r$, one can delete at most $9e$ candidates so that
 every $r$ remaining candidates have independent classes.
\item For any $q\ge2$ there is a sequential selection rule which, after
 $j$ acceptances, prohibits at most $(7+2j)e$ as yet untested candidates
 and keeps the accepted classes independent.
\end{enumerate}
\end{lemma}
\begin{proof}
Exclude first the at most $e$ values where the leading coefficient in
 $Y$ vanishes. The Sylvester determinant of $G,G_Y$ with respect to $Y$
 is nonzero, since $G$ is irreducible and separable over $\mathbb C(X)$
 up to a scalar. Its $X$-degree is at most $(2q-1)e$. At a full-degree
 fiber $X=u$ its order is at least the degree of the specialized gcd.
 Indeed the matrix represents, up to transpose, $(U,V)\mapsto UG+VG_Y$
 with $\deg_Y U<q-1$, $\deg_Y V<q$. Dividing out the gcd shows that
 the kernel consists of multiples of the reduced pair $(G_Y,-G)$
 divided by the gcd, with multiplier degree below the gcd degree.
 Constant row operations thus make that many rows vanish at $u$.
 If there are at most $b$ simple roots, the gcd degree is at least
 $(q-b)/2$, since each multiple root of multiplicity $d$ contributes
 $d-1\ge d/2$.

For $q\ge2r$ discard fibers with at most $r$ simple roots. Their order
 is at least $q/4$, so they cost fewer than $8e$ more candidates.
 For each selected $(u_i,v_i)$ one can now choose a simple root of
 $G(u_i,Y)$ outside all $r$ selected second coordinates. At that point
 $X-u_i$ is a local parameter, since $G_Y\ne0$. The $i$th radicand has
 order one and all others order zero. These orders detect independence.

For the sequential rule discard fibers with at most one simple root,
 costing at most $2(2q-1)e/(q-1)\le6e$ beyond the degree drops. For each
 previously accepted pair $(u_i,v_i)$ prohibit both $G(u,v_i)=0$ and
 $G(u_i,v)=0$. Neither section is identically zero by irreducibility
 and $q\ge2$; each costs at most $e$ candidates. Each accepted fiber
 has a simple root different from its own second coordinate, and the
 two exclusions keep it away from every other accepted second coordinate
 in either order of acceptance. The same local orders apply.
\end{proof}

\begin{lemma}[The signed cuts]\label{lem:density-cuts}
Suppose $N=44H^2$ and the two strict chart pools satisfy
 \eqref{eq:pool-sizes}--\eqref{eq:cell-increments} with the stated means.
 Set
\begin{equation}\label{eq:density-parameters}
\begin{aligned}
 m_0&=\lfloor21.54H^2\rfloor,& \epsilon&=.005,&s&=\lceil1.26h\rceil,\\
 t&=\lceil h/100\rceil,&r&=2h+10,& R&=r+4096.
\end{aligned}
\end{equation}
Take $k$ least even, $k\ge2$, with $2^kh^2\ge2^{21}H^2$.
 There exist $W_*\subseteq W'\subseteq W_0$ and $y\in W'$ with
\[
 |W'|=m_0,\qquad m=|W_*|>21.53H^2,\qquad
 \sum_{z\in W_*}h_K(z)\le m_0wH.
\]
There are two disjoint blocks of $k,R$ distinct anchors in $A_0$ of
 height at most $(a+\epsilon)H$ and distinct poles $b_1,b_2\in A_0$
 outside both blocks. For each anchor $u_i$ with its own pole $b$,
 \eqref{eq:cell-increments} holds on $W'$, and we take the unique signs
\begin{equation}\label{eq:density-signs}
 R_i(z)=\pm|z-u_i|,\qquad
 R_i(z)\frac{|y-b|}{|y-u_i|\,|z-b|}\equiv1\pmod3\qquad(z\in W').
\end{equation}
There are two positive-degree polynomials $F_1,F_2$ over $\mathbb C$,
 invariant under each whole-block flip, with respective bounds on both
 weights
\[
 B_1=t+k/4,\qquad B_2=r/4.
\]
They vanish on the lifts $(z,\bar z,(R_i(z))_i)$ for $z\in W'$.
 At each lift over $W_*$ the localized ideal of these cuts and
 \eqref{eq:lift-roots} contains powers of every coordinate difference
 from that lift.
\end{lemma}
\begin{proof}
The choice of $k$ gives $2<k\le2h$ by testing $2$ and $2h$.
 Testing $k-2$ gives $2^kh^2<2^{23}H^2$, so
\begin{equation}\label{eq:cut-degree-budget}
 D_1=(t+k/2)2^k,\qquad
 D_1/H^2<(1+t/h)2^{23}/h<.000004.
\end{equation}
 Here $t/h\le.01+1/h$ and $h\ge2^{41}$. For later estimates note
 also that $H>10^{110}h$, since
 $h-\log_2 h>400$ throughout this range.

Choose the $m_0$ lowest-height rows as $W'$, breaking ties arbitrarily;
 $.48999\cdot44>21.54$ and their mean is at most $wH$. Fix any
 $y\in W'$ now; it need not survive later deletions. The candidates in
 $A_0$ of height at most $(a+\epsilon)H$ number at least
\[
 \frac{\epsilon}{a+\epsilon}|A_0|
 \ge\frac{.99999\cdot44}{201\cdot1800}H^2>.00012H^2
\]
by the mean bound. Even after deleting $9D_1+k+1$ candidates more than
 $10^{-5}H^2$ remain. Each refinement we need therefore gives a cell of
 size
\begin{equation}\label{eq:cell-size}
 B'>2^{.002h}/300000>2R,
\end{equation}
since $3^s\le3\cdot3^{1.26h}$ and $3^{1260}<2^{1998}$ (raise
 $3^{41}<2^{65}$ to the thirtieth power and multiply by $3^{30}<2^{48}$).
 For the last
 comparison and later use, $R,r\le3h$ and
\[
 252\cdot600000\,h^3<2^{.001h}:
\]
the binary logarithm on the left is below $152$ at $2^{41}$ and has
 derivative $3/(h\log 2)<.001$ thereafter.

Choose the first pole and $k$ different anchors from the first cell,
 all distinct. In either block, writing $v=v_{u_i,b}(z,y)$, we have
\[
 1+v=\frac{(z-u_i)(y-b)}{(z-b)(y-u_i)}.
\]
The square of the rational ratio in \eqref{eq:density-signs} is
 $(1+v)(1+\bar v)\equiv1\pmod3$. Hence it is the square of a rational
 $3$-adic unit and exactly one of the two signs gives residue $1$.
 This signs the first block on all of $W'$ and will sign the second
 block by the identical rule with the same $y$. There is only one sign
 per incidence, not a separate choice in the conjugate reading.

For the first cut use monomials $X^pY^cZ_I$ with $p+c\le t$, $|I|$
 even and $|I|\le k/2$ in the first block. Complementation preserves
 evenness, so their number is at least
\[
 2^{k-2}\binom{t+2}{2}\ge(2^{21}/80000)H^2=26.2144H^2>m_0.
\]
Take a nonzero linear combination $F_1$ vanishing on the signed rows.
 Its sign product $P_1$ has degree at most $D_1$ and is nonzero:
 in $\mathbb C(X,Y)$ the orders along $X=u_i$ detect independent
 radicands, so the field observation applies after grouping by $I$.

Discard the rows on any irreducible factor of $P_1$ of bidegree at most
 $(1,1)$. Such a factor on $(z,\bar z)$ has a nonzero real or imaginary
 part of the form $\alpha|z|^2+\beta\Re z+\gamma\Im z+\delta$ with real
 coefficients, since the four functions are linearly independent.
 Its zeros lie on a line, a circle, a singleton or the empty set, so
 each factor costs at most three rows. The remaining $W_*$ has size
 $m\ge m_0-3D_1>21.53H^2$ and the asserted height sum. Write $P_*$ for
 the product of the remaining factors \emph{with multiplicities}.
 It vanishes on $W_*$, since $P_1$ does and the discarded factors do not.

For every distinct factor $G$ of $P_*$ orient the variables as in
 Lemma~\ref{lem:fiber-root-choices}, swapping the coordinates of the
 candidate pairs $(u,\bar u)$ as well if necessary. Both projections
 are injective, $q\ge2$, and $e\le2q$. Pool the exclusions from all
 factors with $q\ge2r$; they cost at most $9D_1$. Delete also the first
 pole and all first anchors. Refine the remaining candidates again by
 \eqref{eq:cell-increments}. In this second cell of size $B'$ first fix
 the second pole, then sample $R$ other labels uniformly in order without
 replacement. For each factor with $q<2r$ run the sequential rule on
 that same sample until $r$ successes, counting no rejections thereafter.
 At any step the conditional probability of rejection for this factor
 given the past is at most
\[
 p_* = \frac{(7+2r)4r}{B'-R},
\]
since $e<4r$. Failure needs at least $4097$ rejections. For any specified
 $4097$ positions the probability is at most $p_*^{4097}$ by successive
 conditioning. Taking the union over positions costs at most
 $(Rp_*)^{4097}$. By \eqref{eq:cell-size} and $7+2r\le7h$,
\[
 Rp_*<252h^3\cdot600000\cdot2^{-.002h}<2^{-.001h}.
\]
Thus the failure probability over all factors is at most
 $D_1 2^{-4.097h}<1$. Fix a successful block and sign it on $W'$.
 Every factor has an independent $r$-subset of these anchors, possibly
 a different subset for each factor.

Let $V$ be the complex space of combinations of second-block $Z_I$
 with $|I|$ even and $|I|\le r/2$ vanishing on the signed lifts of $W'$.
 For a given $G$, its independent subset alone offers at least
 $2^{r-2}=256H^2>m_0$ such products. A nonzero combination of those in
 $V$ has nonzero sign product modulo $G$ by the field observation;
 unused flips only repeat factors. On $V$ the sign product modulo $G$
 is polynomial in the coefficients with values in the image of the
 degree-$\le(r/2)2^R$ plane polynomials in $\mathbb C[X,Y]/(G)$,
 a finite-dimensional space. For each $G$ some coordinate polynomial
 is therefore not identically zero. Their product has a nonzero value
 on $V$, by induction on the number of coordinates using the univariate
 root bound. Choose $F_2$ there. Its sign product $P_2$ is coprime to
 $P_*$. In particular the second load bound is $r/2$, not $R/2$.

Both cuts are nonzero, are nonconstant since they vanish on a nonempty
 list, and have the stated weights and invariances by construction.
 Locally at any retained lift the ideal contains $P_1,P_2$, hence also
 $P_*$ because discarded factors are units. Over $\mathbb C(X)[Y]$
 the coprime $P_*,P_2$ generate the unit ideal by Gauss's lemma and
 univariate division. Clearing denominators gives a nonzero polynomial
 in $X$ in their ideal, and likewise one in $Y$. Factoring at the
 given point and inverting the nonvanishing factors makes $X-z$ and
 $Y-\bar z$ nilpotent in the local quotient. Consequently
 $Z_i^2-R_i(z)^2$ is nilpotent by \eqref{eq:lift-roots}; $Z_i+R_i(z)$
 is a unit since the anchors are outside the rows. This gives the
 claimed powers of all root differences as well.
\end{proof}

\subsection{Interpolation at the selected lifts}

The local power condition allows singular zeros. We first give the
 separator argument, as its weight bound will determine the height cost.

\begin{lemma}[Weighted interpolation]\label{lem:density-interpolation}
Partition $n$ roots as in \eqref{eq:lift-roots} into two nonempty blocks.
 Let two further equations of positive degree be invariant under each
 whole-block flip, with respective bounds $B_1,B_2$ on both weights.
 Over $m>0$ distinct plane points choose common zero lifts with all
 roots nonzero. Suppose at each chosen lift the localized ideal of all
 $n+2$ equations contains powers of every coordinate difference from
 that lift. Then there are $m$ monomials $X^pY^cZ_I$, squarefree in
 the roots, with invertible evaluation on the chosen lifts, such that
\begin{equation}\label{eq:interpolation-box}
 \max(p,c)+|I|/2\le B=n/2+B_1+B_2-1,
 \qquad \frac1m\sum_{\rm columns}|I|\le n/2.
\end{equation}
The parities of the two block sizes of $I$ are fixed across the columns.
\end{lemma}
\begin{proof}
Include all four translates under the two whole-block flips. These
 preserve the equations and the local hypotheses. The orbits are free
 because the blocks are nonempty and all roots are nonzero. Write
 $f$ for the column of $n+2$ equations, $x,y$ for two lists of variables.
 Telescoping $f(x)-f(y)$ one coordinate at a time and dividing each
 difference by the corresponding $x_j-y_j$ gives a polynomial matrix
 $A$ with
\[
 f(x)-f(y)=A(x,y)(x-y).
\]
Fix one of the $4m$ points $P$. In the quotient by $f$ of the local
 ring at $P$ we claim that $\det A(x,P)$ is nonzero. Translate $P$ to
 zero for this claim. There are a common integer $b\ge1$ and a matrix
 $C$ over the local ring such that $Cf=(x_i^b)_i$. Thus $T=CA(x,0)$
 satisfies $Tx=(x_i^b)_i$, and
\begin{equation}\label{eq:local-separator}
 \det T\equiv\prod_i x_i^{b-1}\pmod{(x_i^b:i=1,\ldots,n+2)}.
\end{equation}
Indeed, replace the rows of $T$ successively by those of
 $\operatorname{diag}(x_i^{b-1})$. Each row difference annihilates $x$
 and is a combination of $x_j e_i-x_i e_j$ for row unit vectors $e_i$.
 To see this, in a relation on the first $l$ coordinates reduce modulo
 the first $l-1$ variables. The quotient is a domain, so the last
 coefficient belongs to their ideal. Subtract elementary relations to
 kill this coefficient and induct on $l$. In a determinant with one
 such elementary row replace column $j$ by the matrix times $x$,
 multiplying the determinant by $x_j$. In the special row only the
 entry $x_j$ in column $i$ remains. Expand there and cancel $x_j$ in
 the domain: the remaining minor has a column of powers $x_l^b$ from
 the other rows. This proves \eqref{eq:local-separator} by multilinearity.

If $\det A(x,0)$ belonged to the local ideal of $f$, multiplying by
 $\det C$ would put $\det T$ in $(x_i^b)_i$ by
 $\det(C)f=\operatorname{adj}(C)(x_i^b)_i$. But the monomial in
 \eqref{eq:local-separator} survives even after localization: multiplying
 by a denominator nonzero at zero leaves its coefficient nonzero.
 This proves the claim. For any other point $Q$, in the same quotient
 at $P$ we have $A(x,Q)(x-Q)=0$. A coordinate of $x-Q$ is a unit,
 so the adjugate gives $\det A(x,Q)=0$.

Apply a complex linear functional on this quotient, nonzero on the
 class of $\det A(x,P)$, to the $x$-coefficients of $\det A(x,y)$.
 This gives a separator in $y$. The quotient is finite-dimensional:
 the coordinate differences are nilpotent and units are inverted by
 finite geometric series. In the original coordinates each divided
 difference has combined $x,y$ weights bounded by its equation's bounds
 minus the weights of the column variable. The $n$ root equations have
 both bounds one. Thus each determinant term has both weights at most
\[
 n+B_1+B_2-(1+n/2)=B.
\]
The functional does not increase the $y$ weights. Replacing root squares
 by \eqref{eq:lift-roots} does not increase either weight. Hence the
 squarefree monomials in the box span all functions on the $4m$ points.

Scan these monomials in increasing order of
 $\max(p,c)+|I|/2$, then lexicographically by the root exponent vector,
 then by $(p,c)$. Keep a column exactly when independent of the earlier
 columns. If a retained monomial contains $Z_i$ but its quotient by
 $Z_i$ was skipped, express the quotient's evaluation using earlier
 columns. Each has maximum weight at most that of the quotient, hence
 at most $B-1/2$. Multiplication by $Z_i$ adds exactly $1/2$ before
 square reduction and preserves the comparisons in a tie. Reducing any
 repeated root never raises the weight and strictly decreases the root
 vector lexicographically. All resulting terms are therefore in the box
 and precede the retained monomial, a contradiction. The weight must
 be compared first to keep these multiplications in the box.

Deletion of $Z_i$ now injects the retained monomials containing it into
 those omitting it. Summing over $i$ gives mean root count at most $n/2$
 on the basis. Each monomial transforms by one of the four characters
 of the two flips. On each free orbit an eigenfunction of prescribed
 character is determined by an arbitrary value at the representative,
 so each character space has dimension $m$. These spaces form a direct
 sum, as is also seen by averaging against the four characters. The
 basis thus contains exactly $m$ columns of each character. Some
 character, not necessarily the trivial one, has mean root count at
 most $n/2$. Restricting its columns to the chosen representatives
 gives the required invertible evaluation.
\end{proof}

\subsection{The determinant at two poles}

\begin{lemma}[Mean-height determinant]\label{lem:density-determinant}
Take the sets, anchors, poles, reference $y$ and signs of
 Lemma~\ref{lem:density-cuts}. Suppose an invertible $m$ by $m$ matrix
 on $W_*$ has columns
\[
 z^p\bar z^c\prod_{i\in I}R_i(z),\qquad p,c\ge0,
\]
with integer exponents, $I$ a subset of the two blocks, and each
 block parity constant across the columns. Let $B$ be a nonnegative
 half-integer bounding $\max(p,c)+|I|/2$, and $L$ an upper bound on the
 mean of $|I|$. Put $d=\lceil B\rceil$ and
 $P_j=(d+1)^2+4(d+1)j+2j^2$. For every integer $J\ge1$,
\begin{equation}\label{eq:two-pole-bound}
 s\log3\left(J-\frac1m\sum_{j=1}^J P_j\right)
 \le 2B wH\frac{m_0}{m}+L\bigl((a+\epsilon)H+\log2\bigr)+\log m.
\end{equation}
\end{lemma}
\begin{proof}
The determinant $\delta$ is in $K^\times$: all signed distances are
 rational. Write $U_v(x)=\max(1,|x|_v)\max(1,|\bar x|_v)$, and put
 $c_v=2$ at infinity and $1$ elsewhere. In either reading an entry is
 bounded in absolute value by the product of the row and column bounds
\[
 U_v(z)^B,\qquad \prod_{i\in I} c_v U_v(u_i)^{1/2}.
\]
Indeed square each distance and use the local triangle inequality on
 the two coordinate differences. The determinant then costs at most
 the product of all row and column bounds, with an additional $m!$
 at infinity. Taking the half-sum over both readings and summing over
 places, the logarithmic costs are $2B h_K(z)$ per row and
 $h_K(u_i)+\log2$ per root incidence. We improve the local determinant
 estimate at $3$ in both readings.

Work in a finite extension of $\mathbb Q_3$ containing the coordinates
 and elements whose absolute values are the reciprocals of the row and
 column bounds. These exist by adjoining square roots if needed, since
 $2B$ is integral. Multiply rows and columns by such elements. The
 resulting matrix is integral; normalize order by $\operatorname{ord}(3)=1$.
 Put $v_i=v_{u_i,b}(z,y)$ for the pole $b$ of the block. Write $f(T)$
 for the formal square root of $1+T$ with constant coefficient one.
 Its coefficients are $3$-integral by recursive comparison of squares,
 since $2$ is a unit. By \eqref{eq:cell-increments} the two series in
\begin{equation}\label{eq:root-expansion}
 R_i(z)=|z-b|\,\frac{|y-u_i|}{|y-b|}\,f(v_i)f(\bar v_i)
\end{equation}
converge. Here the unmarked moduli are rational Euclidean distances.
 The identity follows by squaring and using \eqref{eq:density-signs}:
 the product of series is the unique square root congruent to one
 modulo $3$. Interchanging the readings gives the same identity.

For each entry truncate the product of all series at total increment
 degree $<j$. The scaled outside factor is integral because the full
 scaled entry is integral and the product of series is a unit. Each
 omitted term thus has order at least $sj$, also for the scaled error
 after summation.

To bound the rank of the approximation we may undo the scalings. In
 each block pair the factors $|z-b|$ in \eqref{eq:root-expansion} to
 give $(X-b)(Y-\bar b)$ at $(X,Y)=(z,\bar z)$. Any leftover factor
 occurs in every column by the fixed parity, so divide it out of each
 row. The resulting polynomial prefactors have degree at most $d$ in
 each coordinate. Each increment in $X$ is a constant times
 $(X-y)/(X-b)$, and analogously for $Y$. It has at most a simple pole
 at its own pole and is bounded at infinity. Thus a term of total
 degrees $i_1,i_2$ in the respective increments is spanned by products
 of the following partial fractions of levels at most $i_1,i_2$:
\[
 \begin{array}{c|cc}
 &\text{level }0&\text{level }l\ge1\\ \hline
 X&1,X,\ldots,X^d&(X-b_1)^{-l},(X-b_2)^{-l}\\
 Y&1,Y,\ldots,Y^d&(Y-\bar b_1)^{-l},(Y-\bar b_2)^{-l}.
 \end{array}
\]
Indeed subtract the principal parts at the two finite poles; the
 remainder is a polynomial of degree at most $d$ by the bound at
 infinity. Counting all products of total level below $j$ bounds the
 rank by
\[
 (d+1)^2+4(d+1)(j-1)+2(j-1)(j-2)\le P_j.
\]

Diagonalize the scaled matrix by integral invertible operations,
 successively choosing an entry of least order in the remaining square.
 It divides the other entries there, so clearing its row and column is
 integral. Apply the same operations to the approximation. The error
 still has order at least $sj$ entrywise. In the square on the pivots of
 order $<sj$, divide each approximating row by its corresponding pivot.
 This square is integral and reduces to the identity modulo the maximal
 ideal, so its size is at most $P_j$. Thus at least $m-P_j$ pivots have
 order at least $sj$. For a pivot of order $\lambda\ge0$,
 $\lambda\ge s\sum_{j=1}^J\mathbf1_{\lambda\ge sj}$. The scaled
 determinant therefore has order at least $s\sum_{j=1}^J(m-P_j)$.

This saves $s\log3\sum_{j=1}^J(m-P_j)$ in the logarithmic bound at
 $3$ even after averaging the two readings. Apply the product formula
 to $\delta\ne0$ and divide by $m$. Sum the actual row heights before
 using $\sum_{W_*}h_K(z)\le m_0wH$, and use the anchor ceiling
 $(a+\epsilon)H$ on at most $mL$ incidences. With
 $\log(m!)/m\le\log m$ we get \eqref{eq:two-pole-bound}. Neither the
 poles nor $y$ have incurred a separate height cost.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:range-density}]
First take $N=44H^2$. If the asserted strict inequality fails,
 chart selection and Lemma~\ref{lem:density-cuts} give the lifts above
 $W_*$. Their plane points are distinct, their roots are nonzero, the
 blocks are nonempty, and both invariance and the local power condition
 hold. Lemma~\ref{lem:density-interpolation} therefore gives exactly
 the minor needed in Lemma~\ref{lem:density-determinant}, with the
 original signs, and
\[
 B=(k+R)/2+t+(k+r)/4-1,\qquad L=(k+R)/2.
\]
In particular $2B$ is integral. Take $J=\lfloor3.28H\rfloor$.
 By $k\le2h$ and \eqref{eq:density-parameters},
 $B\le3.01h+2056$, $L\le2h+2053$, whence
\[
 B/h\le3.0101,\quad L/h\le2.0001,\quad
 d+1<10^{-6}H,\quad J/H\ge3.279999.
\]
The mean of the rank bounds is
\[
 \frac1J\sum_{j=1}^J P_j
 =(d+1)^2+2(d+1)(J+1)+(J+1)(2J+1)/3<7.18H^2,
\]
using $(J+1)/H<3.280001$. Also
 $\log3>2\sum_{i=0}^4 2^{-(2i+1)}/(2i+1)>1.098$ by integrating the
 geometric series for $(1-x^2)^{-1}$ to $1/2$. After division by $hH$
 the left side of \eqref{eq:two-pole-bound} exceeds
\[
 1.26\cdot1.098\cdot3.279999(1-7.18/21.53)>3.024.
\]
On the right, $L\log2+\log m<.001hH$ since $m\le21.54H^2$.
 Using \eqref{eq:pool-cost}, $w<1/2$, $a\le1$ and
 $m_0/m<21.54/21.53$, the normalized right side is less than
\[
 2.99+\tfrac12(6.0202\cdot21.54/21.53-6)
       +.0001+2.0001\cdot.005+.001<3.02.
\]
This contradiction proves the assertion at equality.

For $N>n_0=44H^2$, a uniformly chosen $n_0$-subset contains each
 ordered distinct sextuple with probability $(n_0)_6/(N)_6$. The range
 depends only on that sextuple. Hence the expected high fraction on the
 subset is the high fraction on $S$, and every subset has fraction
 strictly above $10^{-100}$. This proves \eqref{eq:high-density}.
\end{proof}

\section{Counting sextuples and the cardinality bound}\label{sec:count-six}

We bound the number of sextuples on which a common equation in the
normalized coordinates can hold.  The difficulty is that many points
of the original set might lie on a curve of low degree.  We show that
even if the six points are constrained to lie on six different such
curves, normalization still leaves six algebraically independent
coordinates.

\subsection{The two inputs}\label{subsec:six-inputs}

Use $u(r)$ and $M(r)$ of \eqref{eq:six-coordinates} and \eqref{eq:two-ranges}. We combine Theorems~\ref{thm:common-six} and~\ref{thm:range-density}. For clarity, the former gives, for each finite list $\mathcal F$ of strict rational-distance rows with $M(r)\ge 2^{2376330885987}$, the following statement with $D=2000\cdot2^{28}$, $m=1468865$ and $\Delta=7(800D+3)^{6m+2}$:
\begin{equation}\label{eq:six-list}
 \begin{gathered}
 \text{there exists }0\ne P\in\mathbb Q[U_1,\ldots,U_6],\qquad
 \deg P\le\Delta,\\
 P(u(r))=0\qquad\text{for every }r\in\mathcal F .
 \end{gathered}
\end{equation}
For the ordered distinct sextuples $S^{\underline 6}$ of a finite strict rational-distance set of size $N$, the latter gives, for integer $h\ge2^{41}$ and $H=2^h$,
\begin{equation}\label{eq:six-density}
 N\ge44H^2\quad\Longrightarrow\quad
 \frac{\#\{r\in S^{\underline 6}:M(r)\ge4H\}}{(N)_6}>10^{-100}.
\end{equation}
\subsection{Normalization on products of curves}\label{subsec:six-curves}
For the evaluation argument we treat a point and its conjugate as
independent variables $X,Y$.  A \emph{support} is either
$\mathbb A^2_{\mathbb C}$ or an irreducible affine plane curve over
$\mathbb C$ invariant under $(X,Y)\mapsto(\bar Y,\bar X)$, with both
coordinate projections nonconstant and with no nonzero equation of
bidegree at most $(1,1)$.  The latter condition excludes equations
$aXY+bX+cY+d=0$ with coefficients not all zero.

We use the following consequence of B\'ezout's theorem
\cite[\S 5.3]{FultonCurves}: two coprime complex plane polynomials of
positive degrees $e,d$ have at most $ed$ common affine zeros.  Indeed,
their homogenizations have no common component, including at infinity,
and each common affine point contributes at least one to the projective
intersection number $ed$.

\begin{lemma}[Tangent functionals]\label{lem:six-tangent}
Let $C$ be a curve support with irreducible equation $F=0$.  Put
$V=\mathbb C[t]_{\le2}\oplus\mathbb C[t]_{\le2}$.  As $(x,y)$ ranges
over the smooth points of $C$ outside any prescribed finite set, the
functionals
\[
 (A,B)\longmapsto F_X(x,y)A(x)+F_Y(x,y)B(y)
\]
span $V^*$.
\end{lemma}

\begin{proof}
The singular locus is finite by intersection with a nonzero partial
derivative of $F$, which has smaller degree.  If the span is proper,
a nonzero pair in its annihilator satisfies
\[
 F\mid A(X)F_X+B(Y)F_Y,
\]
since the right side vanishes at infinitely many points of $C$.
The space of such tangent pairs is stable under the antilinear
involution $J(A,B)=(\bar B,\bar A)$, where the bars conjugate
coefficients.  Indeed, conjugating the equation and interchanging
variables replaces $F$ by a scalar multiple of itself by invariance
and irreducibility.  For a nonzero tangent pair $v$ at least one of
$v+Jv$ and $i(v-Jv)$ is a nonzero fixed pair.  We may therefore take
$B=\bar A$ with $A\ne0$.

The vector field $A(X)\partial_X$ on the projective line has two
zeros counted with multiplicity: in the coordinate $t=1/X$ its
coefficient is $-t^2 A(1/t)$.  Fractional linear changes preserve this
class of vector fields by the chain rule.  Send a double zero to
infinity, or two simple zeros to zero and infinity.  Apply the
conjugate change in the second coordinate.  In the first case the
coefficients are nonzero constants, which we scale to one by conjugate
rescalings of the coordinates.  In the second they are
$\lambda X,\bar\lambda Y$ with $\lambda\ne0$.

Let $L=0$ be the irreducible equation of the affine closure of the
transformed curve.  Both projections remain nonconstant.  The changes
and their inverses are regular off the excluded coordinate fibers,
which meet the curves in only finitely many points.  On this open set
the chain rule carries tangent vectors to tangent vectors.  Thus the
transformed field applied to $L$ vanishes at infinitely many points
and is divisible by $L$ by the intersection bound.

In the first case $(\partial_X+\partial_Y)L$ has smaller degree and
must vanish.  In coordinates $X,Y-X$ this says that $L$ is a
polynomial in $Y-X$ alone, hence linear by irreducibility.  In the
second case the derivative has degree at most $\deg L$, so
\[
 (\lambda X\partial_X+\bar\lambda Y\partial_Y)L=\mu L
\]
for a constant $\mu$.  Every monomial $X^aY^b$ in $L$ satisfies
$a\lambda+b\bar\lambda=\mu$.  There are at least two monomials,
since a single monomial would define a coordinate axis.  Subtracting
two distinct exponent equations shows that $\lambda/\bar\lambda$
is rational and therefore, by its modulus, $1$ or $-1$.  For $1$ the
polynomial is homogeneous, so factors into linear forms over
$\mathbb C$.  For $-1$ the difference $a-b$ is constant, so after
removing a monomial factor it is a polynomial in $XY$.  Irreducibility
and nonconstant projections leave only a line in the first case and
$XY=\mathrm{constant}$ in the second.

Each resulting equation has bidegree at most $(1,1)$.  Substituting
the two fractional linear changes and clearing one linear denominator
in each variable gives a nonzero equation of the same bidegree bound
on $C$: the changes are invertible and the equation holds on a dense
open subset.  This contradicts the definition of a support.
\end{proof}

In six pairs $(X_i,Y_i)$, $1\le i\le6$, put, for $4\le i\le6$,
\[
 z_{i-3}=\frac{(X_i-X_1)(X_2-X_3)}{(X_i-X_3)(X_2-X_1)},\qquad
 z'_{i-3}=\frac{(Y_i-Y_1)(Y_2-Y_3)}{(Y_i-Y_3)(Y_2-Y_1)}.
\]
Write $u$ for the functions in \eqref{eq:six-coordinates} with
$z'_i$ replacing $\bar z_i$ and $\tau=z_1-z'_1$.

\begin{lemma}[Independence on mixed products]\label{lem:six-mixed}
Choose each of $C_1,\ldots,C_6$ independently from the supports.
On $C_1\times\cdots\times C_6$ the six functions $z_i,z'_i$
$(1\le i\le3)$ are algebraically independent over $\mathbb C$.
The six entries of $u$ are also algebraically independent there.
\end{lemma}

\begin{proof}
Choose a point $(x_i,y_i)$ in each support in turn, keeping the $x_i$
distinct and the $y_i$ distinct.  At a curve choose a smooth point and
use its defining polynomial $F_i$.  The forbidden coordinate fibers
remove only finitely many points by nonconstant projections and the
intersection bound.  Lemma~\ref{lem:six-tangent} lets us choose the
new functional outside the span of all previous ones.  In a plane
slot choose a line $F_i=X-x_i$ or $F_i=Y-y_i$ through the chosen
point.  The corresponding evaluations $A(x_i)$ and $B(y_i)$ together
span $V^*$ as the point and line vary, even after finitely many
coordinate exclusions: a polynomial vanishing on all remaining values
is zero.  Thus we obtain six independent functionals.

Let $\Phi$ be the ambient map to the six normalized outputs.  Its
differential has rank six at the chosen point.  Indeed, varying just
the six moving coordinates gives a diagonal matrix up to permutation,
with nonzero entries since each map is fractional linear and regular
there.  The kernel consists precisely of the vectors
\[
 \big((A(x_i),B(y_i))\big)_{i=1}^6,\qquad (A,B)\in V .
\]
For inclusion, normalization is unchanged by applying a single
fractional linear map to the entire first list and independently
another to the second.  Differentiating $t+s$, $(1+s)t$ and
$t/(1-st)$ at $s=0$ gives $1,t,t^2$.  These evaluations are injective
on each space of quadratics since the list has at least three distinct
entries.  This accounts for all six dimensions of the kernel.

Adjoin to $\Phi$ the six functions $F_i(X_i,Y_i)$.  On the kernel just
described their differentials are the six independent functionals.
Thus the augmented map has invertible differential.  It is regular
near our point, so as a real $C^1$ map in dimension $24$ it has an
open neighborhood of the image point in its image by the inverse
function theorem \cite[Theorem~8.5.1]{LeblAnalysisII}.  Setting the
last six outputs equal to zero shows that the image of the support
product under $\Phi$ contains a nonempty open subset of $\mathbb C^6$.
No nonzero polynomial can vanish there.

The product is irreducible.  Indeed, for two irreducible factors,
if two polynomials are each nonzero somewhere on the product, fix a
second coordinate witnessing this for each.  Their resulting nonzero
loci on the first factor intersect.  At a point of intersection the
two sections on the second factor are both nonzero somewhere, so they
are simultaneously nonzero somewhere.  Induction proves the assertion.
We may thus work in the function field of the product.  In it
$\tau\ne0$ by the independence just proved.  Put
$(b_1,b_2,b_3)=(1,u_4,u_5)$.  The identities
\[
 \tau^2=u_6,\qquad z_i=(u_i+\tau b_i)/2,\qquad
 z'_i=(u_i-\tau b_i)/2\quad(1\le i\le3)
\]
show that adjoining $\tau$ to the field generated by $u$ recovers all
six outputs.  This algebraic extension does not change transcendence
degree, so the entries of $u$ have transcendence degree six.
\end{proof}

\subsection{A polynomial on the original grid}\label{subsec:six-grid}
The degree in a pair means total degree in $X_i,Y_i$ with the other
variables treated as coefficients.  For $S\subset\mathbb C$ put
$Z=\{(x,\bar x):x\in S\}$.  Evaluation on $Z^6$ allows repetitions.

\begin{lemma}[Clearing the equation]\label{lem:six-clear}
For every nonzero $P\in\mathbb C[U_1,\ldots,U_6]$ of total degree
$\ell$ there is a polynomial $G$ of degree at most $10\ell+5$ in
each pair, not identically zero on any product of six supports.
For every planar set $S$ in general position, $G$ vanishes on the
tuples of $Z^6$ with repetitions and on every distinct row where
$P(u)=0$.
\end{lemma}

\begin{proof}
For $i=4,5,6$ write
\[
 A=(X_2-X_1)(Y_2-Y_1),\qquad s_i=(X_i-X_3)(Y_i-Y_3),
\]
and let $n_i(X)=(X_i-X_1)(X_2-X_3)$ and
$d_i(X)=(X_i-X_3)(X_2-X_1)$, with the analogous notation for $Y$.
Define
\[
 \begin{aligned}
 S_i&=n_i(X)d_i(Y)+n_i(Y)d_i(X),\\
 T_i&=n_i(X)d_i(Y)-n_i(Y)d_i(X).
 \end{aligned}
\]
The sum and difference of the two normalized values are $S_i/(As_i)$
and $T_i/(As_i)$.  Thus $\tau=T_4/(As_4)$, and the two ratios are
$T_i s_4/(T_4s_i)$ for $i=5,6$.  Set
\[
 Q=A^2s_4^2s_5s_6T_4 .
\]
The six polynomials $Qu_k$ are
\[
 \begin{aligned}
 &A s_4s_5s_6 T_4 S_4,\quad A s_4^2s_6 T_4 S_5,\quad
 A s_4^2s_5 T_4 S_6,\\
 &A^2s_4^3s_6 T_5,\quad A^2s_4^3s_5 T_6,\quad s_5s_6T_4^3 .
 \end{aligned}
\]
Each $S_i,T_i$ has degree at most two in each of pairs $1,2,3,i$
and involves no others.  The factor $A$ costs two in pairs $1,2$
and $s_i$ costs two in pairs $3,i$.  Adding these bounds in each
displayed product gives the common degree bounds
$(6,6,10,6,2,2)$ for $Q$ and the six numerators.

First form the polynomial $Q^\ell P(u)$, replacing each monomial
$u^\alpha$ after multiplication by
$Q^{\ell-|\alpha|}\prod_k(Qu_k)^{\alpha_k}$.  Then put
\begin{equation}\label{eq:six-G}
 G=Q^\ell P(u)\prod_{1\le i<j\le6}(X_i-X_j).
\end{equation}
The last factor adds five to the degree in each pair.  On every mixed
product, differences between distinct slots in each list are nonzero
as functions by nonconstant projections.  Also $T_4$ and $P(u)$ are
nonzero as functions by Lemma~\ref{lem:six-mixed}.  Thus all factors
in \eqref{eq:six-G} are nonzero in the function field of that product.

On distinct actual labels the denominators are nonzero, including
$T_4=As_4\tau$ by general position.  Hence $P(u)=0$ implies $G=0$.
On repeated labels the last factor vanishes and the first factor has
already been made polynomial, so no normalized value is needed there.
\end{proof}

\begin{lemma}[Evaluation on the full grid]\label{lem:six-grid}
Let $S$ be a finite planar set in general position with $N=|S|>E^2$,
where $E\ge3$.  Suppose $G$ is a complex polynomial of degree at most
$E$ in each of six pairs and its restriction to every product of six
independently chosen supports is not identically zero.  Then
\[
 \#\{r\in Z^6:G(r)\ne0\}\ge(\sqrt N-E)^{12}.
\]
\end{lemma}

\begin{proof}
Set $c=\sqrt N>E$.  Whenever an irreducible complex affine plane
curve of degree $e\le E$ contains more than $ce$ remaining points of
$Z$, remove all its remaining points as one group.  This terminates
since each step removes at least one point.  Each selected curve is a
support.  Indeed, its conjugate interchange has the same degree and
contains the same removed points, which are fixed by that interchange.
There are more than $ce>e^2$ of them, so the two curves coincide by
B\'ezout.  Each projection is injective on $Z$, hence nonconstant on
the curve.  Finally a nonzero equation of bidegree at most $(1,1)$
on $Y=\bar X$ has a nonzero real or imaginary part of the form
\[
 a|X|^2+b\Re X+d\Im X+f,\qquad a,b,d,f\in\mathbb R .
\]
Indeed, $1,X,\bar X,|X|^2$ are linearly independent as complex-valued
functions of two real variables.  The zero set of the nonzero part is
a line, a circle, a point or empty.  It contains at most three points
of $S$, whereas $ce>3$.

Write $Z_i$ for the removed groups, with sizes $n_i$ and support
degrees $e_i$, and $Z_0$ for the $R$ residual points with the plane
as support.  Use the weights
\[
 w_i=n_i-Ee_i\quad(i>0),\qquad w_0=\max\{0,R-cE\}.
\]
For each group, a polynomial of degree at most $E$ in one pair that
does not vanish identically on its support is nonzero on at least
the corresponding weight of points.  For $i>0$ this follows from
B\'ezout, since the irreducible support equation does not divide the
polynomial.  On the plane, factor the nonzero polynomial into
irreducibles.  A factor of degree $e$ contains at most $ce$ residual
points by the stopping rule, and the sum of the degrees is at most
$E$.  Nonzero constants satisfy both bounds as well.

Fix any ordered product of six groups, allowing repeated groups.
The number of nonzero evaluations on that product is at least the
product of their weights.  To see this, start at a point of the
corresponding support product where $G$ is nonzero.  Fix the last
five coordinates of this witness, which need not lie in the finite
groups.  The resulting section on the first support is nonzero at
the first coordinate.  For at least the first weight of choices from
the first group the section stays nonzero.  Each such choice leaves
a polynomial nonzero somewhere on the remaining support product,
as witnessed by the same last five coordinates.  Induct on the number
of slots, using the one-pair estimate at the last slot.  This step
uses nonvanishing on mixed products, not just on powers of one curve.

The group products partition $Z^6$, so the total is at least
$(\sum_i w_i)^6$.  Since $n_i>ce_i$ for each removed group,
\[
 \sum_i w_i\ge (N-R)(1-E/c)+\max\{0,R-cE\}\ge(c-E)^2.
\]
The middle expression decreases up to $R=cE$ and increases thereafter;
at that point it equals $(c^2-cE)(1-E/c)$.  This also covers an empty
residual group or no removed groups.  Taking sixth powers proves the
claim.
\end{proof}

\subsection{The cardinality bound}\label{subsec:six-bound}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Put $h=2376330885985$ and $H=2^h$.  Then
\[
 h-2^{41}=177307630433>0,\qquad 4H=2^{2376330885987}.
\]
In particular the inclusive thresholds in \eqref{eq:six-list} and
\eqref{eq:six-density} agree.  Since
\[
 800D+3=429496729600003<2^{49},\qquad 6m+2=8813192,
\]
we have
\[
 \Delta<2^{3+49\cdot8813192}=2^{431846411}<10^{-105}H .
\]
For the last inequality use $h-431846411=2375899039574>350$
and $10^{105}=(10^3)^{35}<2^{350}$.

Suppose first that $S$ is finite and $N=|S|\ge44H^2$.  Take as the
list in \eqref{eq:six-list} the entire family
\[
 \mathcal H=\{r\in S^{\underline 6}: M(r)\ge4H\}.
\]
Distinct rows are counted separately even if they give the same $u$.
For the resulting single nonzero polynomial $P$ set $\ell=\deg P$ and
$E=10\ell+5$.  As $\Delta\ge1$,
\[
 5\le E\le 15\Delta<15\cdot10^{-105}H<\sqrt N .
\]
By Lemmas~\ref{lem:six-clear} and~\ref{lem:six-grid}, at least
$(\sqrt N-E)^{12}$ tuples of the full grid have $G\ne0$.  All have
distinct labels, and none belongs to $\mathcal H$.  Consequently
\[
 \begin{aligned}
 \frac{|\mathcal H|}{(N)_6}
 &\le 1-\frac{(\sqrt N-E)^{12}}{(N)_6}
 \le 1-(1-E/\sqrt N)^{12}\\
 &\le \frac{12E}{\sqrt N}
 <\frac{180}{\sqrt{44}}\,10^{-105}<10^{-100}.
 \end{aligned}
\]
Here $(N)_6\le N^6$ was used on the complementary count, and
$1-(1-t)^{12}=t\sum_{j=0}^{11}(1-t)^j\le12t$ for $0\le t\le1$.
The last comparison follows from $180/\sqrt{44}<10^5$.
This contradicts \eqref{eq:six-density}, including at $N=44H^2$.

An arbitrary set of at least $44H^2$ points contains a finite subset
of exactly that size, inheriting all three hypotheses.  The finite
case therefore gives in general
\[
 |S|<44H^2<64H^2=2^{2h+6}=2^{4752661771976}.\qedhere
\]
\end{proof}

\appendix
\section{Arithmetic certificate for Lemma~\ref{lem:cv-aux}}
\label{sec:cv-certificate}

Here is the full finite computation in Python with python-flint
(tested with version 0.9.0 and FLINT 3.6.0, assertions enabled). The
entries of the distribution arrays are in units of $1/Z$, the selected
masses in units of $1/(NZ)$ and the pair budgets in units of $1/(NZ)^2$.
The lower endpoint of each ball is rounded down after scaling; the
radius test makes adding two units sufficient for rounding up. In the
cubic charge we first round up the arguments, then use integer prefix
moments of orders one, two and three, rounding up only after combining
the signed terms. In particular the credit is a part of this same
upper count before the final rounding. The two printed decimal mass
summaries are not used as bounds. After the mass calculation we check
the selection, unequal grid, height and transfer margins separately,
working with exponents rather than forming the height cutoff.
\begingroup\scriptsize
\begin{verbatim}
from fractions import Fraction as f
from flint import arb as A,ctx,fmpz_poly as Poly
from itertools import accumulate
ctx.prec=320
N=4000;Z=10**44;K=49555*N//1000
h=A('14.2');m=1468865
assert 1<A(m)/h.exp()<A('1.000001')
def lo(t):
    assert t.rad()*Z<A('.1')
    return int((t*Z).lower().floor().unique_fmpz())
def hi(t):return lo(t)+2
def g(t):return (-(-t).exp()).exp()
eps=A('.00005')
U=[hi(g(A(i+1)/N-4+eps)) for i in range(K+1)]
V=[lo(g(A(i)/N-4-eps)) for i in range(K+1)]
assert U==sorted(U) and U[0]>0
a=9295*N//1000;b=3484*N//1000;c=17818*N//1000
S=Poly([0]*a+U[a:c]);W=Poly([0]*b+U[b:c])
M=Poly([0]*a+[max(0,U[i]-(V[2*a-i-1] if i<2*a else 0)) for i in range(a,K+1)])
def tail(z):return hi(1-(-z*z).exp()) if z*z<50 else Z
def zval(i,r,s,y):
    w=A(i+(r if s<0 else 0))/N-4*r
    return (-(3 if r==2 else 1)*h/10+A(y+1)/1000-s*w+eps).exp()
def cap(i,s):
    x=A(i+(s>0))/N-4
    v=h/5+2*s*x-2*A(6205 if s>0 else -12399)/1000
    assert v>0
    return hi(g(v+eps))
T=[min(U[i],cap(i,1),cap(i,-1)) for i in range(a,c)]
def power(r,d):
    return Poly([0]*a+[hi((A(v)/Z)**(1-A(1)/d)) for v in T])**r
assert 21*N*Z*g(A('-3.99995'))<10**26
assert 6*185**6*g(A('-3.99995'))<A('1e-7')
low=-2*(sum(U[:a])+10**26);best=0;ds=[]
for i in range(c):
    low+=V[i]
    if i>=a:low-=2*tail(zval(i,1,1,6204))+tail(zval(i,1,-1,-12400))
    ds.append(max(low-best,0));best+=ds[-1]
def pref(poly,k):return list(accumulate(int(poly[i]) for i in range(k+1)))
assert min(ds)>=0 and sum(ds)<20*N*Z
R=Poly(ds);normal=(Z*N)**3
inp=pref(R**3,K-3)[-1]
t=K-2*a+1;lp=pref(R,t)
upper=Poly(U)*Poly(lp);lower=Poly(V)*Poly(lp[::-1])
par=[int(upper[2*a-i-1+t]-lower[2*a-i-2]) for i in range(a)]
assert min(par)>=0

loss=[U[i] if i<b else min(U[i],tail(zval(i,1,1,-4))) for i in range(c)]
small=Poly(loss[:a]);large=Poly([0]*a+loss[a:])
pos=small*Poly(U);neg=small*Poly(V);rest=large*M
charges=[int(rest[k])+(int(pos[k])-(int(neg[4*a-3-k])
         if k<=4*a-3 else 0) if k>=2*a-1 else 0) for k in range(K+1)]
assert min(charges)>=0
cost=list(accumulate(charges));raw=pref(R**2,K)
budget=list(accumulate([max(0,raw[t]-cost[t+1]-(Z*N)**2//10**6)
                        for t in range(K)],max))
assert all(0<=budget[t]<=raw[t] for t in range(K))
paircost=3*sum(ds[i]*(raw[K-3-i]-budget[K-3-i]) for i in range(c))
private=paircost*Z;both=0
for cnt,s,r,y,af,other in [
    (3,1,1,-4,W,M*R),(6,1,1,6204,S,R**2),(1,1,2,-12,W*W,M),
    (6,1,2,12404,None,R),(2,1,3,18600,None,Poly([1])),
    (3,-1,1,-12400,S,R**2),(3,-1,2,-24804,None,R),(1,-1,3,-37212,None,Poly([1]))]:
    prev=both
    multi=(af is None)
    if multi:
        af=power(r,2*r);ptar=power(r,r);src=Poly([0]*a+T)**r
    first=second=third=0;cum=pref(other,K)
    if r==1 and y!=-4:cum=[0 if i<3 else budget[i-3] for i in range(K+1)]
    indices=range(K,-1,-1) if y==-12400 else range(K+1)
    for i in indices:
        mass=int(af[i])*(par[i] if y==-4 and i<a else cum[K-i])
        if not mass:continue
        z=zval(i,r,s,y);t=hi(z);pivot=U[i//r];pt=tail(z)
        if multi:
            pivot=Z
            private+=cnt*cum[K-i]*min(Z*int(src[i]),pt*int(ptar[i]))
        elif r!=1:private+=cnt*mass*min(Z,1+pt*Z//pivot)
        res=mass
        if r==1 and y!=-4:res=cum[K-i]*T[i-a]
        num=mass*t*(6*Z**4*(2*first+res*t)
                        -3*Z**2*t*(2*second+res*t*t)+t*t*(2*third+res*t**3))
        assert num>=0
        both+=cnt*(1+num//(6*Z**4*pivot))
        first+=res*t;second+=res*t*t;third+=res*t**3
    if y==-4: pair=both-prev
    if y in (12404,-24804):pair+=both-prev
    if y==-12400: minus=both-prev
    if y==6204: plus=both-prev
print(inp/normal,private/normal/Z,both/normal**2/Z)
l=A(1)/7;j=A(1)/2-l
coef=A(1);beta=1/(2*j);integ=A(0)
for k in range(40):
    integ+=coef*beta
    coef*=(3*j+k)/(2*(k+1));beta*=(k+1)/(2*j+k+1)
ordered=6*(3*j).gamma()/j*2**(-3*j)*(integ+3*coef*beta)
desc=(-h/2+eps+A('11.571')*l).exp()*(21/A(1).exp())**3/6
desc*=((1-l).gamma()*A('1.000001')*(A('.000051')*j).exp())**3*ordered
print(ordered,desc)
assert (4-h).exp()<A('.000038')
assert A('1.000001')/(1-A('.000038'))<eps.exp()
assert A('1.000001')/(1-A(50)/m)<(2*eps).exp()
assert A(m)/(m-1)*((m-1)*(-h).exp())**l<A('1.000001')
I=57417
assert sum(ds[:I])==0 and ds[I]>0 and 1000*sum(ds)<3138*Z*N
assert max(T)<=Z
first=second=third=total=0
for i in range(a,I):
    t=hi(zval(i,1,1,6204));u=T[i-a]
    total+=t*(6*Z**4*(2*first+u*t)
                -3*Z**2*t*(2*second+u*t*t)+t*t*(2*third+u*t**3))
    first+=u*t;second+=u*t*t;third+=u*t**3
factor=f(total,3*N**2*Z**7)
sig=factor*(N*Z)**2/sum(ds)**2
assert 0<sig<f(1,3)
credit=sig*((1-sig+sig**2/3)*(pair+2*minus)+(1-sig/3)*plus)
net=f(both-credit,normal**2*Z)
mass=(f(inp,normal)-f(private,normal*Z)-f('.001'))**2-net-f('.001')
print(float(factor),float(net),A(mass.numerator)/mass.denominator-desc)
assert f(inp,normal)>22 and f(private,normal*Z)<10
assert A(mass.numerator)/mass.denominator-desc>A('.24')

assert f('3.066') < f(sum(ds),N*Z) < f('3.067')
assert f('.06096') < sig < f('.06098')
assert A(mass.numerator)/mass.denominator-desc>A('.675')
assert f(inp,normal)>f('24.5187')
assert f(private,normal*Z)<f('8.5206')
assert net<f('247.8956') and desc<A('7.339')
assert A(m)/(m-1)*((m-1)/h.exp())**l<A('1.000001')
assert 168**6*100 < 2**m

n=1468866; w=36*n; P0=2**165; R=2**251
Nd=2**235; NF=2**259; eta=f(1,2**30)
c1=f(Nd+2,R); K=f('.97')*2**17
assert K**5*(f('.92')/2**14)**6>1
assert (K/f('.3'))**5<2**96 and f(51,50)**2048>2**42
assert f('.97')**5*f(51,50)**6<1
assert (w+1)*2**76<P0*eta**2
assert ((f(5,4)-f('.92'))/2**14-c1-eta
        -f(1,2**18)-f(1,2**38)>f(1,2**21))
assert 6*w*w*2**40*10**6<P0 and n*P0*5*w*2**46<2**282
assert c1/2+eta<=f('2.001')/2**18
assert 2*f('3.001')**2<(f('4.4')*f('.999'))**2
assert 1+2*eta**2*2**36<f('1.04')*f('.999')**2
assert A('2.001').exp()<A('7.5') and 192*(-A(11)).exp()<A(1)/32
assert 32*A(3).log()+5-64 < -22
dc=768*767//2
cost=2*f('2.01')**2*f('4.4')*f('1.02')*f('1.04')*1024**2
assert cost*f('7.5')*n*2**45<2**76*dc
v=578*w+70; b=2**108; dm=4*b+1
assert v==30564163798 and 251*10*w>v and 2**113*w*n<R
for z in (219,235):
    ni=2**z+2**(z-23)
    assert (2**(259-z)-1)*ni-NF==2**236-ni>10*w*dm
    assert 2*(n+1)*(ni+3-2**z)<2**z
Fstar=(33*235+219)*(n+1)+34; u=46664325; j=31+u+6+6+1
assert Fstar==11712745492 and 251*u-Fstar==83
C=251*(j+2)+v; nu=281850; P=223816; Ns=nu*P
assert C==42276920919 and Ns==63082539600
cut=C-132+37*Ns; L=2**37
assert cut==2376330885987 and cut+132-C==37*Ns
assert 1000*n<L and Ns<2*L and L**10>R+2*L**2+L
assert Ns-128*n>10 and 235*(n+1)+1<=37*32*n
assert 128*n-7*nu==186041898 and 4062*nu-512*n==392815308
assert 4054*37*nu-C==15381 and 37*nu>2*(n+1)
assert 3*Ns<140000*n and 100*(35000*37)**2<81*2**41
assert 222*nu-41*n==2347194 and 1000*(3+n)<Ns
def margins(k,t,a,b,d,r,e,g):
    return (g-r-e,4067-b-a,g-b-2*a-2*e,k-b-2*a-e,
            P-e-2*k-2*a,d+4067-b-k-t,P-e-4*k-2*t,
            2*P-e-r-4067-k-4062)
assert margins(8135,4067,4064,1,8138,8139,2,8144)==(
    3,2,11,4,199416,2,183140,423227)
assert margins(8115,2,1,4054,8105,8106,4057,12209)==(
    46,12,39,2,203527,1,187295,419225)
assert 16*w*n+3<R and 1+2*w<=2**30 and 1+3*Nd<R
assert 1+3*Nd+15*R**3<R**4 and R**2+Nd<2**(37*16)
ds=20*w+2; m0=34*ds; m1=(20*b+3)*m0; gp=6*(20*b+2)*m0
assert ds<=gp<2**152<Nd and gp-ds+10*w+2==gp-10*w
assert 11000*b*m1<952*NF<1000*(2**24-1)*(Nd-10*w)
assert 251*j-C==-v-502 and R>8
h=cut-2; D=2000*2**28
assert h-2**41==177307630433 and 2*h==4752661771970
assert 800*D+3<2**49 and 3+49*(6*(n-1)+2)==431846411
assert h-431846411>350 and 2**350>10**105
assert 12*15<6*10**5
\end{verbatim}
\endgroup

\end{document}